\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{enumitem}

\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks]{hyperref}
\hypersetup{bookmarksdepth=2,
 pdfauthor={Bogdan Grechuk},
 pdftitle={Polynomial parametrizations for two classes of Diophantine equations},
 pdfsubject={Polynomial families for monomial equations and simultaneous divisibility},
 pdfkeywords={Diophantine equations, polynomial parametrization, integral points, symmetric powers}}

\numberwithin{equation}{section}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{theorem}[lemma]{Theorem}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}\newtheorem{definition}[lemma]{Definition}
\theoremstyle{remark}\newtheorem{remark}[lemma]{Remark}
\theoremstyle{plain}\newtheorem{mastertheorem}{Theorem}

\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}

\newcommand{\R}{\mathcal R}\newcommand{\OO}{\mathcal O}
\newcommand{\SL}{\operatorname{SL}}\newcommand{\Nm}{\operatorname{N}}
\newcommand{\diag}{\operatorname{diag}}\newcommand{\Res}{\operatorname{Res}}
\newcommand{\bvec}[1]{\boldsymbol{#1}}
\newcommand{\Tr}{\operatorname{Tr}}\newcommand{\Id}{I_2}

\newcommand{\F}{\mathbb F}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\gcdone}[2]{\gcd(#1,#2)=1}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\RA}{\mathsf P}
\newcommand{\rx}{\mathbf x}
\newcommand{\rw}{\mathbf w}
\newcommand{\rt}{\mathbf t}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Qm}{\Q^\times}
\newcommand{\proofpart}[1]{\par\Needspace{4\baselineskip}\smallskip\noindent\textbf{#1.}\enspace}
\allowdisplaybreaks[2]
\title{Polynomial parametrizations for two classes\\of Diophantine equations}
\author{Bogdan Grechuk}
\date{Version 3 \enspace$\cdot$\enspace 14 December 2026}
\begin{document}
\makeatletter
\begin{center}
{\LARGE\@title\par}
\medskip
{\large\@author\par}
\smallskip
\@date
\end{center}
\makeatother

\begin{abstract}
We prove that the integer solution sets of two classes of Diophantine equations are finite unions of polynomial families with integer coefficients and unrestricted integer parameters. In the first class, each monomial, with at most one exception, contains a variable occurring to the first power and in no other monomial. The second class consists of equations of the form $\kappa z\prod_i x_i^{e_i}=F(\rt)$, where $\kappa\ne0$, $e_i\ge1$, the variables $\rt=(t_1,\dots,t_n)$ are disjoint from $z$ and the $x_i$, and the multiplicity at all but finitely many integral zeros of $F$ is coprime to $\prod_i e_i$. The last condition covers all univariate polynomials $F$, square-free bivariate polynomials, and, more generally, all polynomials $F$ with finitely many singular integral zeros. It also allows arbitrary $F$ when all $e_i=1$. We further prove that if the integer solution set of $F(\rt)=0$ is a finite union of polynomial families, then so is the solution set of $\kappa z\prod_i x_i^{e_i}=F(\rt)$. Our classes cover all nine equations left open in the 2024 monograph \emph{Polynomial Diophantine Equations: A Systematic Approach}, and we give formulas for the seven that remained open before this work.
\end{abstract}
\begingroup
\small
\setcounter{tocdepth}{1}
\renewcommand{\contentsname}{Contents}
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.4em}}
\makeatother
\tableofcontents
\endgroup
\clearpage

\section{Introduction}
For a polynomial Diophantine equation
\begin{equation}\label{eq:gen}
P(x_1,\ldots,x_n)=0,
\end{equation}
a natural goal is to describe all integer solutions by finitely many
explicit formulas. Polynomial parametrizations provide a particularly
useful description. Every parameter choice produces a
solution, and every solution is attained.

We use the terminology of \cite{Vas} and
\cite[Chapter~1]{Grechuk}.
\begin{definition}\label{def:families}
A \emph{polynomial family} in $\Z^n$ is the image of a map
$\Phi\in\Z[t_1,\ldots,t_\nu]^n$ evaluated at all of $\Z^\nu$, where $\nu\geq0$.
The map $\Phi$ is a \emph{polynomial parametrization} of its image.
A set $S\subseteq\Z^n$ is a \emph{finite union of polynomial families} if
$S=\bigcup_{j=1}^h\Phi_j(\Z^{\nu_j})$ for finitely many such maps.
We allow $h=0$, representing the empty set, and $\nu_j=0$, representing
a single point. The families need not be disjoint.
\end{definition}

We ask when the integer solution set of \eqref{eq:gen} is a finite union
of polynomial families. The coefficients in Definition~\ref{def:families}
are integers, and the parameters are independent and unrestricted.
Rational functions with variable denominators, or formulas with
unresolved coprimality conditions, do not by themselves exhibit the
solution set as a finite union of polynomial families.

This question can be difficult even for simple equations. The existence
of a polynomial parametrization of
\[
x_1x_2-x_3x_4=1
\]
was a longstanding open problem, resolved by Vaserstein
\cite[Theorem~1]{Vas}. Chapter~2 of the monograph~\cite{Grechuk}
uses this theorem to represent the solution sets of many other equations
as finite unions of polynomial families. Several small examples were left
open there and appear in \cite[Table~1]{GrechukOriginal}, including
\begin{gather}
x^2y+zt+1=0,\qquad x_1x_2x_3+x_4x_5+1=0,\label{eq:2open}\\
x^2y+z^2\pm1=0,\qquad xyz+t^2-1=0,\label{eq:3open}\\
x^3+yz+1=0,\qquad xyz+t^2+1=0.\label{eq:2new}
\end{gather}
The present paper develops two general constructions that apply to all
seven equations and gives parametrizations with coverage proofs in
Section~\ref{sec:examples}. The seven proofs use only
Sections~\ref{sec:basic}--\ref{sec:multipartite} of this paper.
For the last two we also use the parametrization of $\SL_2$ over
the Gaussian and Eisenstein integers due to Larsen and Nguyen
\cite{Larsen}. We give parameter bounds for all seven formulas.
Only the numerical bounds for the last two use the quantitative
version in \cite[Appendix~A]{GrechukRatcliffe}.
The other two equations in that table, $x^2+y^2+zt\pm1=0$,
were treated by Grechuk and Ratcliffe
\cite[Proposition~1.5]{GrechukRatcliffe}. They too follow from
Theorem~\ref{main:values} below.

\subsection{Main results}

A monic monomial is
$x^e=\prod_jx_j^{e_j}$ with nonnegative integer exponents. The constant monomial $1$ is allowed.

\begin{mastertheorem}\label{main:shared}
Let $M_0,\ldots,M_s$ be monic monomials in
$x=(x_1,\ldots,x_n)$, with $s\ge1$, and fix integers
$\alpha_1,\ldots,\alpha_s\ne0$ and $c$. Let $y_1,\ldots,y_s$ be
distinct variables absent from every $M_j$. The monomial supports may
overlap arbitrarily. Then the integer solutions of
\begin{equation}\label{eq:monomial-rhs}
\sum_{i=1}^s\alpha_iM_i(x)y_i=cM_0(x)
\end{equation}
form a finite union of polynomial families.
\end{mastertheorem}

For $0\ne F\in\Z[\mathbf t]$ and a zero $P$ of $F$, let $\mu_P(F)$ be the
least degree of a nonzero homogeneous part of $F(P+\mathbf u)$.
In particular, $P$ is singular if and only if $\mu_P(F)>1$.
All multiplicities and derivatives here are taken in characteristic zero.

\begin{mastertheorem}\label{main:values}
Fix a nonzero integer $\kappa$, nonnegative integers $r,n$,
positive integers $e_1,\ldots,e_r$ and a polynomial
$F\in\Z[t_1,\ldots,t_n]$. All variables $z,x_1,\ldots,x_r$
and $\mathbf t=(t_1,\ldots,t_n)$ are distinct. Put $E=\prod_{i=1}^r e_i$,
with empty product one. For $F\not\equiv0$ suppose that
\begin{equation}\label{eq:exception}
 \bigl\{P\in\Z^n:F(P)=0,\ \gcd(\mu_P(F),E)>1\bigr\}
       \quad\text{is finite}.
\end{equation}
Then all integer solutions of
\begin{equation}\label{eq:monomial-value}
                  \kappa z\prod_{i=1}^r x_i^{e_i}=F(\mathbf t)
\end{equation}
form a finite union of polynomial families. The conclusion also
holds for $F\equiv0$.
\end{mastertheorem}

\begin{corollary}\label{cor:cases}
If every $e_i=1$, the conclusion of Theorem~\ref{main:values}
holds for every polynomial $F$. For arbitrary positive $e_i$ it
holds whenever $F$ has only finitely many singular integral zeros.
In particular it holds for every univariate polynomial and for every
bivariate polynomial whose nonconstant irreducible factors over $\Q$
all have multiplicity one. We call such a nonzero bivariate polynomial
\emph{square-free}, regardless of its integer content.
\end{corollary}
\begin{proof}
Theorem~\ref{main:values} includes $F\equiv0$, so assume $F\ne0$.
For $E=1$ the set in \eqref{eq:exception} is empty. For every $E$
it is contained in the set of common integral zeros of $F$ and
all its first partial derivatives. A nonzero univariate polynomial
has only finitely many zeros, regardless of their multiplicities.

For a nonconstant square-free polynomial in two variables, factor it
over $\overline{\Q}$. The factors are distinct by characteristic zero.
For each irreducible factor $f$ write $F=fG$ and choose a variable
$t_j$ with $\partial_j f\ne0$. Then $f\nmid\partial_j f$ by degree
and $f\nmid G$, so $f\nmid\partial_j F$. The singular locus thus
contains no curve component. Being a closed subset of a plane curve,
it is finite even over $\overline{\Q}$. Nonzero constants have no
zeros.
\end{proof}

To deduce the first assertion in the abstract from Theorem~\ref{main:shared},
in each non-exceptional monomial choose a variable that occurs to the
first power and in no other monomial, call it $y_i$, and collect all
remaining variables in $x$. Move the exceptional monomial to the
right-hand side, or take $c=0$ if there is none. Equations with at most
one nonzero monomial have solution sets which are unions of
coordinate hyperplanes, the empty set, or the whole space.

Theorem~\ref{main:shared} covers both equations in \eqref{eq:2open}.
Theorem~\ref{main:values} covers all seven equations in
\eqref{eq:2open}--\eqref{eq:2new}. For the two in \eqref{eq:2open},
take $zt$ and $x_4x_5$, respectively, as the monomial on the left.

\subsection{The role of the zero fibre}\label{sec:fibres}

In \eqref{eq:monomial-value} the condition $F(\rt)\ne0$ is equivalent to
$z x_1\cdots x_r\ne0$. The following lemma lets us impose this
condition while keeping all parameters unrestricted.

\begin{lemma}\label{lem:nonzero}
For every nonzero $F\in\Z[\rt]$, the set
$\{\rt\in\Z^n:F(\rt)\ne0\}$ is a single polynomial family
in $n+4$ parameters.
\end{lemma}
\begin{proof}
Choose $\mathbf b\in\Z^n$ with $F(\mathbf b)\ne0$. For independent
parameters $\mathbf a\in\Z^n$ and $\mathbf u\in\Z^4$, put
\[
 D=F(\mathbf a)^2-1-\sum_{j=1}^4 u_j^2,\qquad
 L=1+F(\mathbf b)^2D^2,\qquad
 \mathbf T(\mathbf a,\mathbf u)=\mathbf b+L(\mathbf a-\mathbf b).
\]
If $D=0$, then $\mathbf T=\mathbf a$ and
$F(\mathbf a)^2=1+\sum_j u_j^2>0$. Otherwise $0<|F(\mathbf b)|<L$,
so $F(\mathbf T)\equiv F(\mathbf b)\not\equiv0\pmod L$.

Conversely, given $\rt$ with $F(\rt)\ne0$, take $\mathbf a=\rt$.
By Lagrange's four-square theorem we can write the nonnegative integer
$F(\rt)^2-1$ as $\sum_j u_j^2$. Then $D=0$, so $\mathbf T=\rt$.
\end{proof}

\begin{corollary}[Nonzero values]\label{cor:offzero}
For every $F\in\Z[\rt]$, the integer solutions of
\eqref{eq:monomial-value} with $F(\rt)\ne0$ form a finite union of
polynomial families.
\end{corollary}
\begin{proof}
For $F\equiv0$ the set is empty. Otherwise take $\mathbf T$ from
Lemma~\ref{lem:nonzero}. The polynomial $F(\mathbf T(\mathbf a,\mathbf u))$
has no integral zeros, so Theorem~\ref{main:values} applies to
\[
             \kappa z\prod_{i=1}^r x_i^{e_i}
                 =F(\mathbf T(\mathbf a,\mathbf u)).
\]
In each resulting family keep $z,x_1,\ldots,x_r$ and replace
$(\mathbf a,\mathbf u)$ by $\rt=\mathbf T(\mathbf a,\mathbf u)$.
Every output satisfies $F(\rt)\ne0$. Conversely, every solution with
$F(\rt)\ne0$ lifts to the displayed equation by Lemma~\ref{lem:nonzero},
with the same $z,x_1,\ldots,x_r$.
\end{proof}

\begin{corollary}[Integral zeros]\label{cor:zerofibre}
If the integral zeros of $F$ form a finite union of polynomial families,
then so do all integer solutions of \eqref{eq:monomial-value}, for every
$\kappa\ne0$ and all positive exponents $e_i$.
\end{corollary}
\begin{proof}
By Corollary~\ref{cor:offzero} it remains to treat $F(\rt)=0$.
Here at least one of $z,x_1,\ldots,x_r$ must vanish. For each of the
$N$ families parametrizing the integral zeros of $F$ and each choice
of a vanishing coordinate, set that coordinate equal to zero and take
the other $r$ as independent parameters. These $(r+1)N$ families
give exactly the solutions on the zero fibre.
\end{proof}

For example, Corollary~\ref{cor:zerofibre} applies to
$zy^2=(u^2-t^3)^2$ although \eqref{eq:exception} fails.
The integral zeros of $u^2-t^3$ are $(t,u)=(s^2,s^3)$ for $s\in\Z$.
Indeed, for $t\ne0$
the rational number $s=u/t$ satisfies $s^2=t$ and hence is integral.
The origin corresponds to $s=0$. At every other zero $2u\ne0$,
so $(u^2-t^3)^2$ has multiplicity two.

The converse of Corollary~\ref{cor:zerofibre} fails. Put $G=u^2-2t^2-1$.
By Corollary~\ref{cor:cases} the solutions of $yz=G$ form a finite
union of polynomial families. Yet $G=0$ has infinitely many integral
solutions, including those given by $u+\sqrt2\,t=(3+2\sqrt2)^j$ for
$j\ge1$. Every polynomial family on this curve is constant. Indeed,
\[
                     (u+\sqrt2\,t)(u-\sqrt2\,t)=1
\]
holds identically in the parameters, so both factors are units in a
polynomial ring over $\Q(\sqrt2)$ and hence constant.

For the equation $zy^2=G^2$, even the solutions with $z\ne0$ fail to
form a finite union of polynomial families. On any family with $y$
not identically zero, $z=(G/y)^2$ is a square in the rational function
field, hence in the polynomial ring over $\Q$ by unique factorization.
Such a family misses $z=2$. On a family with $y$ identically zero,
the preceding argument makes $u,t$ constant. Thus finitely many
families cannot reach all the points with $z=2$, $y=0$ and $G=0$.

\subsection{Method and organization}

We call a finite list of polynomial maps whose images together
equal a given set a \emph{cover} of the set. When we speak of
covering specified targets on an equation, the same maps may
attain other solutions of that equation. Equalities holding at all
integer inputs are polynomial identities, by the univariate root
bound applied successively to the parameters.

Sections~\ref{sec:basic}--\ref{sec:shared} prove Theorem~\ref{main:shared}.
We use Vaserstein's parametrization of $\SL_2(\Z)$ \cite[Theorem~1]{Vas}
and develop a variable-level version of the congruence factorization
of \cite[\S5]{Vas}. The proof also uses fixed denominators as in
\cite[Lemmas~2--3]{Frisch} and Gordan's lemma
\cite[Proposition~2.1.1(a)]{BGT}. Related work of Frisch and Lettl
\cite[Theorem~1]{FrischLettl} concerns integer-valued parametrizations
of affine cones over rational projective plane curves.

Section~\ref{sec:monomial} deduces Theorem~\ref{main:values} from
Theorem~\ref{thm:powers} on simultaneous divisibility. At a nonzero
product $\prod x_i^{e_i}$ we divide successively. When the product
vanishes, the equation leaves $z$ arbitrary. A Taylor coefficient
prescribes this missing value. Theorem~\ref{m:criterion} in
Section~\ref{sec:criterion} gives the exact criterion for a fixed
equation. We specialize it to plane curves and give an obstruction
for every monomial with a repeated factor.

The proof of Theorem~\ref{thm:powers} has three parts.
The diagram on page~\pageref{sec:proofmap} shows how they fit together.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item Sections~\ref{mv:sec:avoid} and~\ref{mv:sec:uniform} give
polynomial maps for coprimality conditions on polynomial values.
They use a construction in orders with varying multiplication tables.
\item Sections~\ref{sec:tools}--\ref{sec:resolution} reduce
simultaneous divisibility to producing points of varieties modulo
large primes, with the prime itself among the polynomial outputs.
Principalization of the ideal allows the exponent of each prime
in the target modulus to be arbitrarily large. A separate determinant
construction treats modulus zero.
\item Sections~\ref{sec:constants}--\ref{sec:transfer} prove the prime
generation theorem (Theorem~\ref{thm:allprime}) for every integral
variety over $\Q$. We embed points of bounded degree in fibres of
finite projections. The determinant of a multiplication map has
the desired prime factor and auxiliary factors forced by ideal
classes. We remove the latter using divisors on curves and their
Jacobians. Section~\ref{sec:elliptic} illustrates both determinant
divisions on the elliptic curve $y^2=x^3-x$.
\end{enumerate}
For univariate $F$, Section~\ref{sec:univariate} gives a shorter
proof of Theorem~\ref{main:values}. It uses only the zero-dimensional
case of prime generation and avoids all the geometry of
Sections~\ref{sec:embed}--\ref{sec:transfer}.

For the seven explicit parametrizations one can go directly from
Section~\ref{sec:multipartite} to Section~\ref{sec:examples}.

\section{Polynomial operations and algebraic inputs}\label{sec:basic}

We take empty products to be $1$.
Gcds are nonnegative, with $\gcd(0,n)=|n|$. A tuple is primitive (or unimodular) if
its coordinates have gcd $1$. For $a\ne0$, $v_p(a)$ is the exponent of $p$
in $|a|$, and we set $v_p(0)=+\infty$. For a number field $K$
write $\OO_K$ for its ring of integers and $\Nm$ for its norm to
$\Q$. For quadratic $K$ write $\bar\alpha$ for the conjugate of
$\alpha$, so $\Nm(\alpha)=\alpha\bar\alpha$. Ideal norms extend
multiplicatively from $\Nm(\mathfrak a)=[\OO_K:\mathfrak a]$ and
$\Nm((\alpha))=|\Nm(\alpha)|$. We use standard ideal arithmetic
and class field theory as in \cite{Marcus,Milne,Neukirch}.

For $P\in\Q[t_1,\ldots,t_\nu]^n$, the set
$P(\Z^\nu)\cap\Z^n$ is a \emph{rational polynomial family}
\cite[Chapter~1]{Grechuk}.
\begin{lemma}[Fixed denominators and congruences]\label{lem:filter}
Let $\mathbf t=(t_1,\ldots,t_\nu)$ and
$P\in D^{-1}\Z[\mathbf t]^n$, with $D\geq1$ fixed. The integral
values of $P$ on $\Z^\nu$ satisfying finitely many fixed coordinate
congruences form a finite union of polynomial families. The same holds
for fixed congruences on integer-polynomial expressions in the retained
coordinates and parameters.
\end{lemma}
\begin{proof}
This is the residue-class argument of \cite[Lemmas~2--3]{Frisch}.
The case without congruences is also \cite[Chapter~1]{Grechuk}.
Let $m_0>0$ be a common multiple of the congruence moduli. For every
$a\in\Z^\nu$, expansion gives
\[
P(a+Dm_0\mathbf u)-P(a)\in m_0\Z[\mathbf u]^n.
\]
Thus integrality and the required residues depend only on
$a\bmod Dm_0$. On each admissible class, $P(a+Dm_0\mathbf u)$ has
integer coefficients. The finitely many admissible classes give exactly
the desired values. For auxiliary expressions, append them as extra
coordinates, enlarge $D$ if necessary, apply the same argument, and
project to the desired coordinates.
\end{proof}

\begin{remark}[Polynomial quotients]\label{rem:quotients}
Polynomial identities persist under every residue substitution above.
There are two different reasons why a displayed quotient may be
polynomial.
A quotient by a variable polynomial, such as $(A-a)/P$, denotes a quotient proved to lie in
the integer polynomial ring, \emph{before} parameter specialization. For
example, if a construction gives $A-a=P^2H$, we define $(A-a)/P=PH$.
It then has value zero when $P=0$. All parameter substitutions are
allowed, including those at which a displayed polynomial denominator
vanishes. Congruences between polynomials mean ideal divisibility in
their polynomial ring. Division by a fixed nonzero integer uses
Lemma~\ref{lem:filter}. Retaining the admissible residue classes
gives an expression with integer coefficients. For a varying
modulus we establish the congruence algebraically. Rational auxiliary coordinates need not be
made integral when only their final polynomial combinations are required
as outputs.
\end{remark}

\subsection{B\'ezout identities}
For $A,B\in\R=\Z[\bvec u]$, we use B\'ezout coefficients
$R,S\in\R$ satisfying $AR+BS=1$ as a polynomial identity.
For a tuple $(A_1,\ldots,A_s)$, the corresponding identity is
$\sum_i A_iR_i=1$ with $R_i\in\R$.
These identities mean that the polynomials generate the unit ideal. Merely
having no common nonunit factor alone would not suffice.
The following elementary identities will be used repeatedly. From
$AR+BS=1$ and $A'=A+BH$ one obtains
\begin{equation}\label{eq:witness-shift}
A'R+B(S-RH)=1.
\end{equation}
From $AR+BS=1$ and $AU+CV=1$ one obtains
\begin{equation}\label{eq:witness-product}
A(R+U-ARU)+BCSV=1.
\end{equation}
The second identity follows by expanding
$(1-AR)(1-AU)=BCSV$. It combines the identities for $(A,B)$ and $(A,C)$ into one for
$(A,BC)$. Swapping the two roles gives the analogous operation for a
product in the first slot.
If $A=A_1A_2$, a B\'ezout identity for $(A,B)$ gives one for $(A_1,B)$ by replacing
$R$ with $A_2R$.

\begin{lemma}[Raising prescribed powers]\label{lem:powers}
If $X=\prod_i x_i$, $Y=\prod_j y_j$ and $XR+YS=1$ polynomially, then
$A=\prod_i x_i^{e_i}$ and $B=\prod_j y_j^{f_j}$ have polynomial
B\'ezout identities for any fixed positive exponents.
\end{lemma}
\begin{proof}
For nonempty products put $E=\max_i e_i$, $F=\max_j f_j$.
In the expansion of $1=(XR+YS)^{E+F-1}$ every term is divisible by $A$ or by $B$,
so grouping terms gives the B\'ezout identities. An empty product equals $1$.
\end{proof}
\begin{lemma}[Automatic polynomial witnesses]\label{lem:witness}
Let $f_1,\ldots,f_l\in\Z[v_1,\ldots,v_N]$ have gcd one at every
integer input. There is a fixed positive integer $M$, depending only on
the $f_j$, such that on each branch $v=b+Mu$, with
$b\in\{0,\ldots,M-1\}^N$, there are $g_j\in\Z[u]$ satisfying
$\sum_j f_j(b+Mu)g_j(u)=1$ as a polynomial identity.
\end{lemma}
\begin{proof}
If their ideal over $\Q$ were proper, there would be a common algebraic zero, by the weak
Nullstellensatz. Express its coordinates in a primitive integral element $\alpha$ of a number
field, with fixed rational denominators. After clearing denominators the vanishing identities
hold modulo the minimal polynomial of $\alpha$. By Schur's theorem on prime divisors of
polynomial values \cite{Schur}, that minimal polynomial has a root modulo some prime avoiding
all the finitely many denominators. Reduction gives a common zero modulo that prime,
contradicting the hypothesis on integer representatives. Hence there is an integer-polynomial
identity $\sum f_j h_j=M$ with a fixed positive integer $M$. On each branch $v=b+Mu$, choose
constants $c_j$ with $\sum c_jf_j(b)\equiv1\pmod M$. Then $\sum c_j f_j(b+Mu)=1+M R(u)$.
Subtract $R$ times the identity for $M$. This gives the desired witness. The case of a rational
zero is included by taking a linear minimal polynomial.
\end{proof}
The witnesses are computable. A Gr\"obner-basis calculation over $\Q$,
with ideal-membership coefficients, gives $\sum f_jh_j=M$ after
clearing denominators. Extended Euclidean calculations on the finitely
many residue classes then give the $c_j$ and the displayed construction
of the $g_j$.

\paragraph{Composition of families.}
When an existing tuple $P(\mathbf v)$ of outputs is used in
another construction, we keep the old parameters as additional
coordinates. A continuation consists of finitely many polynomial
maps $(\mathbf v(\mathbf w),P(\mathbf v(\mathbf w)),Q(\mathbf w))$.
To show coverage it suffices to recover each required old
specialization together with the specified new values. This rule
iterates by substitution. If the new construction uses only free
parameters and fixed filters, the change to the old parameters is
just a residue substitution. A coprimality test may require a more
general polynomial substitution. In every case, after the
substitutions only unrestricted integer parameters remain.

\subsection{A congruence-compatible matrix completion}
\begin{lemma}[Lifting a primitive column]\label{lem:column}
Let $m_0>0$ and $H_0\in\SL_2(\Z)$. If the primitive column $(a,c)^T$ is
congruent modulo $m_0$ to the first column of $H_0$, it has a completion
$H_1\in\SL_2(\Z)$ satisfying $H_1\equiv H_0\pmod{m_0}$.
\end{lemma}

\begin{proof}
Choose any determinant-one completion $H$ of $(a,c)^T$. Modulo $m_0$ the
matrix $H^{-1}H_0$ has first column $(1,0)^T$ and determinant 1, so it has
form $\left(\begin{smallmatrix}1&h\\0&1\end{smallmatrix}\right)$.
Choose an integer representative of $h$ and set
$H_1=H\left(\begin{smallmatrix}1&h\\0&1\end{smallmatrix}\right)$.
This preserves the first column and gives the required congruence.
For $m_0=1$ the condition is vacuous and the proof still applies.
\end{proof}

In particular, if two primitive integer columns agree modulo a nonzero
integer $q$, a matrix congruent to $\Id$ modulo $|q|$ in $\SL_2(\Z)$
carries one to the other. This follows by completing the first column
and applying Lemma~\ref{lem:column} to the second.

\begin{lemma}[Polynomial matrix Chinese remainder operation]\label{lem:crt}
If $A,B\in\SL_2(\Z[v])$ and integer polynomials $m,n$ have gcd one at every integer input, after
finite fixed residue substitutions there is $C\in\SL_2(\Z[v])$ satisfying $C\equiv A\pmod m$ and
$C\equiv B\pmod n$ as polynomial congruences.
\end{lemma}
\begin{proof}
After applying Lemma~\ref{lem:witness}, obtain a polynomial $e$ congruent to one modulo $m$ and
zero modulo $n$. Put $G=AB^{-1}$. A polynomial path of determinant one from $\Id$ to $G$ is given by
$G_\lambda=G(\lambda v)G(0)^{-1}E(\lambda)$, where
$G(\lambda v)$ means substituting $\lambda v_i$ for every parameter
$v_i$, and $E(\lambda)$ interpolates from $\Id$
to $G(0)\in\SL_2(\Z)$ by a fixed elementary decomposition, scaling each elementary parameter by
$\lambda$. Since $G_\lambda-G_1$ is polynomially divisible by
$\lambda-1$ and $G_\lambda-I_2$ by $\lambda$, we have
$G_e\equiv G\pmod m$ and $G_e\equiv I_2\pmod n$.
Thus $C=G_eB$ has the required congruences. If $m,n$ already generate
the unit ideal as polynomials, their B\'ezout identity
gives $e$ directly and no subdivision is needed.
\end{proof}

\begin{lemma}[Gordan's lemma {\cite[Proposition~2.1.1(a)]{BGT}}]\label{lem:cone}
For a rational polyhedral cone $C\subseteq\mathbb R_{\geq0}^n$, the
additive monoid $C\cap\Z^n$ has finitely many generators.
\end{lemma}

\begin{lemma}[Solutions of a linear equation]\label{lem:rowcompletion}
Let $s\geq1$, let $\mathbf t=(t_1,\ldots,t_\nu)$, and suppose
$A_i,R_i,H\in\Z[\mathbf t]$ satisfy $\sum_{i=1}^s A_iR_i=\Lambda$,
where $\Lambda>0$ is fixed. The set
\[
 \left\{(\mathbf t,\mathbf y)\in\Z^\nu\times\Z^s:
       \sum_{i=1}^s A_i(\mathbf t)y_i=H(\mathbf t)\right\}
\]
is a finite union of polynomial families. More explicitly, it consists
of the integral values of the map
$(\mathbf t,\mathbf v)\mapsto(\mathbf t,\mathbf y)$ defined by
\begin{equation}\label{eq:rowcompletion}
y_i=\frac{HR_i}{\Lambda}+v_i
       -\frac{R_i}{\Lambda}\sum_{j=1}^s A_jv_j,
 \qquad \mathbf v=(v_1,\ldots,v_s)\in\Z^s,
\end{equation}
with $\mathbf t\in\Z^\nu$.
\end{lemma}
\begin{proof}
Summing verifies the equation. For any prescribed solution take $v_i=y_i$. The formula returns the target. Lemma~\ref{lem:filter} retains integral
outputs and removes the fixed denominator $\Lambda$.
\end{proof}

\section{A polynomial matrix with variable congruence level}\label{sec:matrix}
For $q>0$ write $\Gamma(q)=\{M\in\SL_2(\Z):M\equiv I_2\bmod q\}$
and set $\Gamma(0)=\{I_2\}$. Vaserstein \cite[Theorem~13]{Vas}
parametrizes each fixed $\Gamma(q)$. Here we need a single matrix
that depends polynomially on $q$, even when $q$ itself is a
polynomial in earlier parameters. Following the row operations of
\cite[\S5]{Vas}, we give a self-contained proof of the
factorization needed here.

\subsection{The factors}
Write
\[
 U(t)=\begin{pmatrix}1&t\\0&1\end{pmatrix},\quad
 L(t)=\begin{pmatrix}1&0\\t&1\end{pmatrix},\quad
 J=\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\]
For a fixed $q\ge2$ abbreviate $U_q(t)=U(qt)$, $L_q(t)=L(qt)$.
Let $D_j$ and $C_j$ be the sets of alternating products of $j$
such matrices beginning with $U_q$ and $L_q$, respectively.
Their parameters are independent. All factors below lie in
\[
 G(q)=\left\{\begin{pmatrix}a&bq\\cq&d\end{pmatrix}\in\SL_2(\Z)
                    : a\equiv d\equiv1\bmod q^2\right\}.
\]
The diagonal congruences are preserved by multiplication and inversion.

For four independent integers put
\begin{equation}\label{eq:phi-four}
 F(a,c)=\begin{pmatrix}1-ac&a^2\\-c^2&1+ac\end{pmatrix},
 \qquad
 \Phi(a,b,c,d)=F(b,d)F(a,c)F(b,d)J^{-1}.
\end{equation}
This is a polynomial matrix of determinant one with $\Phi(I_2)=I_2$,
where $\Phi(M)$ means that we use the entries of $M$ in row order.
For $M=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$
of determinant one,
\begin{equation}\label{eq:phi-four-identity}
                          \Phi(M)=MM^T .
\end{equation}
Indeed conjugating $L(-1)U(1)L(-1)=J$ by $M$ gives the three
factors $F$ in \eqref{eq:phi-four}. Now use $M^{-1}=JM^TJ^{-1}$.

For a matrix $V$ of four indeterminates put $W=\Phi(I_2+eV)$ and set
\begin{equation}\label{eq:phi-five}
             \Psi(V,e)=\begin{pmatrix}W_{11}&eW_{12}\\
                                      W_{21}/e&W_{22}\end{pmatrix}.
\end{equation}
The quotient is a polynomial since $W=I_2$ at $e=0$.
In particular $\det\Psi=1$ holds also there.
We use the following four sets, each defined by the image of
the displayed polynomial matrix. In each line $a,b,c,d$ and, where
present, $\eta$ are free.
\begin{equation}\label{eq:level-blocks}
\begin{aligned}
 X_4&:\quad \Phi\left(\begin{pmatrix}1+q^2a&qb\\qc&1+q^2d\end{pmatrix}\right),
 & Z&:\quad\Psi\left(q\begin{pmatrix}a&b\\c&d\end{pmatrix},q\right),\\
 X&:\quad\Psi\left(\begin{pmatrix}a&qb\\qc&-a+ed\end{pmatrix},e\right),
                       \quad e=q^2\eta,
 &Y&:\quad X^T .
\end{aligned}
\end{equation}
For $X_4$, expansion modulo $q^2$ gives $I_2+q(b+c)
\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$.
For $Z$, $W-I_2$ is divisible by $q^2$ before we divide the
lower left entry by $q$. For $X$, $W-I_2$ is divisible by $e$ and
\[
            W_{21}/e\equiv V_{12}+V_{21}-2(V_{11}+V_{22})\pmod e
\]
by \eqref{eq:phi-four}. The trace of $V$ is $ed$, so the last
expression is divisible by $q$ after substitution. Thus every factor
takes values in $G(q)$. All factors are identically $I_2$ at $q=0$.

Here is how the factors act on rows. For $e\ne0$ write
\[
 M=\begin{pmatrix}A&Bqe^2\\Cq&D\end{pmatrix},\qquad
 M^\natural=\begin{pmatrix}A&Cqe^2\\Bq&D\end{pmatrix},
                    \qquad \det M=1 .
\]
Suppose either $q^2\mid e$ and $A\equiv D\equiv1\bmod e$,
or $e=q$ and $A\equiv D\equiv1\bmod q^2$.
In the first case $MM^\natural\in X$ and in the second
$MM^\natural\in Z$. Indeed conjugating $M$ by
$\diag(e,1)^{-1}$ gives $I_2+eV$ with off-diagonal entries
$eqB,eqC$. Writing its diagonal entries as $1+ea,1+ed'$ gives
$a+d'=e(q^2BC-ad')$, exactly the trace condition for $X$.
For $Z$ both $a,d'$ are multiples of $q$. Now apply
\eqref{eq:phi-four-identity} and conjugate back.
The same reasoning applies to $M^{-1}$ and
$(M^{-1})^\natural=(M^\natural)^{-1}$. Thus a right factor
in the indicated set carries $M$ to
\begin{equation}\label{eq:switch}
          M\bigl(M^{-1}(M^\natural)^{-1}\bigr)
            =(M^\natural)^{-1}
            =\begin{pmatrix}D&-Cqe^2\\-Bq&A\end{pmatrix}.
\end{equation}
In either case the congruence on one diagonal entry implies
the other by the determinant. We only invoke this calculation
with $e\ne0$. The polynomial maps themselves have no such restriction.

\subsection{Two row operations}
\begin{lemma}\label{lem:switch}
Let $c,e,\lambda\in\Z$. If a matrix in $G(q)$ has top row
$(A,cqe)$, right multiplication by a suitable element of
$D_3 X D_2$ gives the indicated bottom row.
\[
\begin{array}{c|c}
  \text{hypothesis}&\text{bottom row}\\ \hline
  A=1+\lambda q^2 e &(\epsilon cq,A),\quad\epsilon=\pm1
                   \ \text{prescribed}\\
  A=1+\lambda e,\quad q^2\mid e,\quad\lambda\equiv1\bmod q^2
                   &(cq,A)
\end{array}
\]
If the matrix has bottom row $(cqe,A)$, right multiplication by a
suitable element of $C_3 Y C_2$ gives top row $(A,\epsilon cq)$
in the first case, with either prescribed sign, and $(A,cq)$
in the second.
\end{lemma}
\begin{proof}
If $e=0$, then $A=1$ and a single $L_q$ sets the bottom left
entry as required. Otherwise write $A=1+\lambda k e$, where
$k=q^2$ or $1$, and take $\epsilon=1$ in the second case.
Choose $u$ so that $c_1=c+uA$ is a signed odd prime, prime to $q$,
and $\epsilon\lambda$ is a square modulo $|c_1|$.
Indeed, the determinant gives $(A,cqe)=1$, so $(A,c)=1$.
For $\lambda\ne0$, seek a positive prime $P$ congruent to
$1$ modulo $4|\lambda|$ and to either $c$ or $-c$ modulo $|A|$.
Since $(A,\lambda)=1$, the gcd of the moduli is $(A,4)$.
For odd $A$ either sign works. For even $A$ the determinant forces
$c$ odd, so we may choose the sign giving $\pm c\equiv1\bmod4$.
In all cases the two classes agree modulo $(A,4)$ and give a unit
class modulo the least common multiple. Dirichlet's
theorem gives $P$ avoiding $2q\lambda$. Quadratic reciprocity
gives the square condition, including the factor $2$ when
$\lambda$ is even since then $P\equiv1\bmod8$. Use $c_1=\pm P$
with the corresponding sign. If $\lambda=0$, then $A=1$ and
any odd prime avoiding $q$ works.

Choose a nonzero integer $s$ such that
\[
       \lambda k+c_1q^2 v=\epsilon s^2\qquad(v\in\Z).
\]
For $k=q^2$ choose $s/q$ divisible by $q$ with
$(s/q)^2\equiv\epsilon\lambda\bmod |c_1|$ by CRT.
Thus $q^2\mid s$. For $k=1$ choose
$s\equiv1\bmod q^2$ and $s^2\equiv\lambda\bmod |c_1|$ by CRT.
Right multiplication by $U_q(eu)L_q(v)U_q(-ec_1)$ changes
the top row successively to
\[
 (A,c_1qe),\quad (A',c_1qe),\quad
 (A',-\epsilon c_1q(se)^2),\qquad A'=1+\epsilon s^2 e .
\]
In both cases $q^2\mid se$ and $A'\equiv1\bmod se$.
Use \eqref{eq:switch} with parameter $se$ to obtain bottom row
$(\epsilon c_1q,A')$. Multiplication by $U_q(-\epsilon ev)L_q(-\epsilon u)$
gives $(\epsilon cq,A)$.

For the bottom-row assertion, conjugation by $J$ sends the bottom
row $(cqe,A)$ to the top row $(A,-cqe)$. Apply the operation just
proved with $-c$ in place of $c$. Conjugating back sends the new
bottom row $(-\epsilon cq,A)$ to the top row $(A,\epsilon cq)$.
Conjugation interchanges upper and lower shears up to signs.
For the switch factor $S=M^{-1}(M^\natural)^{-1}$ in
\eqref{eq:switch}, we have $S^{-1}=M^\natural M\in X$ by
applying the same construction to $M^\natural$. Hence
$J^{-1}SJ=(S^{-1})^T\in Y$.
\end{proof}

We also need a reciprocity operation. If the top row is
$(A,\epsilon Bq)$ with $A,B\equiv1\bmod q^2$, put
$c=(B-A)/q^2$. On the right, alternate three copies of $U_q(-\epsilon)$
with two applications of \eqref{eq:switch} at $e=q$. Insert
one \emph{left} multiplication by $U_q(\epsilon)$ just before
the second switch. We track the indicated row.
\begin{align*}
 \text{top }(A,\epsilon Bq)&\ \longrightarrow\
       \text{top }(A,\epsilon cq^3)
       \ \longrightarrow\ \text{bottom }(-\epsilon cq,A)\\
 &\ \longrightarrow\ \text{bottom }(-\epsilon cq,B)
       \ \longrightarrow\ \text{top }(B,\epsilon cq^3)
       \ \longrightarrow\ \text{top }(B,-\epsilon Aq).
\end{align*}
To check that the second switch is legal, write the top row
just after the first switch as $(D,-kq^3)$. After the next
right shear and the left shear the top right entry is
$-kq^3+\epsilon q(B-D)$, divisible by $q^3$. The left shear
does not change the bottom row being tracked. As it commutes
with all right multiplications, it may be placed at the start.
Conjugating by $J$, we obtain the following rule for bottom rows.
A row $(\epsilon Bq,A)$ becomes $(-\epsilon Aq,B)$ by a left
$L_q(\epsilon)$ and right factors in $C_1 Z^T C_1 Z^T C_1$.
Indeed conjugation sends that row to the top row
$(A,-\epsilon Bq)$, so one uses the preceding calculation
with the opposite sign.

\subsection{From powers to a fixed product}\label{sec:powers}
We first reduce a power of
$\alpha=\left(\begin{smallmatrix}a&bq\\cq&d\end{smallmatrix}\right)
\in G(q)$. For $m\ge1$ put
\[
 B=\alpha^m=fI_2+g\alpha
     =\begin{pmatrix}A&B_1 q\\g c q&f+gd\end{pmatrix},
 \qquad B_1=gb,\quad A=f+ga ,
\]
by the Cayley--Hamilton theorem. We claim that $(bq,a^{2m})$
occurs as the bottom row of a matrix in
\begin{equation}\label{eq:powerrow}
 D_1 X_4\,\alpha^{2m}\,D_3 X D_4 Y C_6 X D_3 .
\end{equation}

Indeed by the first case of Lemma~\ref{lem:switch} with $e=1$
choose $\rho\in D_3 X D_2$ with
\[
        B\rho=\begin{pmatrix}D'&C'q\\B_1q&A\end{pmatrix}.
\]
Put $\theta=(BB^T)^{-1}\in X_4$ by \eqref{eq:phi-four-identity}
applied to $B^{-T}$. As $\theta B=B^{-T}$ has bottom row
$(-B_1q,A)$, there is $\delta\in D_1$ with
$\delta\theta B=\left(\begin{smallmatrix}D'&-C'q\\-B_1q&A\end{smallmatrix}\right)$.
Indeed two matrices in $G(q)$ with equal bottom rows differ by
left multiplication by an upper shear in $D_1$. Thus
$\delta\theta B^2\rho$ has bottom row
\[
 (B_1 q E,\,1+AE),\qquad E=A-D',\qquad
                1+AE=A^2-B_1 C'q^2 .
\]
Since $q^2\mid E$ and $A\equiv1\bmod q^2$, the bottom-row
form of Lemma~\ref{lem:switch}, second case, applies with
$(c,e,\lambda)=(B_1,E,A)$. It gives top row $(1+AE,B_1q)$,
using just one upper shear if $E=0$.
A further $L_q(C')$ gives $(A^2,B_1q)$.
Here the right factors so far lie in $D_3 X D_4 Y C_3$,
since $D_2 C_3=D_4$ and $C_2 C_1=C_3$.

The determinant of $B$ gives
\[
       A^2-1=g\bigl(f(a-d)+g(a^2-1)\bigr).
\]
The expression in parentheses is divisible by $q^2$. We can
therefore apply the first case of Lemma~\ref{lem:switch} with
$e=g$ to obtain bottom row $(bq,A^2)$. Finally $A\equiv a^m\bmod bq^2$
by multiplying powers of $\alpha$ and tracking the top left entry.
Hence a right $U_q$ replaces $A^2$ by $a^{2m}$. For $b=0$
the two entries are already equal. Since $C_3 D_3=C_6$ and
$D_2 D_1=D_3$, this proves \eqref{eq:powerrow}.

Suppose now that $|b|,|c|$ are odd primes prime to $q$ with
$\gcd(|b|-1,|c|-1)=2$. Choose $m,n>0$ with
\[
   (|b|-1)/2\mid m,\qquad (|c|-1)/2\mid n,\qquad n-m=1 .
\]
This is possible since the two divisors are coprime.
As $a$ is prime to $bc$ by the determinant,
Fermat's theorem and $a\equiv1\bmod q^2$
give $a^{2m}\equiv1\bmod bq^2$ and $a^{2n}\equiv1\bmod cq^2$.
A matrix $\sigma$ in \eqref{eq:powerrow} with the indicated bottom
row and top left entry $r$ satisfies $r\equiv1\bmod |b|$ by its
determinant. Also $r\equiv1\bmod q^2$, so $(b,q)=1$ gives
\[
        \sigma=U\left(\frac{r-1}{bq}\right)L(bq)
                  U\left(\frac{a^{2m}-1}{bq}\right)\in D_3 .
\]
Writing out the factors used for $\sigma$ gives
\[
 \sigma=\delta\theta\,\alpha^{2m}\rho'
 \quad\Longrightarrow\quad
 \alpha^{-2m}=\rho'\sigma^{-1}\delta\theta ,
\]
where $\delta\in D_1$, $\theta\in X_4$ and
$\rho'\in D_3 X D_4 Y C_6 X D_3$. The last factor is $\theta$
itself, so we need no closure of $X_4$ under inversion. Merging $D_3D_3^{-1}D_1=D_5$ gives
\[
       \alpha^{-2m}\in\mathcal B,\qquad
       \mathcal B=D_3 X D_4 Y C_6 X D_5 X_4 .
\]
Applying the same argument to $\alpha^T$ and $n$ gives
$\alpha^{2n}\in\mathcal B^{-T}$, where
$\mathcal B^{-T}=\{M^{-T}:M\in\mathcal B\}$. Thus
$\alpha^2\in\mathcal B\mathcal B^{-T}$.

\paragraph{Matching an arbitrary matrix.}
Let $\beta\in G(q)$ have bottom row $(u q,v)$. If $u=0$, then
$\beta\in D_1$. Otherwise choose $a=v+u q^2 t$ with $|a|$ prime
congruent to $3\bmod4$. This is possible by Dirichlet's theorem,
using $(v,uq)=1$ and choosing the sign of $a$ to make the two
residues compatible modulo $\gcd(4,uq^2)$. The bottom row of
$\beta U_q(t)$ is $(u q,a)$. Since $-1$ is a nonsquare modulo $|a|$,
there are $\epsilon=\pm1$ and a nonzero class $b$ with
$u\equiv\epsilon b^2 q^2\bmod |a|$. Choose the sign of this class
so $b\not\equiv1\bmod |a|$. Take a positive prime $b$ in the
chosen class with $b\equiv3\bmod4$ and $b\nmid q$. Now choose
an odd prime $c$ avoiding $q$ with
\[
     c\equiv-(bq^2)^{-1}\bmod |a|,\qquad
     c\equiv2\bmod s\quad\text{for every odd prime }s\mid b-1.
\]
The moduli are coprime and the classes are units. These two choices
again use Dirichlet's theorem. They give $\gcd(b-1,c-1)=2$ and
\[
   \alpha=\begin{pmatrix}a&bq\\cq&(1+bcq^2)/a\end{pmatrix}
         \in G(q).
\]
Put $t'=(\epsilon b^2q^2-u)/a\in\Z$. The bottom row of
$\beta U_q(t)L_q(t')$ is $(\epsilon b^2q^3,a)$.

We produce the same row starting from $\alpha^2$. Set
$\theta'=(\alpha^T\alpha)^{-1}\in X_4$. The top row of
$\alpha^2\theta'=\alpha\alpha^{-T}$ is
\[
        (A_0,a(b-c)q),\qquad A_0=1+b(c-b)q^2=ad-b^2q^2 ,
\]
where $d=(1+bcq^2)/a$. Here $b\ne c$, since otherwise
$(bq)^2\equiv-1\pmod{|a|}$, impossible for a prime
$|a|\equiv3\bmod4$. The first case of Lemma~\ref{lem:switch}
with $e=b-c$ gives bottom row $(\epsilon a q,A_0)$.
The reciprocity operation, including its left $L_q(\epsilon)$,
gives $(-\epsilon A_0 q,a)$, and
$L_q(\epsilon d)$ gives $(\epsilon b^2q^3,a)$.
Matching the bottom rows requires one more upper shear on the
left, giving $D_2$ together with $L_q(\epsilon)$. On the right,
the first lower shear of reciprocity merges with the last shear
of $D_3 X D_2$. Write $L_q(s)$ for the last shear of reciprocity.
After undoing the two right shears on $\beta$, the product ends in
\[
 L_q(s)L_q(\epsilon d)L_q(-t')U_q(-t)
       = L_q(s+\epsilon d-t')U_q(-t)\in C_2 .
\]
We have proved
\begin{equation}\label{eq:uniform-G-word}
 G(q)=D_2\,\mathcal B\,\mathcal B^{-T}\,
                  X_4 D_3 X D_2 Z^T C_1 Z^T C_2 .
\end{equation}
The reverse inclusion holds factor by factor. Each set contains
$I_2$, so the product covers the case $u=0$ as well.

\paragraph{Polynomial map and parameter count.}
Take independent parameters in every factor of \eqref{eq:uniform-G-word}.
Inversion and transposition are polynomial on $\SL_2$.
The eight factors of $\mathcal B$ use
$3+5+4+5+6+5+5+4=37$ parameters, and $\mathcal B^{-T}$ uses
another $37$. The remaining factors use $2+4+3+5+2+4+1+4+2=27$.
Thus the product $\mathcal P$ has $37+37+27=101$ parameters and
\begin{equation}\label{eq:uniform-G-image}
               \mathcal P(q;\Z^{101})=G(q)\qquad(q\ge2).
\end{equation}

\subsection{The full congruence subgroup and levels zero and one}
To pass from $G(q)$ to $\Gamma(q)$ we need to adjust the
two diagonal entries modulo $q^2$. For a free integer $h$ put
\[
T(q,h)=L(1)U(qh)L(-1)=
 \begin{pmatrix}1-qh&qh\\-qh&1+qh\end{pmatrix},\qquad
Q(q;\theta,h)=\mathcal P(q;\theta)T(q,h).
\]
Then $Q\in\SL_2(\Z[q,\theta,h])$, $Q-I_2$ is divisible by $q$,
and $Q(q;\Z^{102})=\Gamma(q)$ for $q\geq2$. To see surjectivity,
write the diagonal of $g\in\Gamma(q)$ as
$(1+q\lambda,1+q\mu)$. Its determinant gives
$\lambda+\mu\equiv0\pmod q$. Choose $h\equiv-\lambda\pmod q$.
The diagonal of $gT(q,h)^{-1}$ is then $(1,1)$ modulo $q^2$, so
this matrix belongs to $G(q)$ and is attained in
\eqref{eq:uniform-G-image}. This verifies directly the extra-parameter
step underlying \cite[Corollary~5.11]{Vas}.

\begin{lemma}[Uniform congruence parametrization]\label{lem:uniform}
There is $\mathcal K\in\SL_2(\Z[q,\vartheta_1,\ldots,\vartheta_{106}])$
such that $\mathcal K-I_2$ is polynomially divisible by $q$ and
$\mathcal K(q;\Z^{106})=\Gamma(|q|)$ for every integer $q$, including zero.
\end{lemma}
\begin{proof}
With the $102$-parameter map $Q$ above and four free integers $t,u,v,w$, set
\begin{equation}\label{eq:uniform-K}
\mathcal K(q;\vartheta)=Q(qt;\theta,h)\,U(qu)L(qv)U(qw).
\end{equation}
All four factors are polynomially congruent to $I_2$ modulo $q$.
For $|q|\ge2$ take $t$ with $qt=|q|$ and set $u=v=w=0$.
For $q=\pm1$ take $t=2q$, so $qt=2$. The first factor then covers $\Gamma(2)$.
The six classes in $\SL_2(\mathbb F_2)$ have representatives
$I_2,U,L,UL,LU,ULU$, where $U=U(1)$ and $L=L(1)$. All six occur
in the last three factors. Thus the product covers $\SL_2(\Z)$.
At $q=0$ the formula is identically $I_2$.
\end{proof}

\section{Pairwise coprime block products}\label{sec:multipartite}
All the B\'ezout identities in this section hold in the integer
polynomial ring, before specialization.

\begin{lemma}[A primitive column with prescribed residues]\label{lem:protected}
Let $a,w,P,Q\in\R=\Z[s_1,\ldots,s_N]$. Suppose each of $(a,P)$,
$(w,Q)$ and $(P,Q)$ generates the unit ideal. With $106$ new free
integer parameters one can construct a polynomial determinant-one
matrix whose first column $(A,u)^T$ is congruent to $(a,w)^T$
modulo $PQ$. At each specialization its first columns range over
all primitive integer columns in that residue class. Modulo zero,
the condition means equality.
\end{lemma}
\begin{proof}
Choose polynomial inverses $r$ of $a$ modulo $P$ and $s$ of $w$
modulo $Q$ from the given B\'ezout identities. Put $x=(w-1)r$ and
$y=(a-1)s$. The matrices
\[
H_P=\begin{pmatrix}a&-1\\1+ax&-x\end{pmatrix},\qquad
H_Q=\begin{pmatrix}1+wy&y\\w&1\end{pmatrix}
\]
have determinant one. Their first columns are $(a,w)^T$ modulo
$P$ and $Q$, respectively. These two moduli generate the unit ideal
by hypothesis. Lemma~\ref{lem:crt} therefore gives
a single polynomial matrix $H$ agreeing with both, without subdivision.
Its first column has the required residue modulo $PQ$ since
comaximal ideals intersect in their product. Take $\mathcal K(PQ;\vartheta)H$.
For $PQ\ne0$, Lemmas~\ref{lem:column} and~\ref{lem:uniform} give
every primitive column with the same residue. For $PQ=0$ the first
column of $H$ equals $(a,w)^T$ and $\mathcal K(0)=I_2$.
\end{proof}

In particular $(A,P)$ generates the unit ideal by
\eqref{eq:witness-shift}, and $(A,u)$ does so by the determinant.
Equation~\eqref{eq:witness-product} gives a polynomial B\'ezout
identity for $(A,Pu)$. Whenever $\gcd(a,w)=1$ at a specialization,
the original column $(a,w)^T$ itself is attained.

\begin{proposition}[Pairwise coprime products]\label{thm:multipartite}
Partition $N$ coordinates into blocks $I_1,\ldots,I_h$, and put
$X_j(x)=\prod_{\nu\in I_j}x_\nu$. There is an integer-polynomial map
$\Phi$ on unrestricted integer parameters whose image is exactly
\[
 \{x\in\Z^N:\gcd(X_i(x),X_j(x))=1\text{ for }i<j\}.
\]
There are polynomial outputs $R_{ij},S_{ij}$ with
$X_i(\Phi)R_{ij}+X_j(\Phi)S_{ij}=1$ identically for every $i<j$.
\end{proposition}
\begin{proof}
It suffices to maintain a polynomial B\'ezout identity for each pair
of coordinates in different blocks. These identities combine to give
the product identities by \eqref{eq:witness-product}. Order the
coordinates block by block, starting with the first block free. When a
new coordinate $a$ of block $k$ is added as a free integer, every
existing coordinate lies in blocks $1,\ldots,k$. Retain the identities
among the existing coordinates and visit those in blocks
$1,2,\ldots,k-1$ in increasing block order, using a fixed order within
each block.

At the coordinate $w$ of block $j$, let $P$ be the product of the
coordinates already visited, and $Q$ the product of all coordinates
in blocks strictly after $j$, omitting $a$ itself. The pair $(a,P)$
has a B\'ezout identity from the preceding visits. Each coordinate
in $P$ and also $w$ belongs to a different block from every coordinate
in $Q$. Thus $(P,Q)$ and $(w,Q)$ have identities from the old pairs.
Empty products cause no exception. Apply Lemma~\ref{lem:protected}
and replace $(a,w)$ by its first column $(A,u)$. This supplies the
new identity for the visited pair. The congruences modulo $P$ preserve
all previous identities between $a$ and visited coordinates. They
also preserve the identities between $w$ and earlier blocks.
The congruences modulo $Q$ preserve those between $w$ and later
blocks. Every other old pair is unchanged. Polynomial witnesses for
each preservation follow from \eqref{eq:witness-shift}.

For a prescribed target, attain the old coordinates by induction
and start $a$ at its target value. At each visit the target pair is
primitive, so the lemma can return both coordinates exactly. This
proves coverage, also when some target coordinates vanish. The number
of visits is fixed by the block sizes, and each visit uses a single
polynomial matrix. Hence the construction gives one polynomial map.
\end{proof}

\begin{remark}
Both entries of the column are allowed to move. Suppose
one tried to cover all coprime pairs by finitely many maps
$(W,\mathbf v)\mapsto(A(W,\mathbf v),W)$, with $W$ retained as an
unrestricted free parameter. At $W=0$, each polynomial
$A(0,\mathbf v)$ takes only the values $\pm1$ and is therefore constant.
Thus each map has $A\equiv1$ or $-1\pmod W$ and misses the pair
$(2,5)$. The simultaneous column operation avoids this obstruction.
Its coverage proof can still return any prescribed primitive target
pair exactly.
\end{remark}

\section{Proof of Theorem A}\label{sec:shared}
\begin{lemma}[Monomials omitting a block]\label{lem:omitblock}
Suppose the products $P_1,\ldots,P_h$ of disjoint blocks of polynomial
coordinates have polynomial pairwise B\'ezout identities. Let
$B_1,\ldots,B_s$, with $s\geq1$, be monomials with coefficients $1$ or $-1$ in these coordinates. Suppose that for
each block $j$ at least one $B_{i(j)}$ contains no coordinate of block $j$.
Then $B_1,\ldots,B_s$ have polynomial B\'ezout identities.
\end{lemma}

\begin{proof}
Choose $E\ge1$ at least as large as every exponent in the $B_i$.
For every pair of blocks choose a B\'ezout identity between $P_j^E$
and $P_k^E$ by Lemma~\ref{lem:powers}, and multiply all these
identities. Each term of the expansion contains $P_j^E$ for all
but at most one index $j$, since the factor for a pair supplies one
of its two indices. If the missing index is $k$, the term is a
multiple of $B_{i(k)}$. If none is missing, use any $B_i$.
Grouping terms gives the identity. With one block the omitted monomial is a unit. With no blocks every
monomial is a unit.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:shared}]
Write $e_i$ for the exponent vector of $M_i$, including $i=0$.
First consider targets with all $x_k\ne0$. For $1\le i\le s$ put
\[
E_i=\{v\in\mathbb R_{\ge0}^n:e_i\cdot v\le e_j\cdot v
                         \text{ for }1\le j\le s\}.
\]
We first separate the fixed factors coming from $c$. For $c\ne0$
take the Hilbert basis, given by Gordan's lemma, of each cone
\[
 \{(v,t):v\in E_i,\ t\ge0,\ (e_i-e_0)\cdot v\le t\}.
\]
Write $(g,0)$ for its generators of last coordinate zero. Give each
generator $(g,t_g)$ with $t_g>0$ a positive integer $d_{ig}$, with the
single fixed product $\prod_{i,g:t_g>0}d_{ig}^{\,t_g}=|c|$.
There are finitely many choices. Generators with $g=0$ (in particular
$(0,1)$) are retained because they may absorb prime factors of $c$ but do not
alter the coordinates. Set
$h_k=\prod_{i,g:t_g>0}d_{ig}^{\,g_k}$.
When $c=0$, take $h_k=1$ and use $(g,0)$ for the generators of
$E_i$ itself, with a zero appended.

Here is why these choices suffice. At a prime $p$, let
$v=(v_p(x_1),\ldots,v_p(x_n))$ and select an $i$ minimizing
$e_i\cdot v$. If $c\ne0$, the equation implies
$e_i\cdot v\le e_0\cdot v+v_p(c)$, since every term on the left is
divisible by $p^{e_i\cdot v}$. Decompose $(v,v_p(c))$ in the chosen
cone. For $c=0$ just decompose $v$ in $E_i$. Multiplying the assigned
prime powers for each generator gives the stated constants $d_{ig}$
and positive integers $u_{ig}$ for the generators $(g,0)$.
The products of the $u_{ig}$ in different blocks $i$ are coprime,
because each prime was assigned to only one block. Only the primes
in $c\prod_k x_k$ need be considered when $c\ne0$, and only the
primes in $\prod_k x_k$ when $c=0$.

Apply Proposition~\ref{thm:multipartite} with blocks indexed by
$i=1,\ldots,s$. Block $i$ consists of the coordinates $u_{ig}$ for
the generators $(g,0)$ of its cone. Empty blocks are allowed and have
product $1$, as required also in Lemma~\ref{lem:omitblock}.
Now allow these polynomial outputs $u_{ig}$ to vary and fix signs
$\varepsilon_k=\pm1$. Write
$\varepsilon^e=\prod_k\varepsilon_k^{e_k}$ and set
\[
 \begin{aligned}
X_k&=\varepsilon_k\prod_{i,g}u_{ig}^{g_k},&
G&=\prod_{i,g}u_{ig}^{e_i\cdot g},\\
B_j&=\varepsilon^{e_j}\prod_{i,g}u_{ig}^{(e_j-e_i)\cdot g}
   &&(1\le j\le s).
 \end{aligned}
\]
Then $x_k=h_kX_k$ and $M_j(X)=GB_j$. If $c\ne0$, define
$D=\varepsilon^{e_0}\prod_{i,g}u_{ig}^{(e_0-e_i)\cdot g}$,
so $M_0(X)=GD$. All these exponents are nonnegative by the cone
inequalities. For $c=0$ put $D=0$.
The monomial $B_i$ omits block $i$. Lemma~\ref{lem:omitblock}
therefore gives polynomial coefficients $W_j$ with $\sum_jB_jW_j=1$.
Apply Lemma~\ref{lem:rowcompletion} with $\Lambda=1$ to
\[
 \sum_j B_jY_j=cM_0(h)D.
\]
Retain the fixed divisibilities $\alpha_jM_j(h)\mid Y_j$ and output
$y_j=Y_j/(\alpha_jM_j(h))$ by Lemma~\ref{lem:filter}.
Multiplying the displayed equation by $G$ proves the required
identity, including specializations with $G=0$. At a target the
valuation construction has $G\ne0$. Hence its
$Y_j=\alpha_jM_j(h)y_j$ satisfy the displayed equation and are all
attained by the linear formula.

Finally fix the zero coordinates of a target. Delete the coefficient
monomials they annihilate and leave the corresponding $y_j$ free.
If $M_0$ vanishes, take zero right-hand side. Apply the preceding
argument to the surviving equation. If no coefficient survives,
all $y_j$ are free when the right-hand side vanishes, and otherwise
there are no targets in this pattern. Fixing the chosen zeros makes
each deletion a polynomial identity, so further zeros in the resulting
families are harmless. There are finitely many patterns.
\end{proof}

\section{Proof of Theorem B}\label{sec:monomial}

\subsection{Division by a product}

We use the following theorem, proved in Section~\ref{sec:resolution}
using the prime generation theorem proved in Section~\ref{sec:transfer}.
The convention $0\mid b$ means $b=0$.

\begin{theorem}[Simultaneous divisibility by a fixed power]\label{thm:powers}
Let $F_1,\ldots,F_b\in\Z[\rx]$ and $\ell\ge1$ be fixed. There
are finitely many integer polynomial tuples $(m,\rx,Q_1,\ldots,Q_b)$
in unrestricted parameters satisfying
\[
                        F_j(\rx)=m^\ell Q_j\qquad(1\le j\le b)
\]
identically, whose projections to $(m,\rx)$ cover every pair with
$m^\ell\mid F_j(\rx)$ for all $j$. At each target with $m=0$
one can attain $Q_1=\cdots=Q_b=0$.
\end{theorem}

The assertion at $m=0$ concerns the projected pairs. Allowing a
prescribed value of a quotient there is a separate problem, as the
example $zy^2=(u^2-2t^2-1)^2$ in Section~\ref{sec:fibres} shows.

\begin{lemma}[Successive division]\label{m:divlemma}
Write $D(\rw)=\prod_{i=1}^r w_i^{e_i}$. For any polynomials
$B_1,\ldots,B_b$ in a tuple $\mathbf v$ with integer coefficients,
there are finitely many polynomial tuples satisfying
\[
                      B_j(\mathbf v)=D(\rw) Q_j\qquad(1\le j\le b)
\]
which attain all prescribed $\mathbf v,\rw$ with $D(\rw)\ne0$
and $D(\rw)\mid B_j(\mathbf v)$ for all $j$.
\end{lemma}
\begin{proof}
Apply Theorem~\ref{thm:powers} with $m=w_1$ and $\ell=e_1$.
Next use $m=w_2$ and $\ell=e_2$ on the quotient polynomials
in the new parameters. Compose all the previous outputs with
these substitutions. Continue through $w_r$. At a target, choose
a preimage at each step. The quotients there are forced because
the factors already used are nonzero. They are divisible by the
remaining powers, so the next step retains that preimage. For
$r=0$ use the empty product.
\end{proof}

It suffices for the positive assertions to treat $\kappa=1$.
To recover \eqref{eq:monomial-value} from this case, retain the
parameter classes where the old $z$ is divisible by $\kappa$ and
divide it by $\kappa$ using Lemma~\ref{lem:filter}. This works
for either sign of $\kappa$, including at $z=0$.

\subsection{Prescribing the quotient at a zero factor}

Assume $\kappa=1$. Lemma~\ref{m:divlemma} with $B_1=F$ covers every
solution of \eqref{eq:monomial-value} with all $x_i\ne0$, by putting
$x_i=w_i$ and $z=Q_1$. Fix a nonempty set $S$ of indices at which
the target has $x_i=0$. Write $x_i=b_i\ne0$ for $i\notin S$,
$H=\prod_{i\notin S}b_i^{e_i}$, $\rt=P$ and $z=Z$. In particular
$F(P)=0$.

\begin{lemma}[A Taylor coefficient]\label{m:jet}
Fix $S$ and positive integers $d_i$ for $i\in S$. Put
$N=\sum_{i\in S}e_i d_i$. There is a finite list of polynomial
families on \eqref{eq:monomial-value} with $\kappa=1$ covering all
such targets for which there exist $\mathbf X(T)\in\Q[T]^n$ and
$w_i\in\Q^\times$ for $i\in S$ satisfying
\begin{equation}\label{eq:jet}
 \mathbf X(0)=P,\qquad
 F(\mathbf X(T))\equiv ZH\left(\prod_{i\in S}w_i^{e_i}\right)T^N
                                                \pmod{T^{N+1}}.
\end{equation}
\end{lemma}
\begin{proof}
Truncate $\mathbf X$ at degree $N$. Replace $T$ by $kT$ and
$w_i$ by $k^{d_i}w_i$ for $i\in S$. A common positive integer
$k$ clears all denominators since $P$ is integral. Put $w_i=b_i$
outside $S$. We now have an integral target with $D(\rw)\ne0$.

Start with independent vector parameters $\mathbf A_0,\ldots,\mathbf A_N$
and define the polynomials $B_j$ by
\[
 F\Bigl(\sum_{j=0}^N\mathbf A_j T^j\Bigr)=\sum_{j\ge0} B_j T^j .
\]
Apply Theorem~\ref{thm:powers} with modulus $L$ and exponent $N+1$
to $B_0,\ldots,B_{N-1}$. This gives $B_j=L^{N+1}C_j$ for $j<N$
and reaches the desired coefficients of $\mathbf X$ at $L=0$
by \eqref{eq:jet}. Now apply Lemma~\ref{m:divlemma} to $L,B_N$
in the resulting parameters. Abbreviating $D(\rw)$ by $D$, obtain
\[
                         L=DR,\qquad B_N=DW .
\]
At the desired input $L=0$, $D\ne0$ and $B_N=DZ$, so $R=0$, $W=Z$.
Define the outputs by
\begin{equation}\label{eq:jetsub}
\begin{aligned}
 \rt&=\sum_{j=0}^N\mathbf A_j L^j,&
 x_i&=\begin{cases}w_iL^{d_i}&i\in S,\\w_i&i\notin S,\end{cases}\\
 z&=W+R\left(\sum_{j<N}C_jL^j+\sum_{j>N}B_jL^{j-N-1}\right).
\end{aligned}
\end{equation}
Expansion gives $F(\rt)=DL^Nz=(\prod_i x_i^{e_i})z$ identically.
At the chosen input $\rt=P$ and the correction to $W$ vanishes.
The extra power in $L^{N+1}$ supplies precisely the factor $R$ in
the correction. All sums are finite.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:values}]
For $F\equiv0$ take the coordinate hyperplanes. Otherwise use the
reduction to $\kappa=1$ and the preceding construction for nonzero
products. For $S\ne\varnothing$ and $Z=0$ take $\mathbf X(T)=P$
and $d_i=w_i=1$ in Lemma~\ref{m:jet}. At each of the finitely many
points of \eqref{eq:exception}, put $\rt=P$, fix one vanishing
factor to be zero and let the other left-hand coordinates vary freely.

It remains to take $S\ne\varnothing$, $Z\ne0$ and
$m=\mu_P(F)$ prime to $E$. Let $F_m$ be the degree-$m$ part
of $F(P+\mathbf u)$. Choose $\mathbf v\in\Z^n$ with
$c=F_m(\mathbf v)\ne0$. Fix $j\in S$ and integers $a,b$
with $am-be_j=1$. Put
\[
       A=\sum_{i\in S}e_i,\quad \rho=ZH/c,\quad
       d_i=m\ (i\in S),\quad
       w_j=\rho^b,\quad w_i=1\ (i\in S\setminus\{j\}).
\]
For $\mathbf X(T)=P+\rho^a\mathbf v T^A$ the first term of
$F(\mathbf X(T))$ is
\[
             c\rho^{am}T^{Am}=ZH\,w_j^{e_j}T^{Am}.
\]
This is \eqref{eq:jet}, with $N=Am$. The list of families in
Lemma~\ref{m:jet} depends only on $S$ and the $d_i$, and
$1\le m\le\deg F$. Thus finitely many lists suffice.
\end{proof}

\begin{remark}\label{rem:weaker}
Corollary~\ref{cor:zerofibre} can be strengthened. It suffices that
the set in \eqref{eq:exception} be contained in a finite union of
polynomial families lying on $F=0$. In the proof above use these
families in place of the constant tuples $P$. Their images may
include other zeros of $F$.
\end{remark}

\section{An exact criterion and the limits of Theorem B}\label{sec:criterion}

The simple test \eqref{eq:exception} uses only the multiplicity at
the point. An exact criterion uses the leading coefficients on rational
arcs through the point. In this section $F\ne0$ and
$\Qm=\Q\setminus\{0\}$. For a zero $P\in\Z^n$ and $a\ge1$ put
\[
 \Lambda_a(P)=
 \left\{\lambda v^a:
 \begin{array}{l}
   v,\lambda\in\Qm,\ d\ge1,\ \mathbf X\in\Q[T]^n,\ \mathbf X(0)=P,\\
   F(\mathbf X(T))\equiv\lambda T^{ad}\pmod{T^{ad+1}}
 \end{array}\right\}.
\]
Thus we record leading coefficients up to multiplication by rational
$a$-th powers, using orders divisible by $a$. In particular
$\Lambda_1(P)=\Qm$ by taking a line through $P$ on which $F$ is
not identically zero. Define
\[
  \mathcal E=\{P\in\Z^n:F(P)=0,\
      \Lambda_{e_i}(P)\ne\Qm\text{ for some }i\}.
\]

\begin{theorem}[Criterion for a fixed equation]\label{m:criterion}
Equation \eqref{eq:monomial-value} has a finite polynomial cover
if and only if $\mathcal E$ is contained in a finite union of
polynomial families lying on $F=0$.
\end{theorem}

We first bound the orders needed in Lemma~\ref{m:jet}. Use a
projective embedded resolution $\pi:Y\to\A^n_\Q$, an isomorphism off
$F=0$, with total transform a divisor with strict normal crossings
over $\Q$ \cite{resolution}. At a rational point $Q$ above $P$
take regular local parameters $s_1,\ldots,s_n$ such that
\begin{equation}\label{eq:arcform}
           F\circ\pi=U\prod_{j=1}^k s_j^{m_j},
              \qquad m_j>0,\quad U(Q)\in\Qm .
\end{equation}
Use just the components through $Q$. Thus $k\ge1$ and their
multiplicities belong to a fixed finite list.

\begin{lemma}[Leading coefficients on the resolution]\label{m:arc}
One has
\begin{equation}\label{eq:arcs}
           \Lambda_a(P)=
       \bigcup_{\substack{Q\in Y(\Q)\\\pi(Q)=P}}
                  U(Q)(\Qm)^{\gcd(a,m_1,\ldots,m_k)} .
\end{equation}
Moreover, in the notation of Lemma~\ref{m:jet} put
$A=\sum_{i\in S}e_i$ and, at a chosen $Q$, put $B=\sum_{j=1}^k m_j$.
If
\begin{equation}\label{eq:arccoset}
              ZH\in U(Q)(\Qm)^{\gcd((e_i)_{i\in S},m_1,\ldots,m_k)},
\end{equation}
then \eqref{eq:jet} holds with $d_i=B$ for $i\in S$ and $N=AB$.
\end{lemma}
\begin{proof}
An expansion contributing to $\Lambda_a(P)$ defines a map from
$\Spec\Q[[T]]$ with generic point outside $F=0$. Its lift by the
inverse of $\pi$ extends over the power series ring by properness.
The centre is a rational point $Q$ above $P$. Write
$s_j=\beta_j T^{r_j}+\cdots$ on this lift for $1\le j\le k$,
with $\beta_j\ne0$. The leading coefficient is
$U(Q)\prod_j\beta_j^{m_j}$. Multiplying by an $a$-th power gives
the inclusion from left to right in \eqref{eq:arcs}.

Conversely the subgroup of $\Qm$ generated by powers with a given
list of positive exponents is the subgroup of powers of their gcd,
by B\'ezout. Thus \eqref{eq:arccoset} gives $\beta_j,w_i\in\Qm$ with
\[
            U(Q)\prod_j\beta_j^{m_j}=ZH\prod_{i\in S}w_i^{e_i}.
\]
In the completed local ring $\Q[[s_1,\ldots,s_n]]$ at $Q$, substitute
$s_j=\beta_j T^A$ for $j\le k$ and zero for the remaining parameters.
Project by $\pi$ and truncate at $AB$. This gives \eqref{eq:jet} since
$\sum_j A m_j=\sum_{i\in S}B e_i$. Taking a singleton with exponent
$a$ and an arbitrary element of the right side of \eqref{eq:arcs}
in place of $ZH$ proves the reverse inclusion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{m:criterion}]
Suppose a cover exists and $P\in\mathcal E$. Choose $i$ and
$q\in\Qm\setminus\Lambda_{e_i}(P)$. Choose a positive integer $k$
clearing the denominator of $q/\kappa$. Then
\[
         Z=(q/\kappa)k^{e_i}\in\Z\setminus\{0\},\qquad
         \kappa Z\notin\Lambda_{e_i}(P).
\]
Take a family reaching $\rt=P$, $z=Z$, $x_i=0$ and $x_j=1$
for $j\ne i$. If its $x_i$ coordinate is not identically zero,
restrict the parameters to an integral line through the chosen
input on which this coordinate is not identically zero. Such a
direction exists by considering the lowest nonzero homogeneous
Taylor term. Write $x_i(T)=\beta T^d+\cdots$ with $d\ge1$,
$\beta\ne0$. The identity on the family gives
\[
             F(\rt(T))=\kappa Z\beta^{e_i}T^{e_i d}+\cdots .
\]
This puts $\kappa Z$ in $\Lambda_{e_i}(P)$, a contradiction.
Consequently this family has $x_i$ identically zero. Project all
families having some $x_i$ identically zero onto the $\rt$
coordinates. Their images lie on $F=0$ and contain $\mathcal E$.

Conversely, reduce to $\kappa=1$. As in Section~\ref{sec:monomial},
use successive division when all $x_i\ne0$, and the constant
expansion when $S\ne\varnothing$ and $Z=0$. For $P\in\mathcal E$
and $S\ne\varnothing$ use the assumed families on $F=0$ and set
one of the $x_i$ with $i\in S$ to zero. Suppose now $P\notin
\mathcal E$, $S\ne\varnothing$ and $Z\ne0$. Choose $i\in S$.
Then $ZH\in\Lambda_{e_i}(P)$. By \eqref{eq:arcs} there is a
rational $Q$ above $P$ witnessing this. The gcd in
\eqref{eq:arccoset} divides $\gcd(e_i,m_1,\ldots,m_k)$, so
\eqref{eq:arccoset} holds at the same $Q$. Lemma~\ref{m:arc}
supplies \eqref{eq:jet}. There are only finitely many choices of
$S$ and $B$, since the total transform has finitely many components.
Lemma~\ref{m:jet} now completes the cover.
\end{proof}

In particular the answer is independent of $\kappa\ne0$. A cover
exists precisely when every single-exponent equation
$zx^{e_i}=F(\rt)$ has a cover, since $\mathcal E$ is the union of
the corresponding exceptional sets. The criterion does not require
a decision procedure for the integral points of $F=0$.

\subsection{Plane curves}

Write a nonzero polynomial in $\Z[x,t]$ as
\[
           F=c_0\prod_{j=1}^s f_j^{b_j}
\]
with primitive distinct nonassociate irreducibles over $\Q$.
Let $C_j$ be the affine curve $f_j=0$. A point at infinity
below means a \emph{geometric point of the normalization of the
projective closure} lying over its line at infinity. Distinct
branches above the same point are counted separately.

\begin{theorem}[Plane curves]\label{m:plane}
Equation \eqref{eq:monomial-value} has a cover exactly when the following
test succeeds for each $j$ with $\gcd(b_j,e_i)>1$ for some $i$.
Either $C_j(\Z)$ is finite, or the normalization of its projective
closure is $\PP^1_\Q$ with just one geometric point at infinity.
In particular every square-free bivariate $F$ passes the test.
\end{theorem}
\begin{proof}
Remove the singular points of the reduced plane curve and the
intersections of distinct components. Only finitely many points
are removed. Indeed in characteristic zero a square-free plane
polynomial has no common curve component with both its partial
derivatives. At a remaining point $P$ on $C_j$ write
$F=U f_j^{b_j}$ with $U(P)\ne0$. Since $f_j$ is a local
parameter there, the leading term calculation in Lemma~\ref{m:arc} gives
\[
               \Lambda_a(P)=U(P)(\Qm)^{\gcd(a,b_j)} .
\]
This equals $\Qm$ exactly for gcd one, since rational prime
valuations of $d$-th powers are multiples of $d$.
Thus up to finitely many points $\mathcal E$ is the union of the integral
points on the components in the test.

A polynomial map into $F=0$ lands wholly on some $C_j$, since
a polynomial ring is a domain. Distinct components meet in only
finitely many points. By Theorem~\ref{m:criterion}, it therefore
suffices and is necessary to cover the integral points on
each tested component separately, allowing finitely many constants.

If such a component has infinitely many integral points and a
finite cover, some family is nonconstant. Restrict to a rational
line on which it is nonconstant. This gives a dominant map
$\A^1_\Q\to C_j$ and a nonconstant morphism from $\PP^1_\Q$ to
the smooth projective model, by extension on a nonsingular curve.
The latter is surjective. Since its function field embeds
in $\Q(T)$, the target is geometrically integral. It
has genus zero by Riemann--Hurwitz and has a rational point
(the image of any rational source point), so
it is $\PP^1_\Q$ \cite[Tags 0BXX, 0C1B and 0C6U]{mcurves}. Only the source point at infinity
can map above the line at infinity. There is at least one such
target point by projectivity.

Conversely the unique point at infinity is rational. Put it at
infinity in a rational parameter $T$. The two affine coordinates
are polynomials $f(T),g(T)\in\Q[T]$, since their only possible
pole is there. All nonsingular integral points lift to rational
$T$. If $f$ is nonconstant and $Df\in\Z[T]$ for a fixed $D>0$,
the rational root theorem applied to $Df(T)-Dx$ bounds the
denominator of $T$ by divisibility into the fixed leading
coefficient. Use $g$ if needed. Write $T=v/L$ with fixed $L$
and integral $v$. Let $D'$ clear all coefficients of $f(v/L)$
and $g(v/L)$. On a class $v=v_0+D' w$ all nonconstant
coefficients of both polynomials become integral. Retain exactly
the classes for which the constants are integral too. These give
the required families. Add the finitely many omitted points as
constants.
\end{proof}

For instance, let $G=x^2-2t^2-1$. Its zero curve is a smooth
conic with two geometric points at infinity and infinitely many
integral points. Hence for every $b\ge1$ the equation
\[
               \kappa z\prod_i x_i^{e_i}=G^b
\]
has a cover exactly when $\gcd(E,b)=1$. Thus $zy^2=G^3$ admits
a cover although every integral zero of $G^3$ is singular.
For $zy^2=G^2$ the obstruction in Section~\ref{sec:fibres} applies.

\subsection{Which monomials work for every polynomial?}

The next result shows that in three variables even absolute
irreducibility cannot replace \eqref{eq:exception}.

\begin{proposition}[An absolutely irreducible obstruction]\label{m:obst}
Fix an index $i$ with $e_i>1$ and a prime $\ell\mid e_i$.
Choose a prime $p\equiv1\bmod\ell$ and an integer $b$ whose
residue is a nonzero element outside $(\F_p^\times)^\ell$. Put
\[
      G=v^2-2t^2-1,\qquad
      F=G^\ell-(pv+b)u^\ell.
\]
Then $F$ is absolutely irreducible and \eqref{eq:monomial-value} has no cover.
\end{proposition}

\begin{proof}
For existence of $p$, take a prime divisor of $2^\ell-1$.
The order of $2$ modulo $p$ is $\ell$. The cyclic group
$\F_p^\times$ then contains the required non-power.
Over $\overline{\Q}[v,t]$, reverse the polynomial in $u$ to obtain
\[
                       G^\ell u^\ell-(pv+b).
\]
The prime $pv+b$ does not divide $G$, as is clear from the
coefficient of $t^2$. The reversed polynomial is primitive and
Eisenstein at $pv+b$. Reversing back preserves irreducibility
since neither polynomial has a factor $u$.

For every integral triple with $(G,u)\ne(0,0)$ one has
\[
                 v_p(F)=\ell\min\{v_p(G),v_p(u)\},\qquad
                 v_p(0)=+\infty.
\]
Indeed, divide $G,u$ by the largest power of $p$ common to both.
For the resulting pair $g,w$ at least one is a unit at $p$.
The congruence $g^\ell=bw^\ell\bmod p$ would either force both
to vanish modulo $p$ or make $b$ an $\ell$-th power. It follows
also that the integral zeros of $F$ are exactly $u=0$, $G=0$.

Choose $s\in\{0,\ldots,\ell-1\}$ such that
$v_p(\kappa)+s\equiv1\bmod\ell$. Take
\[
       x_i=0,\qquad x_j=1\ (j\ne i),\qquad z=p^s,
             \qquad u=0,\qquad v+t\sqrt2=(3+2\sqrt2)^k.
\]
Suppose a family reaches one of these solutions at $\mathbf u_0$.
At every input $\mathbf u\equiv\mathbf u_0\bmod p^{s+1}$ the value of
$z$ has valuation $s$, and every $x_j$ for $j\ne i$ is a unit.
If $x_i$ were nonzero there, the left side would have valuation
$1\bmod\ell$. This contradicts the valuation formula.
Thus the coordinate polynomial $X_i$ vanishes on this entire
integer progression. It vanishes identically, by the univariate
root bound applied successively in each parameter.

Consequently $F=0$ throughout the family, forcing $u=G=0$ at
every input and hence as polynomial identities. The Pell
factorization in Section~\ref{sec:fibres} makes $v,t$ constant. Infinitely many
distinct pairs are required, proving the claim.
\end{proof}

\noindent
For $e_i=2$ one may use $p=3$, $b=2$. Thus even
$y^2z=(x^2-2t^2-1)^2-(3x+2)u^2$ fails. Adding any number of
linear factors to the left side does not remove this obstruction.

Together with Corollary~\ref{cor:cases}, this proves that for a fixed
monomial as in \eqref{eq:monomial-value} the conclusion holds for
\emph{every} right-hand polynomial in arbitrarily many variables
if and only if all $e_i=1$. Three variables on the right are
minimal for a square-free counterexample, since
Corollary~\ref{cor:cases} covers every univariate polynomial
and every square-free bivariate polynomial.

\clearpage
\pdfbookmark[1]{From primes to simultaneous divisibility}{proofmap}
\section*{From primes to simultaneous divisibility}
% This roadmap is unnumbered. Use \pageref{sec:proofmap} for its page.
% Give \ref the title locally so it cannot inherit the preceding subsection number.
\phantomsection
\makeatletter
\begingroup
\let\@currentlabel\@currentlabelname
\label{sec:proofmap}
\endgroup
\makeatother

Theorem~\ref{thm:powers} asks for an integer modulus $m$ and a tuple
$\rx$ as simultaneous polynomial outputs, with $m^\ell$ dividing
each $F_i(\rx)$ identically. The main intermediate result is
Theorem~\ref{thm:allprime}. It produces a prescribed prime and a
prescribed point modulo that prime. We state it before its proof to
explain how it is used. The diagram shows the main dependencies,
with arrows from each input to the result that uses it.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1.28cm,
 box/.style={draw=black!65,rounded corners=1.2pt,inner sep=3.5pt,
 align=center,font=\small,minimum height=1.42cm,text width=4.18cm},
 main/.style={box,fill=black!6},
 arr/.style={-{Stealth[length=2mm,width=1.5mm]},line width=.55pt}]
\node[box] (a) at (-4.98,0) {Coprimality and evaluation\\
 \S\S\ref{mv:sec:avoid}--\ref{sec:tools} (Theorem~\ref{thm:avoid})};
\node[box] (b) at (0,0) {Finite algebras and norms\\
 \S\S\ref{sec:constants}--\ref{sec:rank}};
\node[box] (c) at (4.98,0) {Torsion and ideal classes\\
 \S\S\ref{sec:local}--\ref{sec:abelian}};
\node[box] (d) at (0,-1.65) {Divisors on curves\\Theorem~\ref{thm:symmetric}};
\node[box] (e) at (4.98,-1.65) {One split prime and a section\\
 \S\S\ref{sec:subsets}--\ref{sec:geometry}};
\node[main] (f) at (0,-3.3) {Prime generation\\
 Theorem~\ref{thm:allprime}, proved in \S\ref{sec:transfer}};
\node[box] (g) at (-4.98,-5.30) {Zero modulus\\Theorem~\ref{thm:zero}};
\node[box] (h) at (4.98,-5.30) {Extension of residues\\Theorem~\ref{thm:extension}};
\node[box] (i) at (0,-5.30) {Resolution and lifting\\\S\ref{sec:resolution}};
\node[main] (j) at (0,-6.95) {Simultaneous divisibility\\
 Theorem~\ref{thm:powers}, proved in \S\ref{sec:resolution}};
\node[main] (k) at (4.98,-6.95) {Monomial equations\\Theorem~\ref{main:values} in \S\ref{sec:monomial}};
\draw[arr] (a)--(b);
\draw[arr] (b)--(d);
\draw[arr] (c.south) -- (d.north east);
\draw[arr] (d)--(f);
\draw[arr] (e.south) -- (f.north east);
% Direct uses of avoidance in Sections 12, 13 and 11, respectively.
\draw[arr] ([xshift=-1.25cm]a.south) -- ([xshift=-1.25cm]g.north);
\draw[arr,rounded corners=2.7pt] (a.south) -- (-4.98,-4.46)
   -| (i.north);
\draw[arr,rounded corners=2.7pt] ([xshift=1.25cm]a.south) -- (-3.73,-4.14)
   -| ([xshift=-1.20cm]h.north);
\draw[arr,rounded corners=2.7pt] (f.east) -| ([xshift=.65cm]h.north);
\draw[arr] (h)--(i);
\draw[arr] (h.south) -- (j.north east);
\draw[arr] (g.south) -- (j.north west);
\draw[arr] (i)--(j);
\draw[arr] (j)--(k);
\end{tikzpicture}
\end{center}

\proofpart{The maps and their preimages}
The polynomial maps must work for every integer input. The primes,
number fields and local approximations chosen to reach one specified
target can vary with it. The degrees of the fields, the ranks of the
algebras and the denominators used to write the maps have fixed bounds.
Section~\ref{sec:rank} explains how a determinant produces a modulus
once simultaneous evaluations at an auxiliary prime are available.

\proofpart{Why two determinant divisions suffice}
To reach a point at $p$, the first norm has an extra factor $q^h$,
apart from a fixed multiplier. The $h$ evaluations at $q$ form one
divisor on a curve. To reach that divisor, the second norm has an
extra factor $r$ to the first power. At $r$ the divisor lies in a
linear system, where the parameters are ordinary affine coordinates.
The maps are composed in reverse order, first recovering $q$, then
$p$. See Sections~\ref{sec:twodiv} and~\ref{sec:elliptic}.

\proofpart{From primes to powers}
Section~\ref{sec:extend} uses prime generation to enlarge a modulus
while preserving an earlier residue. Section~\ref{sec:resolution}
applies this operation on intersections of divisors so that the
exponents at the target primes can be arbitrarily large. The case
$m=0$ has its own construction in Section~\ref{sec:zero}.
All three sections use Theorem~\ref{thm:avoid} directly to impose
coprimality conditions.
Neither extension nor simultaneous divisibility enters the
proof of prime generation. For one variable,
Proposition~\ref{prop:uni} needs only the number-field case.

\clearpage
\section{Avoiding arbitrary algebraic sets of codimension at least two}
\label{mv:sec:avoid}

To divide by variable moduli we often have to make the values of
several polynomials coprime. The hypothesis in the next theorem
is over the polynomial ring. Its conclusion concerns the values
at integer points.

\begin{theorem}[Polynomial avoidance]\label{thm:avoid}
Let $g_1,\ldots,g_s\in\Z[X_1,\ldots,X_n]$ have no common
nonconstant divisor over $\Q$, with at least one $g_i\ne0$.
The integer vectors $X$ for which
\[
                   \gcd(g_1(X),\ldots,g_s(X))=1
\]
have a polynomial cover. On a finite subdivision there are also
polynomial witnesses for the B\'ezout identity.
\end{theorem}

In fact the proof of Theorem~\ref{thm:avoid} permits arbitrary fixed
local residue classes at finitely many exceptional primes, provided
their compact open sets miss the common zero set over the corresponding
$p$-adic fields. We use Lemma~\ref{lem:witness} to obtain polynomial
B\'ezout coefficients. Given a primitive column with a polynomial
completion, Lemmas~\ref{lem:column} and~\ref{lem:uniform} generate
all primitive columns congruent to it modulo a variable level $m$
by left multiplication by $\mathcal K(m;\vartheta)$.
Lemma~\ref{lem:crt} joins completions at coprime levels.

\paragraph{Prime generators in a residue class.}
We use the following consequence of the narrow ray class theorem.
For an ideal $\mathfrak m$ of the ring of integers of a number
field and a unit residue $a\bmod\mathfrak m$, there are totally
positive generators of prime ideals of absolute degree one in
this residue class, avoiding any prescribed finite set. Indeed,
take a totally positive lift $a_0$ by adding a sufficiently large
positive integer in $\mathfrak m$. Choose a prime in the narrow
ray class of $(a_0)$ by Chebotarev. We can take absolute degree
one because primes of larger degree have density zero. Its ratio
to $(a_0)$ has a totally positive generator congruent to one
locally at $\mathfrak m$. Multiplication by $a_0$ gives the stated
integral generator. We also use the ray class theorem with a
specified automorphism in a larger Galois field. In that case
the restrictions must agree on the intersection, as checked in
Section~\ref{mv:sec:uniform}.

\paragraph{Polynomial units.}
The central step is to make a polynomial value a unit modulo a
new variable $u$, while attaining prescribed values of both $u$
and the arguments. The proof uses an auxiliary assertion for
orders with varying multiplication tables. We state it now and
give the arithmetic proof in Section~\ref{mv:sec:uniform}.

\begin{lemma}\label{mv:lem:uniform}
Let $f(Z;W)\in\Z[Z,W]$ be monic of positive degree $d$ in $Z$,
with nonzero discriminant as a polynomial in the tuple $W$.
Fix an integral specialization $W^\dagger$ with nonzero discriminant.
There are a fixed positive integer $D_*$ and a finite set $S_*$ of
primes including the divisors of $D_*$ such that the following
holds. Put
\[
            T=\Z[\theta]=\Z[Z]/(f(Z;W)),\qquad
            N(A)=\det(\text{multiplication by } A\text{ on }T).
\]
Suppose $W\equiv W^\dagger\bmod D_*$ and $m$ is a nonzero
integer prime to $S_*$. With $W,m$ given by earlier polynomials
one can produce, by polynomial formulas and fixed subdivisions,
\begin{equation}\label{mv:eq:uniform}
              A\in T,\quad c\in\Z,\quad
              A\equiv 1\bmod mT,\qquad \gcdone{c}{N(A)}.
\end{equation}
Coordinates are in the basis $1,\theta,\ldots,\theta^{d-1}$.
For each admissible specialization, let $T\otimes\Q=\prod_i K_i$.
Every prescribed $A_*$ congruent to $1\bmod mT$ whose component
norms have distinct prime absolute values outside $S_*$ is
attained, with $c$ taking any prescribed unit residue modulo
$N(A_*)$.
\end{lemma}

The congruences at the primes of $D_*$ make $T\otimes\Q$ separable. No fixed
factorization type or bound on the index of the order is required.
\subsection{A unit at a polynomial value}

\begin{lemma}\label{mv:lem:unit}
Let $G$ be a nonzero integral polynomial on $\mathbb A^n$.
There is a finite set $S$ of primes, which may be enlarged,
with the following property. Let $m$ be nonzero and prime to $S$
and let $Y_*$ be a vector with $\gcdone{m}{G(Y_*)}$.
Given these as earlier polynomial outputs, one can produce
\[
   Y\equiv Y_*\pmod m,\quad u\equiv1\pmod m,\quad
   u\text{ prime to }S,\quad \gcdone{u}{G(Y)}
\]
by polynomial formulas, attaining every such pair with $u\ne0$
over each earlier specialization.
\end{lemma}

\begin{proof}
We may replace $G$ by the product of its distinct primitive
irreducible factors and include the primes of the content in $S$.
A constant needs only free lifts and fixed filters. Choose a
primitive integral direction where the highest homogeneous part
is nonzero and use it as the first vector of a unimodular basis.
Write the coordinates as $(X,W)$, so $G(X,W)$ has fixed leading
coefficient $a\ne0$ in $X$, of degree $d$. Use
\[
                  f(Z;W)=a^{d-1}G(Z/a,W).
\]
This polynomial is monic integral and separable over $\Q(W)$.
Include the divisors of $a$ and the primes of Lemma~\ref{mv:lem:uniform}
in $S$, including $2$.

Take $W$ freely congruent to the seed modulo $m$ and to
$W^\dagger$ modulo $D_*$, temporarily. Use the preceding lemma
to obtain $A,c$ and write $n_0=N(A)$. We may take $n_0$ odd by
a fixed filter, as will be the case for our chosen preimages.
We construct a primitive column $(x_0,h)^t$ with
\begin{equation}\label{mv:eq:affineshear}
      x_0-h\theta\equiv c\bmod AT,\qquad
      (x_0,h)\equiv(aX_*,1)\pmod m .
\end{equation}
Here $X_*$ denotes the first coordinate of the seed.

Let $M_A$ be the multiplication matrix of $A$.
For any integral linear functional $\varphi$ on the coordinate
columns, with free coefficients, put
\[
  r=\varphi(\operatorname{adj}(M_A)\theta),\qquad
  b=\varphi(\operatorname{adj}(M_A)1),\qquad v=(r,b)^t.
\]
We have $r-b\theta\in AT$. In fact the coordinates of
$\operatorname{adj}(M_A)(r-b\theta)$ are combinations of
two-rowed minors of the adjugate, all divisible by $n_0$
by the complementary-minor identity. In dimension one the
expression is zero. Multiplication by $M_A$ proves the claim.
The column
\[
             z+s\det(v,z)v,\qquad z=(c,n_0)^t
\]
is primitive since the shear has determinant one, and satisfies the
first congruence of \eqref{mv:eq:affineshear}. Complete $z$ by its
B\'ezout witnesses and shear both columns. Join this completion
modulo $n_0$ with one for $(aX_*,1)^t$ modulo $m$, then take
all primitive lifts at level $m n_0$. The levels are coprime by
$A\equiv1\bmod mT$. These lifts preserve the first congruence
because $n_0\in AT$.

Let $A(Z)$ denote the representative of degree less than $d$.
Form the homogeneous evaluations
\[
                B=h^{d-1}A(x_0/h),\qquad D=h^d f(x_0/h;W)
\]
by expansion. We have $\gcdone{B}{D}$ and $\gcdone{h}{D}$.
At a prime dividing $h$, use $D\equiv x_0^d$.
Otherwise simultaneous vanishing would give a map
$T\to\F_p$ sending $\theta$ to $x_0/h$ and killing $A$.
Then $p\mid n_0$ and \eqref{mv:eq:affineshear} would give
$c=0$ in $\F_p$, which is impossible. Also $B\equiv1\bmod m$.
Take
\begin{equation}\label{mv:eq:liftu}
                  u=B+Dm t,\qquad u\equiv1\bmod h .
\end{equation}
All the required $t$ are available by $\gcdone{h}{Dm}$ and
Lemma~\ref{lem:witness}. Keep $u$ prime to $S$.
Take all lifts $X\equiv x_0/(a h)\bmod u$ with
$X\equiv X_*\bmod m$, and replace $W$ by $W+m u W'$ with $W'$
free. These are the final coordinates of $Y$. Since $ah$ is a
unit modulo $u$ and $D$ is a unit there, $G(Y)$ is also a unit
there. The temporary residue requirement on $W$ has disappeared.

\paragraph{Coverage.}
For prescribed $Y,u$ choose temporary $W$ congruent to its
target modulo $mu$ and to $W^\dagger$ modulo $D_*$.
Choose $x$ congruent to $aX$ of the target modulo $mu$, with
$F=f(x;W)\ne0$. Then $F$ is prime to $mu$.
We claim there is $A_*\in T$ with
\[
            A_*\equiv u\bmod (x-\theta)T,\qquad
            A_*\equiv1\bmod mT
\]
having the norm properties of Lemma~\ref{mv:lem:uniform}, and with
$N(A_*)$ prime to $F$. To see this, let $\widetilde T$ be the
product of the rings of integers of the $K_i$, and take a positive
$C$ with $C\widetilde T\subseteq T$. First solve the two
congruences in $T$, since $F\in(x-\theta)T$ is prime to $m$.
Require a unit at all maximal ideals above primes of $C Fm$.
At those containing $x-\theta$ or $m$ this is automatic.
At the others we may prescribe $1$ by the Chinese remainder
theorem. In each field choose a totally positive generator of a
degree-one prime in this residue class modulo $C F m\widetilde T$,
with distinct prime norms avoiding any prescribed finite list.
Use the narrow ray class argument above. The tuple belongs to $T$ and satisfies
both original congruences because its difference from the chosen
element lies in $FmT$.

Now $T/A_*T$ has square-free order $|n_0|$. Its additive group
is cyclic, hence the natural map $\Z/n_0\Z\to T/A_*T$ is an
isomorphism. The class of $x-\theta$ is a unit since $F$ is
prime to $n_0$. Prescribe this class as $c\bmod n_0$.
At each prime dividing $n_0$, $M_A$ has corank one, and
$\operatorname{adj}(M_A)1$ is nonzero modulo that prime.
Indeed the adjugate is a multiplication matrix by the
Cayley--Hamilton identity, and the whole matrix is nonzero.
Choose $\varphi$ making $b$ a unit modulo all these primes.
Then $\det(v,z)$ is a unit modulo $n_0$ and we can make the
second coordinate of the sheared column $1\bmod n_0$.
Its first coordinate must be $x\bmod n_0$ by the first
congruence of \eqref{mv:eq:affineshear}. The primitive lift therefore
attains $(x,1)^t$.

At this choice $B\equiv u\bmod F$ by the defining residue of $A_*$,
and $B\equiv u\bmod m$. Since $D=F$, equation \eqref{mv:eq:liftu}
attains $u$ exactly. The last free lifts recover $Y$.
\end{proof}
\subsection{Projection and the removal of extra conditions}
\label{mv:sec:project}

We prove Theorem~\ref{thm:avoid} assuming
Lemma~\ref{mv:lem:uniform}. A projection of a nonlinear set can
identify distinct points, so its exceptional set must be dealt with
at the same time. Let $\mathcal D\subset\mathbb A^n$
be the common zero set of the $g_i$, taken with its reduced
structure. Each component has codimension at least two.
We use equations over $\Q$ with denominators cleared. All the
set-theoretic inclusions and identities below persist over
$\overline{\F}_p$ outside a fixed finite set. Indeed each inclusion
is certified by finitely many ideal memberships of powers by the
Nullstellensatz, and one can clear their denominators.

\paragraph{One projection.}
For a nonempty set of codimension at least two in $\mathbb A^n$,
first contain it in a pure codimension-two set $\mathcal D^+$
by taking two linear combinations over $\Q$ of its defining polynomials
with no common factor. After choosing a nonzero first one, avoid
the finitely many conditions that the second vanish on one of its
irreducible factors. Purity follows from the dimension theorem for
two equations. Choose integral unimodular coordinates $(X,Y)$
with $X$ scalar, such that the projection of $\mathcal D^+$ is
finite and generically one-to-one onto each image component,
and different components have different images.

Here are details of the choice over $\overline\Q$. A direction
at infinity off the projective closure gives a finite projection.
For distinct points $z,z'$ of $\mathcal D^+$ consider the map
$(z,z')\mapsto [z-z']$ to $\mathbb P^{n-1}$. Its source has
dimension at most $2n-4$. Thus for a general direction the
set of colliding pairs has dimension at most $n-3$, or is empty,
by the fibre dimension theorem. This gives the claimed properties.
These open conditions allow a primitive integral direction, which
extends to a unimodular basis. The image is a reduced hypersurface
$G(Y)=0$ defined over $\Q$. In characteristic zero the projection
is birational on the components. Hence there are integral
polynomials $a(Y),b(Y)$ such that $b$ is nonzero on every
component generically and
\begin{equation}\label{mv:eq:graph}
 \mathcal D^+\cap\{b\ne0\}
      =\{G(Y)=0,\ b(Y)X=a(Y),\ b(Y)\ne0\}.
\end{equation}
Indeed the inverse coordinate belongs to the total ring of
fractions of the reduced hypersurface. Represent it by a fraction
and shrink the open set if necessary. The exceptional set
$\mathcal D_1=\{G=b=0\}$ has codimension at least two in
the space of $Y$.

Repeat this procedure on $\mathcal D_1$ in one fewer dimension
and stop at the empty set. Let $J(Y)$ be the product of $G(Y)$
and all the successive image equations, pulled back under the
projections, with empty product one. Enlarge a finite set $S$
to cover all excluded primes, all sets of Lemma~\ref{mv:lem:unit}
for these products, and $2$. Additional fixed primes may be
included. Call the remaining primes good. Choose an integral
centre with all the image polynomials nonzero, and a box given by
fixed residues of every coordinate at the primes of $S$, of high
enough precision that the valuations of these polynomials are
constant there. All lower stages use the projected box. For any of the image polynomials $G$ write $G^\circ$ for its value in the box divided
by its fixed positive $S$-part, with the sign retained.

\paragraph{The construction in the box.}
At any stage take a nonzero level $m$ prime to $S$ and an
integral seed $(X_*,Y_*)$ with $\gcdone{m}{J(Y_*)}$. We claim
that polynomial continuation from these inputs gives all points
of the box in the seed class modulo $m$ that avoid the chosen
$\mathcal D^+$ and all the successive supersets at good primes.
Here avoidance at a lower stage concerns the projection to that
stage. At the empty set one just takes free lifts.

For the induction apply Lemma~\ref{mv:lem:unit} to $J$ and the seed
$Y_*$ to produce $Y_0,u$. Continue at the next stage, with seed
$Y_0$ and level $mu$, to get $Y$. Its seed hypothesis follows
from $\gcdone{mu}{J(Y_0)}$. In particular $Y\equiv Y_0\bmod mu$
implies $\gcdone{mu}{G(Y)}$. Avoidance at the next stage gives
$\gcdone{b(Y)}{G^\circ(Y)}$, since $\mathcal D_1$ lies in
the next superset. This also holds when $\mathcal D_1$ is
empty, by the exclusions on $S$. Take all lifts of
\begin{equation}\label{mv:eq:xbox}
 X\equiv X_*\bmod m,\qquad
 X\equiv a(Y)/b(Y)+u\bmod G^\circ(Y),
 \qquad X\text{ in its box}.
\end{equation}
The moduli are coprime. These operations are polynomial by the
witness and fixed denominator rules of Section~\ref{sec:basic}. The graph description and
the unit property of $u$ prove avoidance.

For coverage of a target $(X,Y)$ with all these avoidances,
choose $u$ congruent to $X-a(Y)/b(Y)$ modulo $G^\circ(Y)$.
It is a unit there by \eqref{mv:eq:graph}. Choose $u$ to be $1$
modulo $m$, at the primes of $S$ and at the primes of $J(Y)$
not dividing $G^\circ(Y)$. These conditions are compatible,
and $u$ may be taken nonzero. Thus the unit lemma attains
$Y_0=Y$ and $u$. The lower continuation attains the exact $Y$
at the new level, and \eqref{mv:eq:xbox} attains $X$.
Taking $m=1$ proves the claim in the initial box.

\paragraph{Reversible polynomial changes.}
It remains to remove the extra conditions. Let $\mathcal W$ be
the union of all the supersets above, pulled back to the original
space. It has codimension at least two. If the common zero set
is empty we can include in $S$ the primes of a nonzero integer
in the ideal, and fixed filters suffice. Otherwise, with auxiliary
parameters $\xi=(\alpha,\beta)$, use the resultant
\[
 L(z,e,\xi)=\operatorname{Res}_t\left(
       \sum_i\alpha_i g_i(z+te),\,
       \sum_i\beta_i g_i(z+te)\right),
\]
both degree bounds being $\max_i\deg g_i$. This integer polynomial
is invariant under $z\mapsto z+s e$ by translation of $t$.
It vanishes on $\mathcal D$ because both polynomials have the
root $t=0$. For any $z$ off $\mathcal D$, choose two linear
combinations of full degree, relatively prime and with the first
nonzero at $z$. This is possible by the finite exclusions used in
the first projection. The directions from $z$ to their common
zero set have dimension at most $n-2$ in $\mathbb P^{n-1}$.
Thus a general $e$ gives a line missing all their common zeros,
with both leading coefficients nonzero. This proves that
$L(z,\cdot,\cdot)$ is a nonzero polynomial at every such $z$.
The coefficient test persists at all good primes after a fixed
enlargement of $S$, made before choosing the box.

The changes
\begin{equation}\label{mv:eq:trans}
          z\longmapsto z+\tau L(z,e,\xi)e
\end{equation}
have inverse given by $-\tau$ and fix $\mathcal D$ pointwise.
Thus they preserve avoidance in both directions at primes where
the parameters are integral. We spell out how many changes are
needed.

\begin{enumerate}[leftmargin=1.7em]
\item Fix $p\in S$. Let $K_p\subseteq\Z_p^n$ be the compact open
set of admissible local points, disjoint from $\mathcal D(\Q_p)$.
For the gcd condition some $g_i$ must be a unit there. An empty
$K_p$ leaves no targets. Write $z_0$ for the centre of the box
and $p^{k_p}$ for its precision at $p$. For each $z\in K_p$ choose
integral $e_z,\xi_z$ such that
\[
       e_z\equiv z_0-z\pmod{p^{k_p}},\qquad
       b_z=v_p\bigl(L(z,e_z,\xi_z)\bigr)<\infty .
\]
Indeed $L(z,\cdot,\cdot)$ is nonzero over $\Q_p$, and the integral
tuples in the indicated residue class are Zariski dense. For every
$z'\equiv z\bmod p^{\max(k_p,b_z+1)}$ the \emph{same} pair works
with valuation $b_z$, by polynomial congruence. These balls cover
$K_p$. Choose a finite subcover and let $B_p$ be the largest of
its valuations.

For a given target choose one such ball at each $p\in S$, of
valuation $b_p$. By CRT choose a single integral pair $e,\xi$
agreeing with its local pairs modulo $p^{\max(k_p,b_p+1)}$.
The exact $S$-part of $L(z,e,\xi)$ is therefore
\[
             D_0=\prod_{p\in S}p^{b_p},\qquad 0\le b_p\le B_p .
\]
This list is fixed before the target is chosen. Since $L/D_0$
is a unit at every $p\in S$, choose an integer $t$ with
$tL/D_0\equiv1\bmod p^{k_p}$ at all these primes. Taking
$\tau=t/D_0$ in \eqref{mv:eq:trans} moves the target into the box.
\item Use an integral change preserving the box to move off
$\mathcal W$ in characteristic zero. Choose $e,\xi$ with
$L\ne0$ and $z+e$ off $\mathcal W$, and choose $\tau$ divisible
by the box modulus outside finitely many values.
\item At the finitely many good primes where the resulting $z$
lies on $\mathcal W$, prescribe $e,\xi$ with $L\ne0$ and
$z+e$ off $\mathcal W$ in the residue field. Indeed multiply
$L$ by a fixed nonzero polynomial vanishing on $\mathcal W$
evaluated at $z+e$. The product is nonzero as a polynomial in
$e,\xi$. Include in $S$ in advance the primes at most its
degree and any primes killing the fixed polynomial. The grid
over each good prime then contains a nonzero value.
Choose simultaneous integral lifts for which the whole affine
line $z+\overline\Q e$ misses $\mathcal W$ in characteristic
zero. This is possible by the same direction dimension bound
and density of a residue class. Only finitely many primes can
then have a point of intersection after reduction, by clearing
denominators in a polynomial ideal identity on the line.
At the formerly offending primes take $\tau L\equiv1$, at
the other possible good primes take $\tau\equiv0$, and keep
$\tau$ divisible by the box modulus. This change gives all
the desired avoidances.
\end{enumerate}

Start from the box construction and invert these three changes
with free integral parameters and the finitely many fixed
denominators. Impose integrality and the prescribed local tests
by fixed residue substitutions. Avoidance of $\mathcal D$ holds
at every good prime by reversibility. Every required point has
been reached by the three numerical choices. This proves
Theorem~\ref{thm:avoid}, subject to Lemma~\ref{mv:lem:uniform}.
\section{A unit modulo a norm in a varying order}\label{mv:sec:uniform}

Here we prove Lemma~\ref{mv:lem:uniform}. We use an auxiliary
real quadratic field to provide units of infinite order. Unlike
an argument in a fixed number field, this construction must work
for all the multiplication tables in the lemma, including
reducible specializations and orders of unbounded index.
Related uses of congruences and auxiliary prime elements in
bounded generation and polynomial parametrization appear in
\cite{Carter,Larsen,MorganRapinchukSury}.

\subsection{Fixed choices and polynomial operations}

Choose an odd prime $l$ away from the discriminant at
$W^\dagger$, put $G_0=\Q(\sqrt l)$, and write $R=\OO_{G_0}$
in a basis $1,\omega$. Fix a unit $\epsilon\in R$ of infinite
order. Set
\[
       S_0=\{s\text{ prime}:s\mid
                       2\prod_{j=1}^d(2^{2j}-1)\}.
\]
Choose a totally positive prime element $\gamma\in R$ of
prime norm $r>2d+2$, split and unramified over $\Q$, with
$r\notin S_0$, $r\ne l$, away from the same discriminant.
Take $D_*=lr$ and include $S_0,l,r$ and all primes ramifying
in $G_0$ in $S_*$. We may enlarge $S_*$. For every admissible
specialization, $T$ is unramified and maximal at $r,l$.
No field factor $K_i$ contains $G_0$ since $l$ ramifies in
$G_0$. Therefore
\[
 \mathcal A=R\otimes_\Z T\subseteq
 \widetilde{\mathcal A}=\prod_i\OO_{L_i},\qquad
 L_i=G_0 K_i,\qquad [L_i:\Q]=2d_i,\quad d_i=[K_i:\Q].
\]
This inclusion is an equality locally at $r$.
In the construction use only $\mathcal A$, in the tensor
basis. Write $w(Z)$ for its determinant of multiplication over
$R$ and $\nu(Z)=N_{G_0/\Q}(w(Z))$. Both are polynomial since
the multiplication table is given by reduction modulo a monic
polynomial.

For every unit class in $\mathcal A/r\mathcal A$ use one lift
$v$ satisfying also $v\equiv2\bmod m\mathcal A$. There is a
fixed finite list of formulas, by the fixed residue of $W$ at
$r$ and the Chinese remainder theorem. In particular
\[
            r\nmid\nu(v),\qquad \nu(v)\equiv 2^{2d}\bmod m.
\]
Start with a primitive $b_0\in R$ congruent to $\gamma$ modulo
$\nu(v)R$, obtained by the primitive column operation at that
level, and set
\[
                       Z_0=v+m b_0 U_0,\qquad U_0\in\mathcal A .
\]
Indeed $\gamma$ is primitive and $N_{G_0/\Q}(b_0)$ is prime to
$\nu(v)$. Thus $b_0,Z_0$ generate the unit ideal in $\mathcal A$.
In particular the construction works even as the integer
$\nu(v)$ varies with the inputs.

Maintain a primitive $b\in R$ and $Z\in\mathcal A$ generating the
unit ideal together. Equivalently $b$ and $w(Z)$ generate $R$,
by the determinant test on the finite free $R$-algebra.
Use the following operations.
\begin{enumerate}[leftmargin=1.6em]
\item When $\nu=\nu(Z)$ is nonzero and prime to $m$, write
$w=w(Z)$ and shear the column of $b$ to
\[
                    b+s\det(w,b)w,\qquad s\in\Z.
\]
Take every primitive lift of this column modulo $\nu$ and
$1\bmod mR$, by the matrix joining and lifting rules.
This preserves $b$ modulo $wR$, since $\nu\in wR$.
If $w$ is primitive, it reaches every primitive $b'$ with
$b'\equiv b\bmod wR$ and $b'\equiv1\bmod mR$.
Indeed $wR/\nu R$ has order $|\nu|$ and is generated additively
by $w$ by primitivity. Moreover $R/wR$ is cyclic of order
$|\nu|$ with $b$ a generator because $b$ is a unit there.
In a basis beginning with $w$ this says that $\det(w,b)$
is prime to $\nu$. Hence the shear gives all the required
residues.
\item For $b\equiv1\bmod mR$, replace $Z$ by
$Z+b(1-Z+mU)$ with $U\in\mathcal A$ free.
These are exactly the lifts of $Z\bmod b\mathcal A$ which
are $1\bmod m\mathcal A$.
\end{enumerate}

Perform the first, second, then first operation to obtain
$b_1,Z_1,b_2$. Keep $\nu(Z_0),\nu(Z_1)$ odd by fixed filters.
They are prime to $m$ since $Z_0\equiv2$ and $Z_1\equiv1\bmod m$.
Put $c=N_{G_0/\Q}(b_2)$. Primitivity gives
\[
                  \mathcal A/b_2\mathcal A\simeq T/cT .
\]
Indeed if $b_2=x+y\omega$, then $\gcdone{y}{c}$ and one
substitutes $\omega=-x/y\bmod c$ using a polynomial inverse.
The isomorphism uses the tensor order itself, with no index
denominator. Take every lift $A\in T$ of $Z_1$ in this quotient
with $A\equiv1\bmod mT$. This is possible since $c\equiv1\bmod m$. Also $c\ne0$ since
$b_2$ is primitive and belongs to a field.
As $Z_1$ is a unit modulo $b_2$, $N(A)$ is a unit modulo $c$.
This proves soundness of the formulas for every specialization.

\subsection{Reaching the specified element}

Fix the data of a target in Lemma~\ref{mv:lem:uniform}. For the
coverage proof only, choose a positive integer $D$ prime to $r$
with $D\widetilde{\mathcal A}\subseteq\mathcal A$. We use prime
generators in the separate $L_i$ subject to common rational
residue conditions at primes of $D$. These ensure the resulting
tuple lies in the order. At any prime outside $D$, divisibility
can be checked in the maximal orders. In particular, for an
element of $\mathcal A$ with norm prime to $D$ its principal
ideal is the contraction of its extension. This follows by
localization, since the element is a unit at every prime of $D$.

Choose a totally positive prime element $b\in R$ congruent to
$1\bmod mR$ and with norm in the desired class for $c$ modulo
$N(A_*)$. This uses the surjectivity of the norm on units
modulo each of the distinct unramified primes, followed by the
prime-in-progressions lemma. Avoid the primes of $D m N(A_*)$
and $S_*$. Next take a tuple $a=(a_i)$ of totally positive prime
elements in the $L_i$ satisfying
\[
       a\equiv A_*\bmod b\widetilde{\mathcal A},\qquad
       a\equiv1\bmod Dm\widetilde{\mathcal A},\qquad
       a\equiv2\bmod r\widetilde{\mathcal A}.
\]
Take the $a_i$ of distinct prime norms $\alpha_i$ away from
all the above primes, the norm of $b$, and ramification.
The prescriptions are unit classes. In particular $a\in\mathcal A$
and $a\equiv1\bmod m\mathcal A$.
Put $H=\prod_i(\alpha_i-1)$. We have $r\nmid H$ since
$\alpha_i\equiv 2^{2d_i}\bmod r$.

The residue of the lift $v$ at $r$ has yet to be chosen. For
\emph{each} of the finitely many lifts $v$ used above let $E_v$ be
the exponent of $(R/\nu(v)R)^\times$, taking one for a trivial
group. Define
\[
                         H'=H\prod_v E_v .
\]
In particular $H'$ is fixed before $q$ is chosen and will work
for whichever lift is selected in Lemma~\ref{lem:primechoice}.
Choose a totally positive prime element $q\in R$ with
$q\equiv b\bmod w(a)R$ and $q\equiv1\bmod mR$.
The level $w(a)$ is a product of distinct degree-one primes
above the $\alpha_i$, so these conditions are compatible.
Choose the prime $p=N_{G_0/\Q}(q)$ outside $S_*$, away from
ramification and all preceding primes, in particular with
$p\nmid DmrH'\prod_i\alpha_i$.

It remains to obtain a positive $M$, an integer $k$, a lift $v$
on our list, and $Z\in\mathcal A$ satisfying
\begin{align}
 M&\equiv1\bmod H',\qquad k\equiv0\bmod E_v,
            & q^M&\equiv\gamma^M\epsilon^k\bmod w(Z)R,
                   \label{mv:eq:path1}\\
 Z&\equiv a\bmod q^M\mathcal A,
            & Z&\equiv v\bmod m\gamma^M\mathcal A ,
                   \label{mv:eq:path2}
\end{align}
where $w(Z)$ is primitive and $\nu(Z)$ odd, prime to $m$.
The three operations then attain the sequence
\[
 (\gamma^M\epsilon^k,Z)\longrightarrow(q^M,Z)
       \longrightarrow(q^M,a)\longrightarrow(b,a).
\]
Indeed $\gamma^M\epsilon^k\equiv\gamma\bmod \nu(v)R$ by
\eqref{mv:eq:path1}. The first and last coordinates moved by
the shear are primitive since they are units times powers of
one degree-one prime, or a single such prime. Furthermore
$q^M\equiv b\bmod w(a)R$ by Fermat's theorem and $H\mid M-1$.
The final lift in the tensor quotient attains $A_*$.
\subsection{Choosing the primes and the exponents}

We supply \eqref{mv:eq:path1}--\eqref{mv:eq:path2}. The main point
is to use the same exponent $M$ for $q$ and $\gamma$, while
keeping $M\equiv1\bmod H'$. For $s\in S_0$ put $e_s=2$ for
odd $s$ and $e_2=3$. For each field $L_i$ put
\[
            a_{is}=v_s(e_s^{2d_i}-1),\qquad
            N_i=\prod_{s\in S_0}s^{a_{is}} .
\]
Some exponents may be zero. First we fix the common residues at
$q$ and $\gamma$. We will choose the higher digits only when we
know which logarithms must form bases.

\begin{lemma}[Compatible prime generators]\label{lem:primechoice}
With $a,H',q$ fixed as above, one can select a single lift $v$ from
the list at $r$ with the following property. Prescribe any finite
number of pairs of higher residues lifting $a\bmod q\mathcal A$
and $v\bmod\gamma\mathcal A$, to arbitrary positive powers of these
two primes. For each pair there is a tuple
$\pi_j=(\pi_{ij})_i\in\mathcal A$ having these residues and
$\pi_j\equiv v\bmod m\mathcal A$. Its components are totally positive
prime elements of $L_i$ with pairwise distinct rational prime norms
$\lambda_{ij}$, avoiding $2prmDH'$, all ramification and any further
finite set. They satisfy
\begin{equation}\label{mv:eq:sync}
 \lambda_{ij}-1=N_i C_{ij},\qquad
 \gcdone{C_{ij}}{H'},\qquad
 (q/\gamma)^{C_{ij}}\equiv1\bmod\pi_{ij}.
\end{equation}
The distinctness is across all pairs of indices $(i,j)$.
\end{lemma}
\begin{proof}
Fix $i$ and write $L=L_i$, $N=N_i$. In this proof Artin symbols
use arithmetic Frobenius. We work in $\OO_L$. At the primes above
$q$ and $r$ this loses no information about the tensor order,
since $p,r\nmid D$.

\proofpart{The initial ray class}
Prescribe a generator congruent to $e_s$ modulo $s^{a_{is}+1}$
for $s\in S_0$, to $2$ modulo every prime dividing $H'$ outside
$S_0\cup\{r\}$, and to $a_i$ modulo $q$. Modulo $Dm$ take a
rational integer $b_*$ common to all $i$, using $e_s$ at $s\in S_0$
and $2$ elsewhere. At overlapping primes use the larger precision.
These are unit residues, compatible since $p\nmid DmH'$,
$r\nmid Dm$ and $m$ is prime to $S_0$. Temporarily take the
residue $1$ at every prime over $\gamma$ and $\bar\gamma$.
At the primes over $q,\gamma,\bar\gamma$ the initial precision is
one, since $p$ and $r$ are unramified.

Let $\mathfrak m_0$ be this finite modulus with all real places
adjoined. Choose a totally positive lift $x_0$ by CRT and addition
of a sufficiently large positive integer in the finite modulus.
Let $H_0/L$ be the narrow ray class field of $\mathfrak m_0$
and $\tau_0$ the automorphism corresponding to $(x_0)$. The cyclotomic
field $L(\mu_N)$ is in $H_0$. Indeed, on roots of unity the Artin
map raises to the absolute ideal norm, and this is trivial on
the principal ray subgroup since the modulus includes $N$ and
positivity. Moreover
\[
                  N_{L/\Q}(x_0)\equiv e_s^{2d_i}
                            \equiv1\pmod{s^{a_{is}}}
                           \qquad(s\in S_0).
\]
Hence $\tau_0$ fixes $\mu_N$.

\proofpart{Adjusting the action on the radical}
Put $\eta^N=q/\gamma$ and $K=L(\mu_N,\eta)$.
The extension $H_0K/L$ is Galois. Restriction to $H_0$ is onto,
so choose any lift $\sigma_0$ of $\tau_0$. It sends $\eta$ to
$\zeta\eta$ for some $\zeta\in\mu_N$. Fix a prime of $H_0K$
over one prime $\mathfrak l$ of $L$ above $\gamma$. At
$\mathfrak l$ the element $q/\gamma$ has valuation $-1$.
Adjoining $\mu_N$ is unramified there since $r\nmid N$, and
$X^N-\gamma/q$ is Eisenstein over the resulting local field.
Thus inertia in $K/L$ fixes $\mu_N$ and realizes all maps
$\eta\mapsto\zeta'\eta$ for $\zeta'\in\mu_N$.
Inertia in $H_0K/L$ maps onto this inertia group. Choose an
element $\iota$ mapping $\eta$ to $\zeta^{-1}\eta$. Then
$\sigma_1=\iota\sigma_0$ fixes both $\eta$ and $\mu_N$, hence
all of $K$.

By local reciprocity the restriction of $\iota$ to $H_0$ belongs
to the image of the unit group at $\mathfrak l$. In terms of
generator residues this amounts to multiplying the prescribed
residue there by a unit, leaving all other residues and signs
unchanged. Indeed the kernel of the map from the ray class group
to the one with $\mathfrak l$ deleted is the image of those local
units. Choose a representative of this new residue.

\proofpart{The conjugate prime and the common lift}
At each prime over $\bar\gamma$ the radicand is a unit and $r\nmid N$,
so $K/L$ is unramified there. The local units therefore act
trivially on $H_0\cap K$. We may change the residues over
$\bar\gamma$ while keeping the identity on $K$. More explicitly,
two automorphisms of finite Galois extensions extend to the
compositum exactly when they agree on the intersection.
Multiply the residues over $\bar\gamma$ by a common
$t\in\F_r^\times$. This multiplies the absolute norm modulo $r$
by $t^{d_i}$, since this half of the residue algebra has dimension
$d_i$ over $\F_r$. As $r-1>d_i$, we can make the norm different
from $1\bmod r$. This also covers the possibility $r\mid H'$.

Make these choices once for every $i$. Together the two sets of
residues over $r$ give a unit of $\mathcal A/r\mathcal A$,
because the order is maximal there. Select its lift $v$ from
the fixed list. It satisfies $v\equiv2\bmod m\mathcal A$.
Only now do we specify the higher residues.

\proofpart{Raising the precision}
Let $\mathfrak m_1$ increase the precisions at primes over
$q,\gamma$ as requested, with narrow ray field $H_1$. Let
$\tau_1$ be the ray automorphism obtained from any totally
positive lift of the refined residues. Its restriction to $H_0$
is the adjusted ray automorphism just constructed.
We claim
\[
                        H_1\cap K=H_0\cap K .
\]
Indeed $H_1\cap K$ is abelian over $L$. At the primes in question
$K/L$ is tame, since adjoining $\mu_N$ is unramified and the
remaining degree divides $N$, prime to $pr$. In residue characteristic $s$ the principal units
form a pro-$s$ group. They map trivially to the inertia group
of a tame abelian extension, whose order is prime to $s$. Thus the local conductor exponent is at most
one. Elsewhere the modulus has not changed. The conductor divides
$\mathfrak m_0$, proving the claim by the ray class theorem
\cite[Ch.~I, \S1, p.~23, and Ch.~V, \S\S3, 5]{Milne}. Consequently
$\tau_1$ and the identity on $K$ agree on the intersection and
extend to $H_1K$.

\proofpart{Selecting the generators}
Chebotarev supplies a degree-one prime of $L$ with this Frobenius
at a place above it, avoiding the specified finite set. Its ray
class gives a totally positive generator $\pi_{ij}$ with the
refined residues, by the argument in Section~\ref{mv:sec:avoid}.
Exclude previously used rational primes at each choice.
The norm $\lambda_{ij}$ is congruent to $e_s^{2d_i}$ modulo
$s^{a_{is}+1}$, so $v_s(\lambda_{ij}-1)=a_{is}$.
For $s\mid H'$ outside $S_0\cup\{r\}$, the norm is
$2^{2d_i}\not\equiv1\bmod s$ by the definition of $S_0$.
The choice at $\bar\gamma$ handles $r$. This proves the first two
assertions in \eqref{mv:eq:sync}. At the chosen place Frobenius
fixes the unit $\eta$, so on reduction
\[
        1=\eta^{\lambda_{ij}-1}
           =(\eta^N)^{C_{ij}}=(q/\gamma)^{C_{ij}} .
\]
The last expression belongs to the base residue field, giving
the required congruence. Finally
$\pi_j-b_*\in Dm\widetilde{\mathcal A}\subseteq m\mathcal A$,
so $\pi_j\in\mathcal A$ and $\pi_j\equiv v\bmod m\mathcal A$.
\end{proof}

\paragraph{The two local approximations.}
Use Lemma~\ref{lem:primechoice} with $d+1$ pairs of residues,
indexed by $0\le j\le d$. With $v$ fixed but before prescribing
the higher digits, let $C$ be a positive multiple
of the exponents of the unit groups of $\mathcal A$ modulo
$q,\gamma,m$. At the primes $q,\gamma$ of $R$ the completed
algebras $\mathcal B_p,\mathcal B_r$ are products of unramified
integer rings of total rank $d$ over $\Z_p,\Z_r$. For $s=p,r$
put $f_s=v_s(C)$. The unit group of the residue algebra at $s$
has exponent prime to $s$, so the logarithm of the $C$-th power
of any local unit lies in $s^{1+f_s}\mathcal B_s$.

Choose the higher residues of $\pi_0$ to agree with $a$ modulo
$q^{1+f_p}$ and with $v$ modulo $\gamma^{1+f_r}$.
For $\pi_1,\ldots,\pi_d$ choose the lifts so that
\[
          s^{-1-f_s}\log(\pi_j^C),\quad 1\le j\le d,
\]
are a basis over $\Z_s$ for each of the two completed algebras.
Indeed multiplying a lift by $1+sz$ adds $(C/s^{f_s})z$ modulo $s$
to this normalized logarithm. The assertions use only the
logarithm and exponential on principal units at odd unramified
primes \cite[Ch.~II]{SerreLocal}. In particular a finite
precision suffices. Choose the primes with all these residues.

\paragraph{The final powers.}
Set $P_0=\prod_{i,j}(\lambda_{ij}-1)$,
$\epsilon_0=\epsilon^{P_0}$ and
$h_{ij}=v_{\pi_{ij}}(\epsilon_0-1)\ge1$. These are finite
since $\epsilon$ has infinite order. Choose $M>0$ satisfying
\[
       M\equiv1\bmod H',\qquad
       M\equiv0\bmod C_{ij},\qquad
       M\equiv0\bmod \lambda_{ij}^{h_{ij}}\quad\text{for all }i,j.
\]
This is possible by \eqref{mv:eq:sync} and the prime exclusions.
The completion at $\pi_{ij}$ is $\Q_{\lambda_{ij}}$.
By \eqref{mv:eq:sync}, $(q/\gamma)^M$ reduces to one there.
Its principal unit part is one modulo $\lambda_{ij}^{h_{ij}}$
by the last divisibility for $M$. Hence it lies in
$1+\lambda_{ij}^{h_{ij}}\Z_{\lambda_{ij}}$.

Use the two bases to express $\log(a/\pi_0)$ at $q$ and
$\log(v/\pi_0)$ at $\gamma$ in terms of the $\log(\pi_j^C)$.
By the Chinese remainder theorem approximate both lists of
coefficients by the same positive integers $t_j$ modulo $p^M$
and $r^M$, respectively. Then
\[
                  Z=\pi_0\prod_{j=1}^d\pi_j^{C t_j}
\]
has the required residues modulo $q^M,\gamma^M$, by
exponentiation, and it agrees with $v$ modulo $m\mathcal A$.
This proves \eqref{mv:eq:path2}.

Powers of $\epsilon_0$ exhaust
$1+\lambda_{ij}^{h_{ij}}\Z_{\lambda_{ij}}$ modulo any higher
power of $\lambda_{ij}$, since the logarithm of $\epsilon_0$
has valuation exactly $h_{ij}$. Thus one exponent $k'$ can
make $\epsilon_0^{k'}$ agree with $(q/\gamma)^M$ modulo every
prime power in $Z$. The moduli for this exponent are powers of
distinct $\lambda_{ij}$, all prime to $E_v$, so we can also
impose $E_v\mid k'$. Set $k=P_0 k'$. The contraction of
$Z\mathcal A$ to $R$ is $w(Z)R$ because each prime factor has relative
ramification and residue degrees one, the rational primes are
distinct, and they avoid $D$. For the same reason $w(Z)$ is
primitive in $R$. This gives \eqref{mv:eq:path1}, completing the
proof of Lemma~\ref{mv:lem:uniform} and Theorem~\ref{thm:avoid}.
\hfill$\square$

\section{Polynomial generation of residues at primes}\label{sec:tools}

We now turn to the arithmetic input in Theorem~\ref{thm:powers}.
The basic problem is to give a prime $p$ and a point modulo $p$
by a single polynomial map from a fixed finite list. The modulus
is one of the outputs. At other parameter values the same map
must still give the appropriate polynomial divisibilities.

\begin{definition}[Generation at primes]\label{def:prime}
Let $V$ be an integral variety of finite type over $\Q$. Write
$\RA(V)$ for the following property. On some nonempty affine open
$U=\Spec\Q[\mathbf t]/(h_1,\ldots,h_b)$ there are finitely many
integer polynomial tuples $(q,\mathbf a)$ such that
\[
                    h_i(\mathbf a)\in q\,\Q[\text{parameters}]
                    \quad(1\le i\le b).
\]
For every sufficiently large rational prime $p$ and every point of
$U(\F_p)$, one tuple takes the value $q=p$ and recovers all
coordinates of that point modulo $p$. We clear fixed denominators
when reducing the equations. Open conditions can be written by
adjoining an inverse variable.
\end{definition}

Statements about reduction always involve a fixed finite list of
polynomials, maps and identities. We spread them over $\Z[1/N]$
for a suitable fixed $N>0$ by clearing denominators, including the
denominators of witnesses for ideal membership. We then reduce at
primes not dividing $N$. In particular when a calculation uses
$\Q[\mathbf v]/(q)$ we reduce these finite data on the chosen
model. This convention also applies to free algebras described by
multiplication tables. Only the values needed for coverage are
required to be prime.
For instance, $\RA(\A^r)$ uses $q$ and $r$ independent parameters.
When restricting a family to a smaller open $g\ne0$, one can impose
$\gcd(q,g(\mathbf a))=1$ by Theorem~\ref{thm:avoid}, provided the
two polynomials have no common factor. Lemma~\ref{lem:shrink} treats possible
common factors and proves birational invariance.

\begin{theorem}[Prime generation]\label{thm:allprime}
Property $\RA(X)$ holds for every integral variety of finite type
over $\Q$.
\end{theorem}

The proof is in Sections~\ref{sec:constants}--\ref{sec:transfer}.
Sections~\ref{sec:extend}--\ref{sec:resolution} use the theorem
to pass from primes to arbitrary moduli and their powers.
The proof of prime generation does not use the extension theorem
or the simultaneous divisibility theorem.

The point of the theorem is the uniformity in $p$.
Lang--Weil estimates \cite{LangWeil} count points on a fixed
geometrically integral variety over finite fields. Here we require
a fixed list of polynomial maps reaching each specified residue
together with its prime. For affine space one takes
the coordinates and the modulus independently. For a rational
variety one can then change coordinates on a dense open, as below.
Theorem~\ref{thm:allprime} extends this conclusion to varieties
of arbitrary birational type. In particular it applies to a smooth
plane cubic, even though no nonconstant polynomial map from an
affine space in characteristic zero can have image in that curve.
A nonconstant line restriction would extend to a nonconstant map
from $\PP^1$ to the cubic, contradicting Riemann--Hurwitz.
Section~\ref{sec:elliptic} works out the two determinant divisions
for such a curve.

\proofpart{Several tests}
To require several gcd tests simultaneously, use the products formed
by choosing one entry from each test. For every prime the product
test succeeds exactly when all the tests succeed. A common
irreducible divisor of all products would divide every entry of
one test. Grouping a B\'ezout identity for the products according
to the entry chosen in a given test gives an identity for that test. When a new test is imposed on an existing family, all the
earlier outputs are composed with the new parameter substitutions.
Thus we need the polynomial gcd check in the parameter ring in use
at that stage.

\proofpart{Fixed constants}
We use the fixed residue rule of Lemma~\ref{lem:filter}.
When an identity of divisibility $A=q B$ is proved over the
rational polynomial ring, we use it numerically only at primes
avoiding the fixed denominators of $A,B,q$. For an integer
polynomial modulus $q$ prime to a fixed constant $D$, a polynomial
inverse of $D$ modulo $q$ is available on each residue class
$q\bmod D$. Indeed take $j$ with $jq\equiv1\bmod D$ and use
$(1-jq)/D$. Thus a rational coordinate can be replaced by an
integer polynomial representing its residue. This is distinct
from requiring the rational coordinate itself to be integral. In
particular we can require the numerical gcd in a test to equal a
fixed $d>0$ by first imposing divisibility, then using avoidance on
the divided entries. Invertible affine changes over $\Q$ preserve
the polynomial gcd condition.

\begin{lemma}[Shrinking and changing coordinates]\label{lem:shrink}
The property $\RA$ is birationally invariant. In any chosen affine
model one can work on a smaller nonempty open. The identities on
this open, with integer equations, can be taken to have witnesses
in the integer polynomial ring. Any fixed finite set of primes can
be excluded from the polynomial moduli.
\end{lemma}
\begin{proof}
Use a common open where all required expressions and their inverses
are defined. After clearing constants it suffices to make one
polynomial $G=g(\mathbf a)$ a unit modulo $q$. Discard constant
moduli and families with $G=0$ identically, since they give no
necessary large-prime inputs. A modulus attaining arbitrarily large
primes has content one. Divide $q$ by its full primitive polynomial
gcd $B$ with $G$. At a required input $q=p$ with $p\nmid G$,
the value $B$ is $\pm1$. Retain both signs for $q/B$.
If a repeated factor of $q$ still divides $G$, remove its entire
remaining power in $q$ by the same argument. All old identities
survive because the new modulus divides the old one. Now apply
Theorem~\ref{thm:avoid} to the new modulus and $G$. Use the resulting
inverse to evaluate rational functions modulo that modulus. The
identities on the new open hold over $\Q$ by substitution, including
the inverse identities. Equations with integral left side and
witnesses with constant denominators have integral witnesses at
the required inputs since $p$ avoids those denominators. Apply
the fixed residue rule to the witnesses. Further exclusion of
finitely many primes is a fixed filter. This proves the claim on a
dense open, which suffices in Definition~\ref{def:prime}.
\end{proof}

\begin{corollary}[Evaluating a prescribed map]\label{cor:maps}
Suppose a finite list of polynomial tuples as in
Definition~\ref{def:prime} attains a collection of residue points
with their exact primes. One may append arbitrary free affine
coordinates, impose any specified finite list of nonvanishing
conditions at those primes, and evaluate a regular map given by
fractions with these denominators. The new list attains the image
of every originally attained point satisfying the conditions,
apart from a fixed finite set of primes. The map need not be
dominant.
\end{corollary}
\begin{proof}
Give the new coordinates independent parameters. In the proof of
Lemma~\ref{lem:shrink} use exactly the product of the specified
denominators and guards for $G$. A desired input survives division
by the common factors and one of the choices of sign. It also
survives avoidance and the fixed residue substitutions. Evaluating
the fractions modulo the new modulus gives the identities of the
target by substitution. In particular this works when the desired
image is contained in a proper closed subvariety of the target.
\end{proof}

\proofpart{Chinese remainders}
For $aA+bB=1$ the residues $s\bmod A$ and $t\bmod B$ have joint lifts
$s b B+t a A+ABw$, with $w$ free. These are polynomial identities.
In several independent blocks of parameters nonzero moduli are
pairwise coprime as polynomials over $\Q$ before imposing the numerical
coprimality tests. Theorem~\ref{thm:avoid} then supplies the coefficients.
When a modulus is the constant $1$ it can simply be omitted.

\subsection{Extracting a point from a finite algebra}

\begin{lemma}[Scalar evaluation from a matrix]\label{lem:matrix}
Let $T$ be a finite free commutative algebra of rank $d$ over a ring
$R$ with basis beginning with $1$. Let $B$ be the multiplication
matrix of $\alpha\in T$ in column convention. If $\det B=0$ and the
maximal minors of the last $d-1$ rows generate $R$, the quotient
$T/\alpha T$ is canonically $R$ via the constants. The values of
all basis elements in this quotient are polynomial in the matrix
entries and witnesses for the minors.
\end{lemma}
\begin{proof}
Call the last rows $C$ and the first row $b$. The minor identities
give a right inverse $L$ to $C$ by adding embedded adjugates.
Then $b=bLC$. Indeed on inverting any maximal minor, eliminate
the corresponding entries of $b$ using $C$. The remaining entry is
zero by the determinant condition, so $b$ lies in the row span of
$C$. The localizations cover $\Spec R$. Thus the image of $B$ is
the graph of $bL$ over $R^{d-1}$. The projection
$(s,v)\mapsto s-bLv$ identifies the additive quotient with $R$,
and the inclusion of the constants is a ring homomorphism. This
also works for $d=1$ with the empty minor equal to one.
\end{proof}

In the main constructions $R$ is a parameter ring modulo a polynomial
$M$. The calculation also applies when $M$ takes the value zero.
At a numerical specialization, any given scalar evaluation killing
$\alpha$ must agree with this unique map fixing the constants.

\subsection{Coprimality after a change of parameters}\label{sec:ranktests}

A polynomial B\'ezout identity survives every substitution.
A gcd of one over $\Q$ alone gives no such guarantee. For instance,
$X,Y$ become $s,st$ under $(X,Y)=(s,st)$. We will impose related
tests together and leave a final independent vector of parameters
until the polynomial gcds have been checked. The following lemma
isolates the part of the check that works over an arbitrary ring
of earlier polynomial parameters.

\Needspace{12\baselineskip}
\begin{lemma}[A free vector in a multiplication matrix]\label{lem:freerank}
Let $R=\Q[\mathbf s]$ and let $T$ be a commutative $R$-algebra
free of rank $d\ge1$ with basis beginning with $1$. Suppose its
generic fibre is \'etale. Fix $B\in T$ and $0\ne\lambda\in R$.
Write $Z$ for an element whose $d$ coordinates are new independent
variables. Let $A$ be multiplication by $B+\lambda Z$ and put
$\Delta=\det A$. Consider the lists
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item $\Delta$ and the maximal minors of the last $d-1$ rows of $A$,
\item $\Delta$ and the $d$-rowed minors of $[A\mid H]$, where the
column $H\in T$ is a unit in the generic fibre.
\end{enumerate}
Every irreducible common factor of either list in $R[Z]$ divides
$\lambda$. For (i) alone no $H$ is required.
\end{lemma}
\begin{proof}
First consider an irreducible polynomial in $R$ not dividing
$\lambda$. Over the fraction field of the quotient of $R$ by
this polynomial we can set $Z=(1-B)/\lambda$. This gives
$\Delta=1$, even when the specialized algebra is nonreduced.

A factor involving $Z$ stays nonconstant over an algebraic closure
of $\operatorname{Frac} R$. There the algebra splits as a product
of $d$ copies of the field. The entries $y_1,\ldots,y_d$ of
$B+\lambda Z$ in this product are independent affine coordinates
and $\Delta=\prod_i y_i$. At the generic point of $y_i=0$ the
image of $A$ is exactly the kernel of evaluation on component $i$.
Since that evaluation sends $1$ to $1$, its kernel maps isomorphically
onto the quotient by the line spanned by $1$. This quotient is
represented by the last $d-1$ coordinates in the original basis.
Thus one of the minors in (i) is nonzero. The $i$-th component
of $H$ is nonzero, so adjoining this column gives the whole
space and one of the minors in (ii) is nonzero. No factor $y_i$
is common to either list. For $d=1$ the empty minor is one.
\end{proof}

The same conclusion holds with $\Delta$ replaced in a list by
any polynomial divisor of $\Delta$. In particular, after earlier
substitutions one only has to check generic \'etaleness, the unit
condition when needed, and the irreducible divisors of the current
$\lambda$. The independence of $Z$ is essential.

\section{Extending a residue to a multiple of its modulus}\label{sec:extend}

Here is the arithmetic step of the reduction. It works with one
point whose \emph{own} derivative is a unit. Other roots in the
same fibre may coincide modulo the primes of the target.

\begin{lemma}[Correcting an invertible ideal]\label{lem:class}
Let $T$ be an order in $\prod_{j=1}^b K_j$ with $K_j$ number fields,
and let $I$ be an invertible integral ideal. Outside any prescribed
finite list one can choose distinct rational primes $q_j$ and
degree-one prime ideals $Q_j$ of $T$, one from each factor above
$q_j$, such that
\[
                             I\prod_j Q_j=\alpha T
\]
for an element $\alpha\in T$. If $T$ is maximal at a prime $\ell$
and $I$ is the unit ideal there, the ray moduli used in choosing the
$q_j$ may be taken prime to $\ell$.
\end{lemma}
\begin{proof}
Let $\widetilde T=\prod_j\OO_{K_j}$ and choose $C>0$ with
$C\widetilde T\subseteq T$, omitting $\ell$ in the indicated case.
By approximation choose a nonzerodivisor $a\in I$ generating
$I$ locally at all primes of $C$. Indeed the invertible module is
free of rank one over each of the corresponding semilocal rings.
Approximate the local generators in $I$ by the Chinese remainder
theorem, avoiding zero in each field. The fractional ideal
$J=a^{-1}I$ is locally $T$ there. Write
$J\widetilde T=\prod_j J_j$. In $K_j$ take a degree-one prime
$\mathfrak q_j$ representing the inverse of the ordinary ray class
of $J_j$ modulo $C\OO_{K_j}$. The ray class theorem and Chebotarev
give infinitely many choices \cite[Ch.~V, \S3, and Ch.~VII, \S7]{Milne}. Prime ideals of
residue degree greater than one over $\Q$ have density zero.
Write $J_j\mathfrak q_j=(b_j)$ with $b_j\equiv1\bmod C$ locally at
the primes of $C$. The tuple $b=(b_j)$ is a unit of $T$ locally
there, since both $b$ and its inverse are congruent to one.
Away from $C$ the order is maximal. Thus $J\prod Q_j=bT$ everywhere
and $\alpha=ab$ has the required property. Integrality follows from
the equality of ideals.
\end{proof}

\begin{theorem}[Extension with prescribed residue]\label{thm:extension}
Let $f(T,\rw)\in\Z[T,\rw]$ be monic of degree $d>0$ in $T$, with
nonzero discriminant over $\Q(\rw)$. Let $h(T,\rw)\in\Z[T,\rw]$.
Use the chart
\[
                 f(t,\rw)=0,\qquad h(t,\rw) f_T(t,\rw)
                                \text{ invertible}.
\]
Suppose that every irreducible factor of $f$ on which $h$ is not
identically zero has property $\RA$.
Suppose earlier polynomial outputs give a modulus $m$, a residue
$(t_0,\rw_0)$ in this chart modulo $m$, and polynomial witnesses
for the equation and the inverse. There is a finite continuation
giving a modulus $M$ and $(t,\rw)$ in the chart modulo $M$, with
witnesses, such that
\[
              m\mid M,\qquad (t,\rw)\equiv(t_0,\rw_0)\pmod m .
\]
It attains every prescribed nonzero integer $M$ divisible by a
nonzero input $m$ and every compatible numerical residue on the
chart modulo $M$. All old parameters and outputs can be retained at their specified
values. There is no coprimality requirement between $m$ and $M/m$.
\end{theorem}

The proof uses one auxiliary point on the retained hypersurface
at each correcting prime. The number of these primes is bounded
by the degree of $f$, even though the orders can have arbitrarily
large class groups.

\begin{proof}
\proofpart{Deleting unused components}
Write $f=f_0 f_1$, with $f_0$ the product of those monic irreducible
factors dividing $h$. By monicity and Gauss's lemma $f_0$ divides $h$
integrally. The inverse for $h$ supplies one for $f_0$. Thus one
can replace $f$ by $f_1$, keeping $h$, since $f_T=f_0(f_1)_T$ on
$f_1=0$. If no factor remains, all admissible levels have absolute
value one and one uses those constants and free coordinates.
Henceforth assume $h$ is nonzero on the generic point of each
component.

\proofpart{Numerical data}
Write $(t_*,\rw_*)$ for the target modulo $M_*$. Choose an integral
lift $\rw^*$ modulo $M_*$ at which the discriminant is nonzero.
For each factor shrink the open of Definition~\ref{def:prime} so
that residues on it give the required coordinates by
Lemma~\ref{lem:shrink}. We may moreover require that every geometric
point of the fibre over $\rw^*$ belongs to the chosen opens in
characteristic zero. In fact a proper closed subset of a component
has proper closed image under the finite map to the base, and each
component dominates the base. The excluded locus is a proper
algebraic set, which an integral congruence class can avoid.
For a base of dimension zero the opens are the full components.

Use the order and ideal
\[
 T^*=\Z[\theta]=\Z[T]/(f(T,\rw^*)),\qquad
 I=\ker(T^*\longrightarrow\Z/M_*\Z,\ \theta\longmapsto t_*).
\]
The index is $|M_*|$. For each $p\mid M_*$ the root lifts uniquely
to $\Z_p$ in its residue class modulo $p$ by the derivative
hypothesis. The corresponding linear factor is comaximal with the
remaining factor over $\Z_p$. The order at $p$ therefore splits as
$\Z_p$ times another algebra, and $I$ is $(M_*)$ on the first
factor and the full algebra on the rest. This proves invertibility,
also at primes where the other factor is ramified.

Apply Lemma~\ref{lem:class} with all primes of $M_*$, the
discriminant, the exceptional opens and any fixed exclusions removed.
The finitely many primes where a fibre point can leave an open after
reduction can be removed, for instance by taking norms of its
nonzero denominators. We obtain $b\le d$ primes $q_j$, simple residues
$t_j\bmod q_j$ with $\rw=\rw^*$, and a generator $\alpha_*$ with
\begin{equation}\label{eq:norm}
                      |N(\alpha_*)|=|M_*|\prod_j q_j .
\end{equation}
The prime hypothesis gives these $q_j,t_j,\rw^*\bmod q_j$. Only this
use of the hypothesis matters. It suffices throughout if the chosen
prime residues, with their prime moduli, are attainable.

\proofpart{Polynomial construction}
Allow all lists of at most $d$ of the finitely many prime families
in independent parameters. Constant auxiliary moduli can be ignored
by increasing the exclusions on the numerical primes. Impose pairwise
coprimality of $m,q_1,\ldots,q_b$ and invertibility of the fibre
discriminant modulo each $q_j$. The latter requirement is included
in the choice of the prime opens by Lemma~\ref{lem:shrink}. If one
uses a different auxiliary construction, the same removal of common
factors applies. The branch $m=0$ identically requires no coverage.
Write $Q=\prod_j q_j$ and use all CRT lifts of $\rw$ at the levels
$m,q_j$, with the final independent term $mQ\mathbf u$. At this
point fix a branch of the preceding substitutions. Drop it if
$mQ$ vanishes identically, since the prescribed levels are nonzero.
The pairwise B\'ezout identities for the levels and the inverse
identities at the prescribed residues now hold polynomially.
Over the fraction field of the parameters chosen before $\mathbf u$,
the map $\mathbf u\mapsto\rw$ is an invertible affine change.
Consequently both the discriminant of $f$ and
$\Res_T(f,h)$ are nonzero polynomials in the current parameters.
For the resultant we used the deletion of the factors dividing $h$.
This argument includes the case of no base variables.

Work in the polynomial algebra with basis
$1,\theta,\ldots,\theta^{d-1}$ and relation $f(\theta,\rw)=0$.
At each level $a=m,q_j$ take an independent unrestricted coefficient
vector $U_a$ and give $\alpha$ the residue
\[
                 U_a(\theta)-U_a(t_a)\cdot1\pmod a ,
                   \qquad t_m=t_0,\quad t_{q_j}=t_j .
\]
Join the vectors by CRT and add $mQZ$ with all $d$ entries of $Z$
free. This reaches $\alpha_*$ because each evaluation kills it.
The determinant $N(\alpha)$ is divisible by $mQ$ as a polynomial.
Indeed at each level the row of evaluation starts with one and
annihilates the multiplication matrix, and the levels generate
pairwise comaximal ideals. Put
\[
                          M=\pm N(\alpha)/Q .
\]
Use both signs. This is a polynomial multiple of $m$. Its quotient by $m$
is retained, including when the next step needs it as a separate
coordinate.

\proofpart{The two rank tests}
Let $A$ denote multiplication by $\alpha=B+mQZ$, where $B$
is the CRT representative before adding the final free vector.
Write $\mathcal L$ for the maximal minors of the last $d-1$
rows of $A$. We need the two numerical tests
\begin{equation}\label{eq:tests}
                  \gcd(M,Q)=1,\qquad \gcd(M,\mathcal L)=1 .
\end{equation}
We check polynomial gcds in the ring \emph{after} the substitutions
on the levels. Let $R$ be the polynomial ring over $\Q$ in all
current parameters except $Z$. Thus $m,Q,\rw,B$ have entries in
$R$, and the independent vectors $U_a$ have not been subjected
to any further substitutions. For a prime factor of a level we
work over the fraction field of the quotient of $R$ by that factor.
Such a factor is independent of all $U_a$ since the levels were
constructed first.

\emph{Factors of $Q$.}
Let $\rho$ divide $q_j$. All other levels are units modulo $\rho$
by their B\'ezout identities. The discriminant is a unit there,
so after a field extension the fibre splits into $d$ components,
one given by $t_j$. The residue of $B$ is $U_{q_j}(\theta)-
U_{q_j}(t_j)$. Subtracting the specified coordinate from all
coordinates of a free vector gives zero in that component and
$d-1$ independent entries in the others. To check the determinant
\emph{after division by $Q$}, expand in the free vector $Z$.
The part of $M$ homogeneous of degree one in $Z$ is
\[
       \pm m\,[s]\, N(B+sZ),
\]
where $[s]$ denotes the coefficient of $s$. Indeed the linear
part of $N(B+mQZ)$ has a factor $mQ$ before division. Modulo
$\rho$ the displayed expression becomes $\pm m$ times the
specified component of $Z$ times the product of the other
components of $B$. It is nonzero. Hence $\rho\nmid M$, regardless
of its multiplicity in $Q$. This proves the first polynomial gcd
and excludes these factors from every test containing $M$.

\emph{Factors of $m$.}
For $\rho\mid m$ the prescribed simple root $t_0$ splits the
fibre as a field times a complementary algebra. The complement
need not be reduced. In it $U_m(\theta)-U_m(t_0)$ is a generic
element, since subtraction of the scalar component maps the full
vector space onto the evaluation kernel. A generic element of
the complement is a unit, as its determinant takes the value
one at the identity. Hence the image of $A$ over this field
is the evaluation kernel. Projection off the constant coordinate
is an isomorphism on that kernel, so some member of $\mathcal L$
is nonzero modulo $\rho$.

\emph{All remaining factors.}
The preceding discriminant calculation gives the generic
\'etaleness needed in Lemma~\ref{lem:freerank}. Apply part~(i)
with $\lambda=mQ$. Since $M$ divides $\det A$ over $\Q$, the
lemma excludes every remaining common factor of $M,\mathcal L$.
At the numerical target $Q$ is prime to $M_*$. At every prime
of $M_*$ the image ideal is the evaluation kernel by the local
description of $I$, so the last-row test also succeeds.

\proofpart{Keeping the chart open}
Put $H=h(\theta,\rw)f_T(\theta,\rw)$ and write $\mathcal H$
for the $d$-rowed minors of $[A\mid H]$. Require
$\gcd(M,\mathcal H)=1$. The discriminant and resultant checked
above make $H$ a unit in the generic fibre, so part~(ii) of
Lemma~\ref{lem:freerank} again leaves only divisors of $mQ$.
Those of $Q$ do not divide $M$. At a divisor of $m$ the image
of $A$ is the evaluation kernel just computed and the evaluation
of $H$ is a unit by the input witness. The augmented matrix is
therefore surjective there. The same argument applies at every
numerical prime of $M_*$ by the target chart condition.

Now impose all three tests \emph{simultaneously} by the product
rule of Section~\ref{sec:tools} and Theorem~\ref{thm:avoid}.
Only at this point do we substitute in the free vectors.
Modulo $M$, Lemma~\ref{lem:matrix} gives the scalar evaluation
$t$ of $\theta$. The minor witnesses give a right inverse to
$[A\mid H]$ by summing embedded adjugates. In particular there
exist a column $v$ and a scalar $w$ with $Av+wH=1$ modulo $M$,
where $1$ denotes the unit of the fibre algebra. Evaluating
kills $Av$ and yields $w h(t,\rw) f_T(t,\rw)=1$ modulo $M$.
Since $m\mid M$, uniqueness of the evaluation gives $t=t_0$
modulo $m$. At the prescribed input the same uniqueness modulo
$M_*$ recovers $t_*$. This proves coverage with all witnesses.
\end{proof}

\section{Simultaneous divisibility at modulus zero}\label{sec:zero}

The next result uses no prime-generation hypothesis. We first
construct maps into an affine space which land on a specified smooth
variety when a determinant vanishes.

\begin{lemma}[An integral point on a smooth affine variety]\label{lem:zero}
Let $V\subset\A^N_\Q$ be smooth of pure dimension $r$ with ideal
$J=(g_1,\ldots,g_s)$, using integer generators over $\Q$. There are
finitely many polynomials $M$ and tuples $\mathbf a$ over $\Z$,
with
\[
                    J(\mathbf a)\subseteq (M)
                       \quad\text{over }\Q,
\]
such that every integral point $P$ of $V$ occurs with $M=0$ and
$\mathbf a=P$.
\end{lemma}
\begin{proof}
Put $c=N-r$. Choose a finite projection
$\rho:V\to\A^r$ given by integer polynomials of degree two with
leading forms having no common zero on the part at infinity of the
projective closure. One may square general linear forms. Add
arbitrary linear terms with coefficient matrix $A$ and call the
result $\rho_A$. The map
\[
             (P,A)\longmapsto (\rho_A(P),A)
\]
is finite. Indeed the projective closure of the graph over the base
has no points at infinity by the leading-form condition. Its affine
graph is proper and affine over the base. The source is smooth of
the same dimension as the regular base, so the map is finite flat
by miracle flatness \cite[Tag 00R4]{stacks}. Each nonempty component dominates the base.
The algebra $T$ of the universal fibre is therefore finite projective
over $\Q[A,\rw]$, where $\rw$ denotes the base value. It is free
by Quillen--Suslin \cite{QS}. We take a basis beginning with one,
since the trace divided by the rank splits off the unit and the
complement is again free. Fix this basis, including polynomial
representatives in the ambient coordinates, and its multiplication
table. The finitely many fixed expressions have fixed denominators.

\proofpart{Choosing the differential at the point}
The $c$-rowed minors of the Jacobian of the $g_i$, together with
the $g_i$, have no common geometric zero. Their ideal contains an
integer $D>0$. At each integral $P\in V$ the gcd of the $c$-rowed
minors therefore divides $D$. Choose $A$ so the Jacobian at $P$
of the equations
\[
                 g_i(X)=0,\qquad \rho_A(X)-\rho_A(P)=0
\]
has maximal minors with gcd dividing $D$. Indeed put the first rows
in Smith form by integer unimodular operations. The additional $r$
rows can be the complementary coordinate rows in the transformed
basis since the entries of $A$ are free. Set $\rw=\rho_A(P)$.

\proofpart{A bounded multiple of an idempotent}
For any choice of $N$ of these equations $G_i$ write
\[
              G_i(X)-G_i(P)=\sum_j H_{ij}(X,P)(X_j-P_j)
\]
by replacing one coordinate at a time. Here $H_{ij}$ is integral
and $H_{ij}(P,P)$ is the derivative. In the fibre algebra the
adjugate shows that $\det H$ annihilates every $X_j-P_j$.
Take an integer linear combination $\delta$ of the determinants
whose value at $P$ is $D$. Then $e=\delta/D$ is the idempotent
characterized by
\[
               e(P)=1,\qquad e\,a=a(P)e\quad(a\in T_P),
\]
where $T_P$ denotes the specialized fibre. These identities follow
because the $X_j$ generate the fibre. All degrees of the divided
differences are bounded independently of $P,A$. Consequently a
single integer $L>0$ makes the coordinates of $L(1-e)$ integral
in the fixed basis at every such input. To see this, express the
bounded list of ambient monomials in the basis over $\Q[A,\rw]$
and clear their denominators and $D$. The coefficients of the
integer combination need no size bound.

\proofpart{The varying determinant}
Now take $A,\rw$ and all basis coordinates of $\alpha$ free over
$\Z$. Let $B$ be its multiplication matrix times a fixed integer
$C>0$ clearing the denominators of the table. Set $M=\det B$.
At the chosen $\alpha=L(1-e)$ the matrix represents
$a\mapsto CL(a-a(P)e)$. We bound the gcd of the
maximal minors of the last $d-1$ rows, where $d=\rank T$.

For each $j>1$ the column for the $j$-th basis element minus its
value at $P$ times the first column is $CL$ times the corresponding
standard column in the last rows. The denominators of those values
divide a fixed $C_1$, because the basis representatives are fixed
rational polynomials. By multilinearity the gcd of the last-row
minors divides $(C_1CL)^{d-1}$. Also $M=0$. Thus for the gcd of
$M$ and those minors we need only finitely many positive values.

To check the polynomial gcd use Lemma~\ref{lem:freerank}(i)
over $\Q[A,\rw]$ with free vector $Z=\alpha$, translation zero
and $\lambda=1$. Indeed the generic algebra is reduced since it
is a localization of the coordinate ring of the smooth source
of the finite projection. It is finite and hence \'etale in
characteristic zero. Multiplication by the fixed scalar $C$
only rescales the determinant and the minors by nonzero constants.
There is therefore no possible common factor.

For each positive $g\mid(C_1CL)^{d-1}$ impose divisibility of
$M$ and all the indicated minors by $g$ using full residue classes
of the parameters modulo $g$. On each class the entries divided
by $g$ are integer polynomials. The change of parameters is an
invertible affine map over $\Q$, so these divided entries still
have polynomial gcd one. Apply Theorem~\ref{thm:avoid} once to
this list. Its witnesses give a combination of the original
entries equal to $g$, a unit over $\Q$. Every numerical target
survives on the branch for its actual gcd.

Apply Lemma~\ref{lem:matrix} over the rational polynomial ring
modulo $M$. The scalar values of the ambient coordinates give
$\mathbf a$ with $J(\mathbf a)\subseteq(M)$. They have fixed
denominators, since the allowed numerical gcd values are fixed.
At the chosen input the multiplication image is the kernel of
evaluation at $P$, so the quotient recovers $P$. Apply the fixed
residue rule to $\mathbf a$. This proves the assertion, also for
rank one with the empty minor convention.
\end{proof}

\begin{theorem}[Zero modulus with prescribed multiplicity]\label{thm:zero}
Given any finite list $F_i\in\Z[\rx]$ and integer $k\ge1$, there are
finitely many integer polynomial tuples $(M,\mathbf a,b_1,\ldots,b_s)$
such that
\[
                        F_i(\mathbf a)=M^k b_i
\]
identically, and every integer common zero $P$ occurs with $M=0$,
$\mathbf a=P$ and $b_i=0$ for every $i$.
\end{theorem}
\begin{proof}
The case of the zero ideal is immediate, with free $\rx$ and
zero quotients. If the common zero set is empty there are no
required targets. Resolve the reduced common
zero set \cite{resolution} by finitely many smooth varieties projective over it in
such a way that every rational point lifts to a rational point of
one of them. Explicitly, resolve each component, use the open where
the resolution is an isomorphism, and repeat on the reduced closed
complement of these opens. One can take the opens disjoint from
all other components. The dimension decreases.

Embed each resolution as a closed variety in $\A^n\times\PP^a$.
Replace the homogeneous coordinates $[u]$ by a vector $u$ and a
dual vector $v$ satisfying $v u=1$, retaining the equations for
$(\rx,[u])$. This is closed affine and smooth. Indeed, locally over
the resolution it is a product with $\mathbb G_m\times\A^a$.
For an integral $\rx$ and a rational projective lift one can choose
a primitive integral $u$ and then an integral $v$ by B\'ezout.
Thus all required points lift integrally to one of the smooth affine
varieties in Lemma~\ref{lem:zero}.

Let $R$ be a rational polynomial ring on one resulting family.
The map from the smooth affine coordinate ring to $R/(M)$ lifts
to $R/(M^j)$ for every fixed $j$, by formal smoothness applied
to the nilpotent kernel \cite[Tag 00TH, Proposition~10.138.13]{stacks}. Use $j=k+1$. Choose
polynomial representatives for the new coordinates and retain the
$\rx$ coordinates $\mathbf a$. Then
$F_i(\mathbf a)=M^{k+1}c_i$ over $R$. At the prescribed $M=0$
the coordinates are unchanged and the desired quotients $b_i=Mc_i$
are zero. Hence all these outputs are integral at those inputs,
even when the chosen lifts have fixed denominators. The fixed
residue rule gives integer polynomials and keeps every such input.
\end{proof}

\section{Proof of the simultaneous divisibility theorem}\label{sec:resolution}

We prove Theorem~\ref{thm:powers} using Theorem~\ref{thm:allprime}
from Section~\ref{sec:transfer}. The latter will be proved independently
of this section and of Theorem~\ref{thm:extension}. The case $m=0$
is Theorem~\ref{thm:zero}, and if all $F_j$ are identically zero
we may use free $m,\rx$ and zero quotients. Assume from now on that
$m\ne0$ and the ideal of the $F_j$ is nonzero.

Principalize this ideal on $\A^n_\Q$ by a projective morphism
$\pi:Y\to\A^n_\Q$ from a smooth variety, an isomorphism off the
common zero set, with the transformed ideal supported on a divisor
with strict normal crossings over $\Q$
\cite[Theorem~1.0.1]{resolution}. For the unit ideal use the identity
map with empty divisor. The local data on $Y$ will be chosen
independently of the target integers. We call a point over $\Z_p$,
or a point in a specified $p$-adic coordinate neighbourhood, an arc.

\subsection{Charts at good primes}

At a point of the resolution, choose regular parameters
$s_1,\ldots,s_n$ defining an \'etale map to $\A^n$ on a neighbourhood,
with the components through the point defined by $s_i=0$ for
$1\le i\le r$. This is the strict normal crossings condition.
Shrink the neighbourhood to exclude all other components. We have
\begin{equation}\label{eq:local}
             F_j(\pi(s,t))=U_j(s,t)\prod_{i=1}^r s_i^{a_i},
                  \qquad a_i>0 ,
\end{equation}
where the $U_j$ generate the unit ideal. Here $t$ is a primitive coordinate in a standard
\'etale presentation
\begin{equation}\label{eq:chart}
               f(t,s)=0,\qquad h(t,s) f_t(t,s)\ne0 ,
\end{equation}
where $f$ is monic in $t$ and the expression on the right
of the comma denotes a unit on the chart. We use the local form of \'etale
morphisms \cite[Tag 0G1A, Proposition~10.144.4]{stacks}. Inverting base functions is permitted.
If the coefficients of a monic equation involve a denominator
$D(s)$ invertible on the chart, replace $t$ by $D(s)t$ and
multiply the equation of degree $d$ by $D(s)^d$ after the change.
The result is monic with integral polynomial coefficients, after
including constant denominators in $D$. Incorporate $D$ into the
inverted functions. The coordinates $\pi$, the $U_j$ and witnesses for their unit ideal are
regular on the chart. Here and below the notation $\pi(s,t)$
means the tuple of coordinate functions of the map on that chart.

We record how to restrict \eqref{eq:chart} to
coordinate intersections. For each subset $I\subseteq\{1,\ldots,r\}$
put $s_i=0$ for $i\in I$. Remove every factor of the restricted polynomial on which the open condition fails
identically, with all its multiplicity. This removes in particular
all repeated factors. These removed factors
are units on the restricted open. In fact, writing
$H=h f_t$ on restriction, their product divides a power of $H$
by monicity, and on the retained roots the old derivative equals
the new derivative times the removed product. One may describe
the restricted chart using the new monic equation and the old
$H$ as an inverted function, together with the new derivative.
The polynomial identities for passing between the two presentations
use only the inverse for $H$ and the indicated factorization.
Empty opens can be omitted. Thus every nonempty restricted chart
has the form needed for Theorem~\ref{thm:extension}, and its
retained irreducible factors are birational to components of the
corresponding intersections. These observations apply to every
ordering of the components.

Choose a finite chart cover. Spread the resolution, its projective
embedding, all chart identities, the open cover and its normal
crossings data over $\Z[1/N]$ for some $N>0$. This is possible by
finite presentation and clearing the finitely many denominators.
We write $S$ for the primes of $N$. When using one of the charts
over $\Z/M\Z$ with $\gcd(M,N)=1$, inverses for the constants are
supplied by fixed residue substitutions. Equivalently one can
require $N$ to be included in $h$.

\subsection{The finitely many exceptional primes}\label{sec:bad}

Fix $p\in S$. We give a separate block for this one prime. We
cannot use a bounded-valuation assertion about the original
polynomials near a common zero. Instead we change the coordinates
on finitely many $p$-adic neighbourhoods.

The set
\[
                    K_p=\pi^{-1}(\Z_p^n)\subset Y(\Q_p)
\]
is compact by the projective embedding. Cover it by finitely many
neighbourhoods of the following form. At a centre $P$ use a
characteristic-zero chart as above, taking as active coordinates
just the $s_i$ that vanish at $P$ among the divisor coordinates.
All other divisor coordinates are units over $\Q_p$ with constant
valuation after shrinking. By multiplying coordinates by fixed
powers of $p$, arrange $s(P),t(P)$ integral locally. Clear constants
in a defining equation $g(t,s)$, so $g$ has integral coefficients
and $\lambda=v_p(g_t(P))<\infty$. At this step $g$ need not be
monic. Choose integers $C>\lambda+1$ and $B>C+\lambda+1$, increasing
them if needed. Substitute
\[
                    t=b+p^C v,\qquad s=a+p^B u .
\]
Use $a_i=0$ for the active coordinates. Choose integers $a,b$ very
close to $s(P),t(P)$ respectively, so $v(P),u(P)\equiv0\bmod p$
and $g(b,a)\equiv0\bmod p^{C+\lambda+1}$. Taylor expansion shows
\[
        g_0(v,u)=p^{-C-\lambda}g(b+p^C v,a+p^B u)
                   \in\Z[v,u],\qquad
        g_0(v,u)\equiv d_0 v\bmod p,\quad p\nmid d_0 .
\]
For each of the finitely many nonzero regular denominators at $P$,
the substituted polynomial divided by its constant $p$-part has
integral coefficients and is a unit modulo $p$ on this ball,
by taking $C,B$ sufficiently large before making the approximations.
This applies also to the inactive divisor coordinates and all
other functions used as units. We use a product of these normalized
denominators in the open condition, so only their individual inverses
and fixed rational constants occur.

To obtain a monic equation put $D(u)=g_0(1,u)$, a unit modulo $p$,
and introduce $w=D(u)/(v-1)$ on $v-1\ne0$. If $l=\deg_v g_0$,
the equation is
\[
                     \frac{w^l}{D(u)}
                        g_0\bigl(1+D(u)/w,u\bigr)=0 .
\]
Its leading coefficient is one and it is integral by expansion at
$v=1$. Its derivative is a unit at the chosen residues because
$D$, $w$, $v-1$ and $(g_0)_v$ are units. Include the normalized
denominators, $D$ and $w$ in the inverted functions of the chart.
Shrink about $P$ so that the scaled coordinates are integral and
these units persist. All the data are rational with fixed
denominators, despite the possibly irrational $p$-adic centre.
This yields a finite collection by compactness.

On a scaled chart write $u_i$ for the active coordinates. After
shrinking the neighbourhood we have
\[
       F_j\circ\pi=p^\nu U'_j\prod_{i=1}^r u_i^{a_i},
               \qquad \min_j v_p(U'_j)=0
\]
there, with $\nu$ a fixed integer. Indeed, the inactive factors have
locally constant valuations. Among the remaining multipliers at
least one is nonzero at the centre, so the minimum of their
valuations is locally constant. Absorb this minimum and the scaling
powers into $p^\nu$. All expressions for $\pi$ and $U'_j$ are
polynomials in the coordinates and the specified inverses, with
fixed rational denominators. Restricting the active coordinates
to zero gives the corresponding intersections on the original
chart in the changed coordinates. The factor deletion following
\eqref{eq:chart} applies also at this prime because the new monic
equation and its inverted functions have integral coefficients.

\subsection{The target depths}\label{sec:depths}

Use the common notation $s_i$ for the divisor coordinates,
including the active $u_i$ at an exceptional prime, and set $\nu=0$
at good primes. Let $L_0$ bound $|\nu|$ on the finite chart lists.
For a target $(m,\rx)$ take any $p^e\parallel |m|$. Choose
$\rx'\in\Z_p^n$ congruent to $\rx\bmod p^{\ell e+L_0}$ off the
common zero set. This is possible since a nonzero polynomial cannot
vanish on a $p$-adic ball. Lift $\rx'$ to $Y(\Q_p)$. At a good
prime properness extends this lift over $\Z_p$, and a chart containing
its closed point contains the whole arc. At an exceptional prime use
a scaled chart containing the lift in $K_p$. In either case
\begin{equation}\label{eq:depth}
       \ell e\ \le\ \min_j v_p(F_j(\rx'))
              =\nu+\sum_{i=1}^r a_i v_p(s_i).
\end{equation}
The divisor coordinates are integral with finite valuations.
If $\ell e\le\nu$, this is one of finitely many exceptional
prime powers. Use the fixed modulus $p^e$ and all admissible
residue classes of $\rx$ modulo $p^{\ell e}$. These supply the
quotients by Lemma~\ref{lem:filter}.

Otherwise start with depths zero and increase one at a time,
without exceeding the available valuations in \eqref{eq:depth},
until the weighted sum first reaches or exceeds $\ell e-\nu$.
Retain the positive depths, in decreasing order, and relabel the
coordinates accordingly. With $A_j=\sum_{i=1}^j a_i$ we obtain
\[
  b_1\ge\cdots\ge b_k\ge1,\qquad
  \sum_{i=1}^k a_i b_i=\ell e-\nu+c,\qquad 0\le c<A_k .
\]
Indeed the excess is smaller than the weight of the last increment.
Put $b_{k+1}=1$ and write
\[
               b_j-b_{j+1}=\ell d_j+t_j,\qquad
                 d_j\ge0,\quad 0\le t_j<\ell .
\]
Group good primes by the chart, the ordered list of retained
coordinates, $c$ and the tuple $(t_1,\ldots,t_k)$. Each exceptional
prime is treated on its own. There are only finitely many possible
blocks. The $d_j$ may be unbounded and may vary inside a block.

\subsection{Constructing nested moduli}\label{sec:ladder}

We give the polynomial construction for a nonempty block. A star
denotes a required numerical value. At any step a residue on a
chart includes witnesses for its equation and the required inverses.
Theorem~\ref{thm:allprime} applies to every retained component of
every restricted chart. Thus Theorem~\ref{thm:extension} is available
on each of them.

We will also lift across bounded powers of a modulus $H$. Lift the
free coordinates by multiples of $H$. For $f(t,s)=0\bmod H^j$,
$j\ge1$, and $D_0 f_t(t,s)=1\bmod H$, replace $t$ by
$t-D_0 f(t,s)$. Taylor expansion gives a root modulo $H^{j+1}$.
All unit inverses lift by finite geometric sums. At a nonzero
numerical modulus the lifted root is unique in its original
class for the chosen free coordinates, by the same Taylor expansion.
These are polynomial operations for any fixed number of steps.

Begin at modulus one on $s_1=\cdots=s_k=0$. Use
Theorem~\ref{thm:extension} to obtain a level $R$ attaining
$R_*=\prod_p p$ and the residues of the chosen arcs modulo the
respective primes. Set $B_{k+1}=R$. In decreasing order
$j=k,\ldots,1$, work on $s_1=\cdots=s_j=0$. First extend from
$B_{j+1}$ to $H_j=B_{j+1}C_j$, where
\[
                C_{j*}=\prod_p p^{d_j(p)} .
\]
Here $C_j$ is the polynomial quotient supplied by the extension
theorem. Set
\[
      B_j=B_{j+1}C_j^\ell R^{t_j},\qquad
                    H_j\mid B_j\mid H_j^\ell .
\]
The last divisibility follows from $R\mid B_{j+1}$ and $t_j<\ell$.
Use the preceding lifting rule through $H_j^\ell$ and reduce to $B_j$.
This gives
\[
                       B_{j*}=\prod_p p^{b_j(p)}
\]
and can attain the desired residue there. Indeed the first $j$
coordinates vanish to this precision at every target prime.
Choose the other free coordinates to the indicated precision by
Chinese remaindering. Uniqueness of the simple root then suffices,
even if the original arc does not lie on the restricted chart to
any greater precision. Regard this residue on the next larger chart
and continue. In particular the output at $B_1$ satisfies
$s_i\equiv0\bmod B_i$ for $i\le k$.

\subsection{Recovering the required power}

Now work on the full chart. Lift from $B_1$ through $B_1^{A_k}$
as above, agreeing with the full arcs to this precision at the
target. Define
\begin{equation}\label{eq:flag}
 D=\frac{\prod_{j=1}^k B_j^{a_j}}{R^c}
      =R^r L^\ell,\qquad L=\prod_{j=1}^k C_j^{A_j},\qquad
 r=A_k+\sum_{j=1}^k A_jt_j-c>0 .
\end{equation}
The identity follows by expanding the $B_j$ in descending order.
This is a polynomial quotient since $R$ divides each $B_j$.
Also $D\mid B_1^{A_k}$ since every $B_j$ divides $B_1$.
The chart identities therefore give $D\mid F_i(\pi)$ for every
$i$ in the rational polynomial ring, using the polynomial
representatives of the inverses. Here $D_*$ has valuation
$\ell e-\nu$ at each prime in the block. In particular
\[
                   \ell e=\nu+r+\ell v_p(L_*).
\]
In a good block $\ell\mid r$. Take $M=R^{r/\ell}L$ so
$M^\ell=D$. When evaluating $\pi$, replace denominators supported
on $N$ by their inverses modulo $B_1^{A_k}$, available because
$N$ was included among the units. This gives an integral tuple
$\mathbf a$ still satisfying $M^\ell\mid F_i(\mathbf a)$ over $\Q$.
At the numerical input $M_*=\prod_p p^e$ and $\mathbf a$ agrees
with the target modulo $M_*^\ell$. All the quotients are integral
at this input, so we may apply Lemma~\ref{lem:filter} to them.

In a block for one exceptional prime write $r=\ell a+r_0$ with
$0\le r_0<\ell$ and put
\[
                         M=p^{(\nu+r_0)/\ell}R^aL .
\]
The equality $\ell e=\nu+r+\ell v_p(L_*)$ shows that
$(\nu+r_0)/\ell$ is an integer. A negative exponent contributes only
a fixed denominator. In the rational polynomial ring we have
\[
       M^\ell=p^{\nu+r_0}R^{\ell a}L^\ell,\qquad
       D=p^{-\nu-r_0}R^{r_0}M^\ell .
\]
In particular $M^\ell\mid D$, which is all that the polynomial
construction requires. At the prescribed input $R_*=p$, so
$M_*^\ell=p^\nu D_*=p^{\ell e}$ and $M_*=p^e$.
To control the numerical precision let $D_1>0$
clear the fixed denominators of the expression for $\pi$ in chart
coordinates and inverses. Put
\[
                 \mathbf a=\pi+(D/D_1)\boldsymbol\eta
\]
with $\boldsymbol\eta$ free. This preserves divisibility of the
$F_i(\mathbf a)$ by $M^\ell$ over $\Q$. At the desired input all
chart coordinates and inverses agree with the arc modulo
$D_*=p^{\ell e-\nu}$ in $\Z_p$. The perturbation $\rx'$ agrees
with $\rx$ to at least this precision too. Thus $D_1(\rx-\pi)$
at this input is an integer vector divisible by $D_*$. We can
attain $\mathbf a=\rx$ exactly. Now $M,\mathbf a$ and every
$F_i(\mathbf a)/M^\ell$ are integral at the chosen input. Apply
Lemma~\ref{lem:filter} to obtain integer polynomials.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:powers}]
Use any subset of the finitely many blocks with independent
parameters, omitting identically zero moduli. Impose pairwise
coprimality of the block moduli by Theorem~\ref{thm:avoid}.
The polynomial gcd hypotheses hold since the variables in the
different blocks are disjoint. Use Lemma~\ref{lem:powers} and the
Chinese remainder formula to combine the tuples at the powers
$M^\ell$. If $m$ is either sign of the product of the block
moduli, all the polynomials $F_i$ at the combined tuple are
divisible by $m^\ell$ in the integer polynomial ring. Add $m^\ell$
times a free vector to that tuple. This attains the exact target
$\rx$, since the numerical block powers are coprime and each
block has the correct residue. The empty product handles $m=\pm1$.
All prime choices, depths and orderings were used only to find
preimages. The resulting families have unrestricted integer parameters.
\end{proof}

\section{Number fields and the univariate case}\label{sec:constants}

We turn to the prime condition of Definition~\ref{def:prime}.
We begin in dimension zero.
\begin{proposition}[Constants and rational varieties]\label{prop:constants}
For every number field $k$, $\RA(\Spec k)$ holds. Consequently
$\RA$ holds for every variety rational over its field of constants.
\end{proposition}
\begin{proof}
Fix an integral basis of $\OO_k$ beginning with one. An $\F_p$-point
for a good prime gives a prime ideal $I$ of index $p$. Choose an
integral ideal $J$ from a fixed finite list of representatives
of the ideal classes of $\OO_k$ such that $IJ=\alpha\OO_k$.
Thus $\alpha\in J$. Use a free vector in a fixed integral basis
of $J$ for $\alpha$ and form the integer matrix
\[
                    J^{-1}\longrightarrow\OO_k,\qquad
                               v\longmapsto\alpha v .
\]
Take the signed determinant as modulus. Test the last-row minors as
in Lemma~\ref{lem:matrix}. At the numerical input the image is $I$,
so the test passes. Over $\overline\Q$ the matrix is multiplication
by $[k:\Q]$ independent entries in split coordinates, up to fixed
basis changes. A generic single zero projects with full rank.
Thus the polynomial gcd is one and Theorem~\ref{thm:avoid} applies.
The proof of Lemma~\ref{lem:matrix} uses only that the image is an
ideal, true here because $J^{-1}$ is an $\OO_k$-module.
The resulting evaluation gives all basis residues at modulus $p$.
Free affine coordinates and Lemma~\ref{lem:shrink} give the last
assertion. In particular this proves the prime hypothesis in
dimension zero.
\end{proof}

\subsection{A shorter proof of Theorem B in one variable}\label{sec:univariate}

For a univariate $F$ we can reach all the monomial factors in a
single construction. This limits the use of prime generation to
Proposition~\ref{prop:constants}. Merely dividing by one factor at
a time would lose this advantage, since the first quotient can be
a polynomial in many parameters.

\begin{proposition}\label{prop:uni}
For every $F\in\Z[t]$ the conclusion of Theorem~\ref{main:values}
follows from Theorem~\ref{thm:extension} for polynomials in one
variable and Proposition~\ref{prop:constants}, together with the
polynomial operations of Sections~\ref{sec:basic}--\ref{sec:matrix}
and~\ref{mv:sec:avoid}--\ref{sec:tools}.
\end{proposition}
\begin{proof}
Reduce to $\kappa=1$. The zero polynomial gives coordinate
hyperplanes, and a nonzero constant permits only finitely many
tuples on the left, with $t$ free. For nonconstant $F$ and a
zero factor on the left, use the finitely many integral roots
and the corresponding coordinate hyperplanes. It remains to
generate $x_1,\ldots,x_r,t$ with
$D=\prod_i x_i^{e_i}\ne0$ and $D\mid F(t)$, together with the
quotient. Here the nonvanishing is required only of the targets.

Factor $F=c\prod_j f_j^{m_j}$ over $\Z$ with distinct primitive
nonassociate irreducible $f_j$. Exclude the primes of $c$, of the
leading coefficients and discriminants, and of the pairwise
resultants. At every remaining prime $p\mid D$ there is exactly
one factor $f=f_j$ vanishing modulo $p$, and its derivative is a unit.
Group such primes by $j$. Write $m=m_j$, $b_i=v_p(x_i)$,
$B=\sum_i e_i b_i>0$, so $m v_p(f(t))\ge B$. For $b_i>0$
write $b_i=m d_i+t_i$ with $1\le t_i\le m$ and $d_i\ge0$.
For $b_i=0$ put $t_i=d_i=0$. Refine the groups by the tuple
$(t_i)$ and set
\[
           c_1=\left\lceil\frac{\sum_i e_i t_i}{m}\right\rceil,
       \qquad s_p=c_1+\sum_i e_i d_i=\lceil B/m\rceil .
\]

\proofpart{One group of good primes}
With $a$ the leading coefficient and $d=\deg f$, use the monic
equation $a^{d-1}f(T/a)=0$ at $T=at$, inverting $a$ and the
derivative. Its prime condition follows from
Proposition~\ref{prop:constants}. Start at modulus one and use
Theorem~\ref{thm:extension} to generate a level $R$ attaining
$\prod_p p$ and the specified simple root. Lift to $R^{c_1}$.
At the $i$-th step extend the current level $H$ to $HC_i$
with $C_{i*}=\prod_p p^{d_i(p)}$, then lift the root to
$HC_i^{e_i}$. This is a bounded simple-root lift since
$HC_i\mid HC_i^{e_i}\mid(HC_i)^{e_i}$, using the Taylor rule
of Section~\ref{sec:ladder}. All target roots are compatible
since the final numerical level is $\prod_p p^{s_p}$. We obtain
\[
        U=R^{c_1}\prod_i C_i^{e_i},\qquad
        X_i=R^{t_i} C_i^m,\qquad D_0=\prod_i X_i^{e_i}\mid U^m.
\]
Divide $T$ by $a$ modulo $U$ using the inverse, and add $U$
times a free parameter. This yields a polynomial argument $t_0$
with $U\mid f(t_0)$ and can attain the chosen integer $t$ exactly.
Thus $D_0\mid F(t_0)$, and the $X_i$ have the desired values
$\prod_p p^{b_i(p)}$.

\proofpart{One excluded prime}
Fix $p$ on the finite excluded list. Near each root
$\alpha\in\Z_p$ of $F$, let $f=f_j$ be its unique irreducible
factor and $m=m_j$. Take $L>\lambda=v_p(f'(\alpha))$ sufficiently
large and an integer $a\equiv\alpha\bmod p^{L+1}$. In the ball
$t=a+p^L u$, $u\in\Z_p$, put
\[
       g(u)=p^{-L-\lambda}f(a+p^Lu).
\]
Taylor expansion gives $g\in\Z[u]$, $g(u)\equiv d_0u\bmod p$
with $p\nmid d_0$. The other factors have constant valuation on
this ball. Thus $v_p(F(t))=\nu+m v_p(g(u))$ with a fixed
$\nu\ge0$. Outside the finitely many root balls $v_p(F(t))$ is
bounded by compactness. For bounded $B$, fixed $b_i$ and ordinary
residue classes of $t\bmod p^B$ suffice.

Inside such a ball with $B>\nu$, choose $0\le t_i\le b_i$
congruent to $b_i\bmod m$ with $\sum e_i t_i>\nu$, from a fixed
finite list. Start with the least residues and add available
increments of $m$ until the inequality first holds. The excess is
bounded in terms of the fixed data. Set
\[
  d_i=(b_i-t_i)/m,\quad
  c_1=\left\lceil\frac{\sum e_i t_i-\nu}{m}\right\rceil,\qquad
  s_p=c_1+\sum e_i d_i\le v_p(g(u)).
\]
The equation $g(u)=0$ can again be made monic, now by using
$w=g(1)/(u-1)$ and the equation
$w^{\deg g}g(1+g(1)/w)/g(1)=0$. Its leading coefficient is
one by expansion at $1$. The denominator $u-1$ and $w$ are units
at the required residue since $u\equiv0\bmod p$. The derivative
is a unit there as well. Start with the finite choices of roots
modulo $p^{c_1}$ and apply the same extensions and lifts with
$C_{i*}=p^{d_i}$. This gives
\[
 U=p^{c_1}\prod C_i^{e_i},\qquad
 X_i=p^{t_i}C_i^m,\qquad D_0=\prod X_i^{e_i}.
\]
Recover $u$ modulo $U$ using the inverse of $w$ and add arbitrary
multiples of $U$. The polynomial argument $t_0=a+p^Lu$ attains
the target exactly. Over $\Q$ we have $D_0\mid U^m\mid F(t_0)$
as polynomial identities, since fixed powers of $p$ are units in
this coefficient field. The quotient $F(t_0)/D_0$ is integral
at the desired input because $D_{0*}=p^B$. Lemma~\ref{lem:filter}
gives integral coefficients.

Finally combine the independent groups by imposing pairwise
coprimality on their $D_0$ by Theorem~\ref{thm:avoid} and using
Chinese remainders on the arguments $t_0$. Add arbitrary multiples
of the product of these moduli. Multiply the respective $X_i$
over the groups and choose the signs of the $x_i$ freely.
Division by the resulting signed product of powers gives $z$.
The empty choice of groups handles $|D|=1$. This proves the
proposition without any prime assertion in positive dimension.
\end{proof}

\section{Finite algebras and projections of bounded degree}\label{sec:embed}

In positive dimension the field in the norm construction of
Proposition~\ref{prop:constants} varies. We realize it as a factor
of a finite algebra with a single polynomial multiplication table.

\subsection{A general projection}

Let $W\subset\A^N_\Q$ be smooth and closed of pure dimension $r$.
Fix $r$ leading forms $L_j$ of a common degree $D$ with no common
zero on the part at infinity of the projective closure. Powers of
general linear forms suffice. Consider the fibre cut out by
\[
           L_j(X)+\sum_{|\mu|<D}\Xi_{j\mu}X^\mu=0
                                         \qquad(1\le j\le r).
\]
The universal algebra $U_\Xi$ is finite free over $\Q[\Xi]$.
Indeed, the intersection misses infinity, so it is both affine
and projective over the coefficient space, hence finite.
Eliminating the $r$ constant terms exhibits it as a product of
$W$ with affine space, smooth of the same dimension as the base.
Miracle flatness and Quillen--Suslin \cite{QS} give freeness.
As in Lemma~\ref{lem:zero}, take a basis starting with $1$
and choose polynomial representatives.

For coefficients $\xi$ in a $\Q$-algebra $B$, the algebra cut out
on $W_B$ is the base change $U_\xi=U_\Xi\otimes_{\Q[\Xi]}B$
via $\Xi\mapsto\xi$. The basis and multiplication table specialize
by this same substitution.

\begin{lemma}[Splitting off a finite algebra]\label{lem:reembed}
Let $B$ be a finitely generated $\Q$-algebra and $T$ a finite
free $B$-algebra in a specified basis. Suppose $\Spec T$ is
embedded as a closed subscheme of $W_B$ with ideal $I$ such that
the conormal $I/I^2$ is free of rank $r$ over $T$. For any
sufficiently high fixed degree $D$ there is a choice of the
coefficients $\xi$ in $B$ for which $T$ is a direct factor of
$U_\xi$ over $B$. The point on $W$ of this factor is the given
embedding. Both the projection to the factor and the inclusion
as an ideal are given by matrices over $B$.
\end{lemma}
\begin{proof}
Since $T$ and $I/I^2$ are finite over $B$, so is the quotient
by $I^2$. Choose ambient monomials spanning this quotient over
$B$ and elements $g_j\in I$ lifting a $T$-basis of $I/I^2$.
Take $D$ larger than all their degrees. From each $L_j$ subtract
a combination of the chosen monomials congruent to $L_j$ modulo
$I^2$, then add $g_j$. The resulting $G_j$ has leading form $L_j$
and represents $g_j$ modulo $I^2$.

Take $\xi$ to be the lower coefficients of the $G_j$.
The quotient map $\pi:U_\xi\to T$ has kernel
$J=I/(G_1,\ldots,G_r)$ with $J=J^2$, since the $G_j$ generate
$I/I^2$. For a finite column $v$ of generators of $J$, write
$v=Ev$ with entries of $E$ in $J$. By the adjugate identity
$a=\det(1-E)$ annihilates $J$. Since $a\equiv1\bmod J$, we have
$a^2=a$ and $J=(1-a)U_\xi$. Thus $\pi(f)\mapsto af$ is a
well-defined inclusion of $T$ onto $aU_\xi$. Both maps have
matrices over $B$ in the specialized basis of $U_\xi$ and the
given basis of $T$.
\end{proof}

\proofpart{Uniformity}
The matrix entries and $\xi$ are fixed polynomials over $\Q$
in generators of $B$. If a fixed integer clears the denominators
of the specialized generators, another fixed integer clears those
of all the outputs. The equations of $\Spec B$ impose no
conditions on the eventual integer parameters.

\subsection{Two elementary facts about the conormal}\label{sec:conormal}

If $i:D\hookrightarrow W_B$ is a closed immersion of affine
schemes and $j:D\to V_B$ is a map to a smooth affine variety
over the base, the conormal of $(i,j)$ in $W_B\times_B V_B$
is isomorphic to
\begin{equation}\label{eq:graph}
                         C_i\oplus j^*\Omega^1_{V_B/B},
\end{equation}
where $C_i$ is the conormal of $i$. Indeed first cut out
$D\times_B V_B$ and then the graph of $j$. The second conormal
is that of a section of a smooth map, namely $j^*\Omega^1_{V_B/B}$.
The first map on conormals is split injective because formal
smoothness lifts $j$ over the first infinitesimal neighbourhood
of $D$ in $W_B$. Pulling the graph ideal back along this lift
gives a retraction. The conormal sequence proves \eqref{eq:graph}.

If $V_0$ is smooth affine over $\Q$ or over $\Z$ and is embedded
as a closed subscheme in affine space over that base, let $V$
be the total space of its normal bundle. Its relative cotangent
bundle is free. In fact the relative tangent sequence of the
embedding splits on the affine scheme $V_0$, so the direct sum of
the tangent and normal bundles is free. The relative tangent
sequence for the bundle projection splits on $V$, and hence
the tangent bundle of $V$ is the pullback of that direct sum.

\proofpart{An affine model above a projective variety}
For a smooth projective $X\subset\PP^N_\Q$, let $V_0$ parametrize
splittings of the tautological line. Its points are rank-one
idempotents $e$ with image line in $X$. Over any commutative ring,
trace one and vanishing $2\times2$ minors already imply idempotence.
Indeed $e_{ik}e_{kj}=e_{ij}e_{kk}$ for all $i,j,k$, so summing over
$k$ gives $e^2=\Tr(e)e=e$.

Impose the equations of $X$ on every column. Wherever a matrix
entry is invertible we recover a normalized line vector and a
functional taking value one on it. These opens cover by the trace
condition. Thus $V_0$ is affine and is an affine bundle over $X$.
A point of $X$ over an affine scheme lifts to $V_0$ since the
quotient by the line is projective as a module, then to the total
space $V$ of the normal bundle by its zero section.

\section{Uniform embeddings using rings of integers}\label{sec:maximal}

We apply Section~\ref{sec:embed} with a universal ring of
multiplication tables. The degree bound for the
projection will depend only on a fixed target and an upper bound
on the degree of a number field. The order can always be the
maximal order. This avoids any assumption about integral
multiplication maps on a varying, possibly singular model.

\begin{lemma}[A universal choice of extra coordinates]\label{lem:line}
Fix $d>0$. There is a smooth rational affine variety $Y$ over
$\Q$, with a model over $\Z$, having the following property.
For every number field $K$ of degree $d$ and every integral basis
of $\OO_K$ starting with one, there is a closed embedding
\[
          D=\Spec\OO_K\ \lhook\joinrel\longrightarrow\
                             \A^d_\Z\times Y_\Z
\]
whose first coordinates are that basis and whose conormal module
is free. The data can be put into one affine parameter scheme
of finite type over $\Z$ on which the universal conormal is free.
Over $K$, the $Y$ coordinate can be required to lie in a fixed
rational affine chart.
\end{lemma}
\begin{proof}
A basis starting with one exists since
$\Q\cap\OO_K=\Z$, so $\OO_K/\Z$ is torsion free. Let $C$ be the
conormal of the basis embedding $D\subset\A^d_\Z$.
It is projective of rank $d$. Indeed the source and ambient scheme
are regular, and at every closed point the ideal in the regular
local ring is generated by a regular sequence of length $d$.
By the structure theorem for projective modules over a Dedekind
domain, $C$ is a sum of a free module of rank $d-1$ and an
invertible ideal. Such an ideal has two generators. Thus choose
a split surjection $\OO_K^{d+1}\to C$ and let $L$ be its
rank-one kernel. The projection to $L$ is an idempotent matrix
of size $d+1$.

Let $Y_0$ be the affine scheme of $(d+1)\times(d+1)$ matrices $e$
of trace one with vanishing $2\times2$ minors. As in
Section~\ref{sec:conormal}, these equations give $e^2=\Tr(e)e=e$.
Thus $Y_0$ parametrizes lines with a splitting and is a smooth
affine bundle over $\PP^d_\Z$. Write $\mathcal L$ for its
tautological line and $\mathcal N$ for the normal bundle of a
closed embedding of $Y_0$ in affine space over $\Z$.

Take $Y_\Z$ to be the total space of $\mathcal N\oplus\mathcal L^\vee$.
The two split tangent sequences of Section~\ref{sec:conormal} give
its relative cotangent bundle as a trivial bundle plus the
pullback of $\mathcal L$. Lift the chosen idempotent by the zero
section. It pulls $\mathcal L$ back to $L$, so by \eqref{eq:graph}
the conormal of the graph is $C\oplus L$ plus a free summand,
hence free.

For the chart assertion we may arrange that the image line has
nonzero first coordinate at the generic point, by permuting
the generators. On this chart $Y_0$ is affine space, since the
normalized line vector and a retraction have freely choosable
coordinates except for one equation solving for the first entry
of the retraction. Over $\Q$ the added vector bundles are trivial
on this chart by Quillen--Suslin.

\proofpart{Uniform algebraic data}
There is a finite type affine scheme of multiplication tables on
the free rank-$d$ module with first basis element one. Impose the
polynomial identities of a commutative associative unital algebra.
Call its ring $B$ and the universal finite free algebra $T$.
The kernel $J$ of $B[X_1,\ldots,X_d]\to T$ commutes with arbitrary
base change on $B$ by flatness of $T$. Thus $J/J^2$ also commutes
with base change by right exactness. Choose a finite presentation
\[
                 T^a\xrightarrow{H}T^b\longrightarrow
                                  J/J^2\longrightarrow0 .
\]
Allow a rank-one idempotent $e$ on $T^{d+1}$ and an isomorphism
$\operatorname{coker}H\simeq (1-e)T^{d+1}$ as additional data.
These are finite polynomial conditions. Explicitly use matrices
$U:T^b\to T^{d+1}$ and $V:T^{d+1}\to T^b$ with
\[
 \begin{gathered}
    UH=0,\quad eU=0,\quad Ve=0,\quad UV=1-e,\quad
                        VU-1=H Z
 \end{gathered}
\]
for a matrix $Z$ of the appropriate size. Write the entries in
the universal basis. The equations are polynomial identities in the coordinates
of the table. Any choices of the entries as elements of
$\OO_K$ therefore give ordinary integer coordinates in the
selected integral basis. At an integral basis of $\OO_K$ the chosen
splitting supplies these matrices over $\OO_K$, since every
needed lift from a free module can be taken over that ring.
All their coordinates are integers. On this enlarged parameter
scheme the conormal of the basis embedding is identified with
$(1-e)T^{d+1}$. The graph construction consequently gives a free
conormal universally, because adding the image of $e$ restores
$T^{d+1}$. This proves the lemma.
\end{proof}

\begin{theorem}[Uniform embedding of a point of bounded degree]
\label{thm:maximal}
Let $X$ be a fixed smooth projective integral variety over $\Q$,
and let $d$ be fixed. There is a smooth affine variety $W$ over
$X$, locally over a dense open a product with a rational variety,
and a fixed finite projection with parameters on $W$ with the
following property. Given any degree-$d$ number field $K$ and
$P\in X(K)$ there is a fibre $U_b$ with $K$ as a direct factor
whose point projects to $P$. The coefficients $b$, the images
of the fixed basis of $U_b$ in an integral basis of $\OO_K$, and
the images of that integral basis under inclusion of the direct
factor as an ideal have bounded denominators. Consequently if
$\alpha\in K$ has bounded denominators in that integral basis,
the same holds for $\beta=(\alpha,1)$ in $U_b$.
\end{theorem}
\begin{proof}
Use the smooth affine $V$ over $X$ obtained by choosing a
splitting of the projective line of coordinates and then the
normal bundle of this affine model, as in Section~\ref{sec:embed}.
Thus $\Omega^1_{V/\Q}$ is free. Set
\[
                         W=\A^d\times Y\times V .
\]
Lift $P$ to $V$ with bounded denominators in the integral basis.
In fact choose the image line in $K^{N+1}$ for a projective
embedding of $X$. Intersect it with $\OO_K^{N+1}$. The result
is a projective rank-one submodule with torsion-free, hence
projective quotient. Choose a splitting over $\OO_K$ and use the
zero normal vector. The idempotent matrix is integral and every
fixed affine coordinate is a rational polynomial in its entries
with fixed denominators. This simple argument uses the maximal
order and does not require a primitive global vector for the line.

Extend the universal data in Lemma~\ref{lem:line} over $\Q$ by
a $T$-valued point of $V$ written in the basis, using the
defining equations of $V$. More explicitly, write each affine coordinate in the universal
$T$-basis, substitute into the finitely many equations, and use
the multiplication table to equate the coefficients to zero.
The conormal of the resulting graph in $W$ is free, since the extra summand is the pullback of the
free cotangent bundle of $V$. Let $I$ be the ideal of this
universal closed embedding. The construction with the finite
module modulo $I^2$ in Lemma~\ref{lem:reembed} applies verbatim.
Choose the new leading degree as large as desired above its fixed
bound. Prescribe the projection equations modulo $I^2$ to give
a basis of $I/I^2$. The resulting idempotent, both factor maps
and the projection coefficients are polynomial expressions over
$\Q$ in the finitely many universal coordinates. Each of these
coordinates has bounded denominators by the integral matrix
construction and the chosen lift. This proves the theorem.
\end{proof}

At any fixed finite list of primes outside the denominator
exclusions, the splitting of the projective line can have
prescribed reductions among splittings. Indeed differences are
homomorphisms from the projective quotient to the line, and
reduction of these sections is surjective by projectivity and
CRT. The line coordinate in Lemma~\ref{lem:line} can be placed
in the chart with first entry nonzero at one prescribed prime
by permuting the generators. For any fixed such lift all conjugates therefore lie
in the chart at all sufficiently large primes.

\section{Removing a prime power from a determinant}\label{sec:rank}

We describe the polynomial operation used twice below. For a
moving divisor it uses one auxiliary evaluation, and for a
general variety it uses a whole divisor of evaluations over a
single prime. In both cases $X$ is a fixed smooth projective
variety and $W$ is as in Theorem~\ref{thm:maximal}. Include the
coordinates of its $\A^e$ factor among the affine coordinates
of $W$, where $e$ is the field degree. Use a projection with
leading degree at least two so that the linear coefficients are free.

\begin{lemma}[Division using a rank-\texorpdfstring{$h$}{h} algebra]
\label{lem:rankh}
Fix the degree and denominator bounds, lists of constants and
auxiliary polynomial families below. Suppose that for each
required point $\bar P$ on a fixed affine open of $X$ at each
sufficiently large prime $p$ one can make the following numerical
choices.
\begin{enumerate}[label=(\roman*)]
\item A number field $K$ of degree $e$ and a point $P\in X(K)$
with a degree-one prime $I$ above $p$ at which $P$ reduces to
$\bar P$. Use an integral basis beginning with $1$ and the
lift $P_W$ of Theorem~\ref{thm:maximal}.
\item An $\alpha\in K$ of bounded basis denominators with
\[
                         |N_{K/\Q}(\alpha)|=a p q_*^h,
\]
where $a>0$ is on a fixed finite list and $q_*$ is an arbitrarily
large rational prime different from $p$. The element $\alpha$
vanishes at $I$ and at $h$ distinct degree-one primes of $K$
above $q_*$.
\item A family from a fixed finite list producing the modulus
$q_*$ and the simultaneous evaluations of $P_W$ at the latter
$h$ primes. Precisely, with $q$ denoting its polynomial output
modulus, it gives a finite free rank-$h$ algebra $R$ over the
rational parameter ring modulo $q$ and a point $w\in W(R)$.
The table, the unit in a chosen basis and the coordinates of $w$
have polynomial entries with fixed denominators. At the desired
input $q=q_*$ these data reduce modulo $q_*$ to the product
of the $h$ specified evaluations in some basis of $\F_{q_*}^h$.
\end{enumerate}
Then there are polynomial families giving the prescribed residues
$\bar P$ with exact moduli $p$, as in Definition~\ref{def:prime}.
The integers $e,h$ may range over fixed finite lists.
\end{lemma}

\begin{proof}
\proofpart{The numerical fibre}
Apply Theorem~\ref{thm:maximal} to the chosen lift. Denote its
coefficient tuple by $\xi_*$ and, in $U_{\xi_*}=K\times U'$,
put $\beta_*=(\alpha,1)$. All entries have bounded denominators.
After the fixed denominators have been inverted, the two
factor maps identify the first direct factor with the corresponding
localization of $\OO_K$. Indeed both maps have
bounded denominators, preserve multiplication, and their composite
on the $\OO_K$ lattice is the identity. Thus this factor can
be reduced at both $p$ and $q_*$. The norm of $\beta_*$ equals
the norm of $\alpha$. The $e$ entries of $P_W$ in the $\A^e$
factor are the integral basis itself. Their evaluations at the
$h$ primes over $q_*$ span the product of residue fields as a
vector space by CRT.

\proofpart{The auxiliary residue}
In the family of (iii), choose an $h$-rowed minor of the
$h\times e$ array of these entries that is nonzero at the required
input modulo $q_*$. Make its determinant a unit modulo $q$ by
Lemma~\ref{lem:shrink}. That proof applies to any finite list
of identities modulo a polynomial which must attain primes.
Removing a factor of the modulus preserves the algebra and point
identities because the new modulus divides the old one. The
adjugate supplies a right inverse to the coordinate array.
Clear denominators in the tests and retain fixed congruences to
avoid the denominator primes. All minor choices form a finite
list. Since $q_*$ can be arbitrarily large, ignore constant
moduli by increasing the exclusions.

\proofpart{Solving for the projection}
For each projection equation, requiring value zero at $w$
is a linear system modulo $q$ in its lower coefficients. The
leading form is fixed. The coefficients of the $e$ linear
monomials from the affine factor give a right inverse by the
preceding spanning condition. For a system $Hv=c$ with $HL=1$
take
\[
                        v=v_0+L(c-Hv_0)
\]
with $v_0$ free. This gives a solution modulo $q$ and reaches
every solution at $q_*$. Indeed for any required solution use
its own residues in $v_0$. The numerical tuple $\xi_*$ is a
solution since the projection vanishes at $P_W$.

Take polynomial representatives $v$ and add $q z/D$ with
$z$ a free integral vector and $D$ clearing both the coefficients
of $v$ and the denominators of $\xi_*$. This attains the
\emph{exact} tuple $\xi_*$, because at the chosen input
$D(\xi_*-v)$ is integral and divisible by $q_*$. Denote the
resulting polynomial coefficients by $\xi$.

\proofpart{Solving for the element}
The algebra $U_\xi$ now has a surjective evaluation to $R$
modulo $q$. A linear right inverse sends an element of $R$
to a linear combination of the same affine coordinates in
$U_\xi$. These have basis expressions from the fixed
projection. Write $B$ for the matrix of the evaluation and
$L'$ for this right inverse. Give $\beta$ all residues in
the kernel by the formula $v_0-L'Bv_0$ and take all lifts with
another fixed denominator as above. This attains $\beta_*$,
since its required evaluations all vanish.

\proofpart{Dividing the norm}
Write $D'$ for the rank of $U_\xi$ and $T$ for multiplication by
$\beta$. Then $BT=0$ modulo $q$. Lift the $h$ rows of $B$ to
polynomial representatives and complete them to a square matrix
$E$ by appending any $D'-h$ distinct coordinate rows. In $ET$
the first $h$ rows are divisible by $q$. Hence
\[
                       q^h\mid\det(E)\det(T).
\]
As $E$ varies its determinants are the signed maximal minors
of $B$. They generate the unit ideal modulo $q$ by $BL'=1$
and Cauchy--Binet. They also generate it modulo $q^h$ by the
finite geometric sum for lifting a unit. Consequently $q^h$
divides $\det T$ in the rational polynomial ring. No assumption
on the factorization of the polynomial $q$ has been made.
This gives the rational polynomial
\begin{equation}\label{eq:powerdivision}
                         M=\frac{\pm N_{U_\xi}(\beta)}{a q^h}.
\end{equation}
Use both signs. At the numerical preimage one gives $M=p$.

\proofpart{Extracting one point}
Retain the integral values of $M$ by the fixed residue rule.
Clear denominators in the multiplication matrix by a fixed
constant. At the numerical prime $p$ its determinant has valuation
one by (ii). Its image modulo $p$ has codimension one by Smith
normal form, hence equals the kernel of the required evaluation.
Thus the maximal minors of the last rows include a nonzero one
modulo $p$. Make them generate the unit ideal modulo $M$ as
follows. Remove from $M$ every prime polynomial factor common to
$M$ and this list of minors, with its full multiplicity. At any
required input it evaluates to $1$ or $-1$, since $M=p$ and
not every minor vanishes modulo $p$. Use the content and sign
conventions of Lemma~\ref{lem:shrink}. The determinant is still
divisible over $\Q$ by the new modulus. Impose the remaining
polynomial gcd test with witnesses by Theorem~\ref{thm:avoid}.
Families attaining only bounded primes can be dropped by increasing
the fixed threshold.

Apply Lemma~\ref{lem:matrix} over the rational polynomial ring
modulo the resulting modulus. This gives a scalar evaluation of
the coordinates of $W$. At the specified input it is the one at
$I$, by uniqueness. Project to $X$ on the given open. For the
idempotent description take a column with the normalizing entry
nonzero at the input. This is a finite choice. All inverses can
be supplied by Lemma~\ref{lem:shrink}. Rational representatives
with constant denominator can likewise be made integral modulo
the modulus by fixed residue filters. Every polynomial identity
used in reducing at $p$ or $q_*$ has only fixed denominators,
and the two primes may be taken above the resulting finite
thresholds. This proves the assertion.
\end{proof}

\section{Controlling torsion by one reference fibre}\label{sec:local}

When the curve varies, its Jacobian varies as well. We need a
fixed integer $m$ in order to keep the number of polynomial
families finite. The key is that the order $M$ to be handled
will be known \emph{before} we choose the characteristic-zero
curve. We can therefore prescribe one further reduction of that
curve. Its residue characteristic can vary with $M$.

\begin{proposition}[Transfer of a torsion action]\label{prop:localuniform}
Let $\mathcal A\to B$ be an abelian scheme over a nonempty open
of affine space over a number field $k$, and let $b_0\in B(k)$.
There is a fixed integer $m\ge2$ with the following property.
For every $M>0$, put
\[
       b_\ell=v_\ell(m),\qquad
       n=\prod_{\ell\mid mM}\ell^{b_\ell+1}.
\]
Given any nonempty open local conditions on $b$ in $B(k_v)$
at finitely many finite places, we can choose $b\in B(k)$
satisfying those conditions and an element
$\sigma\in\Gal(k(\mathcal A_b[n])/k)$ such that for every
$\ell\mid M$ the fixed subgroup of $\sigma$ on
$\mathcal A_b[\ell^{b_\ell+1}]$ is killed by $\ell^{b_\ell}$.
In fact $\sigma$ can be taken to act by a scalar on the
$n$-torsion and to fix the $m$-torsion pointwise.
\end{proposition}
\begin{proof}
Use the homothety theorem of Bogomolov and Serre in its adelic
form for the single abelian variety $A_0=\mathcal A_{b_0}$.
Serre's statement \cite[\S2.2, Th\'eor\`eme~$2'$]{SerreAdelic}
and Wintenberger's proof \cite[Th\'eor\`eme~3]{Wintenberger}
give a single $c>0$ such that
\[
 \{v^c\,\mathrm{Id}:v\in\widehat{\Z}^{\,\times}\}
  \ \subseteq\
  \rho_{A_0}\bigl(\Gal(\bar k/k)\bigr)
  \ \subseteq\ \operatorname{Aut}\Bigl(\prod_\ell T_\ell A_0\Bigr),
\]
where $\rho_{A_0}$ denotes the action on the product of the Tate
modules. See also \cite[Theorem~2.1]{homotheties}. If $A_0$ has
dimension zero take $c=1$. For $u\in(\Z/n\Z)^\times$, lift its
primary components to $\Z_\ell^\times$ at $\ell\mid n$ and take
$1$ elsewhere. Reducing the action of the resulting \emph{one}
Galois element gives $u^c$ on all of $A_0[n]$ at once. This
simultaneity is needed below. Define
\[
     s_2=3^c,\qquad s_\ell=2^c\ \ (\ell\ne2),\qquad
     b_\ell=v_\ell(s_\ell-1),\qquad
     m=\prod_\ell\ell^{b_\ell}.
\]
Only primes dividing $2(2^c-1)$ can occur, and $b_2\ge1$.
Given $M$, choose $u$ modulo $n$ by CRT to be $3$ on the
$2$-part and $2$ on all odd prime parts. The resulting
automorphism has the indicated scalar $s_\ell$ on each primary
part. Its fixed points there are killed by $\ell^{b_\ell}$,
since $s_\ell-1$ has precisely that valuation.

Spread the family and the section of the base given by $b_0$
over the integers of $k$ away from finitely many primes. Choose
a place $w$ of good reduction for these data, away from $n$ and
all the prescribed places, having the indicated Frobenius on
$A_0[n]$. This is possible by Chebotarev, since a scalar has
a singleton conjugacy class. Impose the one additional condition
$b\equiv b_0\bmod w$ in the spread-out base. All conditions
can be imposed simultaneously by weak approximation in affine
space. The assertion includes the case $B=\Spec k$.

The two abelian varieties have the same good reduction at $w$.
Since $w\nmid n$, their $n$-torsion over the local ring is
finite \'etale. Reduction therefore identifies their geometric
$n$-torsion with the same special-fibre group, compatibly with
Frobenius. A Frobenius element at $w$ in $k(\mathcal A_b[n])/k$
acts by these same scalars. This proves the proposition.
\end{proof}

In this argument there is no uniform homothety assertion for all
the fibres. The proof controls one torsion level on a suitably
chosen fibre. The place $w$ is used only to find a numerical
preimage. It contributes no factor to any polynomial modulus.

\section{Prescribing a class and a point reduction}\label{sec:abelian}

Let $k$ be a number field and let $A/k$ be an abelian variety
of dimension $g>0$. Use arithmetic Frobenius and its convention
for Artin symbols throughout. Suppose $m\ge2$ and $M>0$ are given.
Set $b_\ell=v_\ell(m)$,
\[
             n=\prod_{\ell\mid mM}\ell^{b_\ell+1},
              \qquad L_n=k(A[n]).
\]
Assume we have $\sigma\in\Gal(L_n/k)$ whose action on
$A[\ell^{b_\ell+1}]$ fixes no point of exact order
$\ell^{b_\ell+1}$ for each $\ell\mid M$, as in
Proposition~\ref{prop:localuniform}. For the application $\sigma$ fixes $A[m]$ pointwise.
The argument also allows a nontrivial action on $A[m]$.

For each of $2g$ distinct rational primes $r_i\nmid m$ suppose
there is a chosen place $v_i$ of $k$ of absolute residue degree one,
with good
reduction for $A$ and rational $m$-torsion on the special fibre.
Here degree one for a prime refers to its residue degree over
the rational prime unless local degree is specified. A place
$w$ of local degree one over $v$ means $K_w=k_v$, including
ramification index one.

Choose a basis $B_1,\ldots,B_{2g}$ of $A[m]$ and a prime of
$k(A[m])$ over each place to identify the torsion. Choose
$P_i^+,P_i^-$ in the reduction of $A$ over $\F_{r_i}$ having
Kummer images $B_i,0$ respectively, with $P_i^-=0$. Indeed,
the Kummer map
\[
       A(\F_{r_i})/mA(\F_{r_i})\longrightarrow A[m],
       \quad P_0\longmapsto\operatorname{Frob}_{r_i}(Q_0)-Q_0,
                           \quad [m]Q_0=P_0
\]
is well defined and injective since the $m$-torsion is rational.
Both groups have order $m^{2g}$, so it is an isomorphism.
Also choose one degree-one prime $\mathfrak t$ of $k$ for each
narrow ideal class, with distinct rational primes outside the
fixed exclusions, using the ray class theorem and Chebotarev.

\begin{lemma}[Class and multiplication conditions]\label{lem:abelprime}
Suppose $K/k$ is a number field extension linearly disjoint from
$L_n$ over $k$. Suppose the following hold.
\begin{enumerate}[label=(\roman*)]
\item At every finite place $v$ of $k$ where $L_n/k$ ramifies
there is a place of $K$ over $v$ of local degree one.
\item For every chosen $\mathfrak t$ there is a degree-one prime
$\mathfrak T$ of $K$ above it. There are two distinct primes
$\mathfrak r_i^+,\mathfrak r_i^-$ over each $v_i$ with
$K_{\mathfrak r_i^+}=K_{\mathfrak r_i^-}=k_{v_i}$ as local
extensions of $k_{v_i}$. A point $P\in A(K)$ reduces to $P_i^+,P_i^-$ respectively
there.
\end{enumerate}
For every prime $I$ of $K$ of absolute degree one, away from
the fixed list, one can choose a $\mathfrak T$ from this list,
integers $0\le e_i<m$ and a prime $\mathfrak q$ of absolute
degree one such that
\begin{equation}\label{eq:abelideal}
 I\mathfrak T\mathfrak q
     \prod_{i=1}^{2g}(\mathfrak r_i^+/\mathfrak r_i^-)^{e_i}
           =\alpha\OO_K,\qquad
                \gcd\bigl(\ord(P\bmod\mathfrak q),M\bigr)=1 .
\end{equation}
The rational prime $q$ below $\mathfrak q$ can avoid any
prescribed finite set.
\end{lemma}

\begin{proof}
Let $H/K$ be the ordinary Hilbert class field.
By disjointness, $H\cap K L_n=K L'$ for a subfield $L'$ of $L_n$
abelian over $k$. Condition (i) shows that $L'/k$ is unramified
at all finite places. Indeed its base change to $K$ is
unramified there, and at every place possibly ramifying before base
change we have a completion of local degree one. Thus $L'$ is
contained in the narrow Hilbert class field of $k$, whether or
not real places of $k$ remain real.

The Artin image of a degree-one prime of $K$ on $K L'$ agrees
with the Artin image of its underlying prime of $k$ on $L'$.
Choose $\mathfrak T$ so that the image of $(I\mathfrak T)^{-1}$
on $K L'$ is the restriction of $\sigma$. This is precisely why the fixed list
uses narrow classes. There is now an automorphism
$\sigma_0$ of the compositum
\[
                       H L_n([m]^{-1}P)
\]
over $K$ acting by $\sigma$ on $L_n$ and by the class of
$(I\mathfrak T)^{-1}$ on $H$. The two assignments agree on the
intersection, and the compositum is Galois over $K$.
For a fixed $Q$ with $[m]Q=P$ write
$\sigma_0(Q)-Q=\sum_i e_i B_i$.

We explain how to correct each coefficient without changing the
action on $L_n$. At the two specified primes above the same
$v_i$, take local Frobenius lifts $h_i^+,h_i^-$ restricting to
the same element on $L_n$. Indeed fix a prime of $L_n$ over the
specified prime of $k(A[m])$ and fix a lift of the local arithmetic
Frobenius at the underlying place of $k$. The two completions
of $K$ are both $k_{v_i}$ by condition (ii). In a fixed
algebraic closure of $k_{v_i}$ take the two embeddings of
$K$ with these completions, and the same embedding of $L_n$
in both cases. Each pair gives an embedding of $K L_n$ since
$K\otimes_k L_n$ is a field by disjointness. Extend each
embedding to the larger Galois field and restrict the same
local Frobenius lift there. It fixes the copy of $K$ in both
cases. This
also works if $r_i\mid n$, as no unramifiedness of $L_n$ there
is required. The $m$-division fibre and the $m$-torsion are
unramified at these good places by $r_i\nmid m$. The actions
on $Q$ are translations by $B_i$ and zero respectively, and the
actions on $H$ are their ordinary Artin images.
Thus
\[
                  \tau=\prod_i(h_i^-(h_i^+)^{-1})^{e_i}\sigma_0
\]
fixes $Q$, acts by $\sigma$ on $L_n$, and gives exactly the
class required of $\mathfrak q$ in \eqref{eq:abelideal}.
Indeed each quotient of the paired actions is a translation
on the division fibre and is trivial on all $n$-torsion. Multiplying
on the left therefore subtracts the displacement of $\sigma_0$
even if $\sigma$ does not fix $A[m]$ pointwise.
Chebotarev supplies $\mathfrak q$ of absolute degree one, avoiding
the primes of $n$, bad primes and all other exclusions.
Choose a prime upstairs realizing this element of the conjugacy class.

The reduction of $P$ belongs to $m A(\F_q)$ since $Q$ reduces to an
$\F_q$-point. For each $\ell\mid M$ the prescribed action on
$A[\ell^{b_\ell+1}]$ fixes no point of exact order
$\ell^{b_\ell+1}$. Hence the $\ell$-primary subgroup of $A(\F_q)$
has exponent dividing $\ell^{b_\ell}$. Its contribution to
$mA(\F_q)$ is zero.

For later use, \eqref{eq:abelideal} has two uniform consequences.
Multiplication by the fixed integer $\prod_i r_i^m$ clears all
denominators of $\alpha$ in an integral basis, since it removes
every negative ideal exponent. The absolute value of its norm
is $p q a$ where $p$ is below $I$ and $a$ is below the chosen
$\mathfrak T$. This follows because the paired primes have equal
norms. The number $a$ belongs to a fixed finite list.
\end{proof}

\section{Generating divisors on a varying curve}\label{sec:symmetric}

All varieties over a number field $k$ are regarded as varieties
over $\Q$ by composition with $\Spec k\to\Spec\Q$. This retains a
choice of residue of the field of constants. In particular an
$\F_p$-point of a model at a sufficiently large prime specifies
a degree-one place of $k$ above $p$.

\begin{theorem}[Relative symmetric powers]\label{thm:symmetric}
Let $B$ be a nonempty open of an affine space over $k$. Let
$\mathcal C\to B$ be a smooth projective family of geometrically
integral curves of genus $g$. Suppose a relative line bundle
$\mathcal L$ has degree $h\ge2g+1$ on the fibres. Then
\[
                  \RA\bigl(\operatorname{Sym}^h_B
                                 \mathcal C\bigr)
\]
holds. The assertion concerns the total space. Both the base
residue and the effective divisor at the prescribed prime are
generated with that prime as modulus.
\end{theorem}

We may always shrink $B$ before applying the theorem. The smooth
relative symmetric power represents effective relative divisors
of degree $h$ on the curves. Over a field a point can consist
of closed points of higher degree and can have multiplicities.
For a line bundle of degree $h$, the space of global sections has
dimension $h+1-g$, and first cohomology vanishes. These assertions
follow from Riemann--Roch and duality. They hold in families with
formation of the space of sections commuting with base change.
We use the standard Picard and symmetric power theory of smooth
curves \cite{Curves,Picard}. For relative effective divisors and
smoothness see \cite[Tag 0B9C, Lemmas 44.3.1 and 44.3.5]{Curves}.
For the relative Picard scheme one can work locally in the \'etale
topology with a section of the smooth curve, as in
\cite[Theorem~2.2 and Proposition~4.1]{Picard}. Over a finite field
every rational point of the Picard scheme comes from a line bundle,
by vanishing of the Brauer group of a finite field. Over a number
field we will only use classes of actual line bundles.

\begin{lemma}[A point with prescribed local approximations]
\label{lem:hilbertpoint}
Let $Y$ be a smooth projective geometrically integral variety over
a number field $k$, of positive dimension $r$, with a fixed
projective embedding. Let $L/k$ be finite Galois. At each of
finitely many finite places $v$ give one or two distinct points of
$Y(k_v)$ and disjoint neighbourhoods of them. There is a closed
point $D$ on $Y$ with residue field $K$ linearly disjoint from $L$
over $k$, having a place of local degree one giving a point in
each prescribed neighbourhood. The degree of $K$ over $k$ can
be taken to be $4^r\deg Y$.
\end{lemma}
\begin{proof}
Intersect with $r$ hypersurfaces of degree four, varying all
coefficients. At one or two points their values and first
derivatives can be prescribed independently in a common affine
chart. Indeed multiply affine-linear polynomials by the square
of an affine form vanishing at the other point, and homogenize.
Thus the local intersections can be made transverse at the given
points. The local implicit function theorem makes the corresponding
conditions open on coefficients, with distinct simple points in
the indicated neighbourhoods. The universal incidence of a point
and the equations through it is a vector bundle over $Y$ and is
geometrically integral. Over the coefficient space the generic
fibre is finite \'etale of the indicated degree, by a general
transverse intersection. Hilbert irreducibility with weak
approximation gives the asserted field and disjointness
\cite{Hilbert}. More precisely, base change the incidence to
$L$ and then compose its map to the coefficient space over $L$
with the finite projection to the original coefficient space
over $k$. The source of this composite is integral by geometric
integrality of the incidence. Apply Hilbert irreducibility to
this composite, on the open where it is finite \'etale.
The coefficients obtained lie in $k$. If $T$ is the finite
algebra of the original intersection there, $T\otimes_k L$ is
a field. Thus $T=K$ is a field linearly disjoint from $L$.
Each selected
$k_v$-point of the resulting reduced finite scheme is a separate
degree-one local factor.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:symmetric}]
Write $Y=\operatorname{Sym}^h_B\mathcal C$ and
$\mathcal J=\operatorname{Pic}^0_{\mathcal C/B}$. For $g=0$
the complete linear system of $\mathcal L$ is the whole symmetric
power on each fibre. Equivalently the resulting projective bundle
maps birationally to $Y$, as one sees over a geometric generic
fibre. This gives $\RA$ by Proposition~\ref{prop:constants}.
Assume $g>0$. Choose a smooth projective compactification $X$ of
$Y$ over $k$, using resolution preserving the smooth open.
Fix the smooth affine construction above $X$ in
Theorem~\ref{thm:maximal}. The required degree is bounded in
advance. Indeed after shrinking $B$ the fibres $Y_b$ have
projective embeddings of constant degree, by relative projectivity
and flatness. We use Lemma~\ref{lem:hilbertpoint} with these
embeddings, so $[K:\Q]$ is fixed.

\proofpart{Fixed local data}
Choose $b_0\in B(k)$ and apply Proposition~\ref{prop:localuniform}
to the Jacobian family to fix $m$. As in Section~\ref{sec:abelian},
choose $2g$ distinct rational primes $r_i$ split completely in
the normal closure of $k(\mathcal J_{b_0}[m])$, outside
the fixed exclusions and prime to $m$, with good reduction
of these data and the reference curve.
At the chosen places above these primes
the reductions of $m$-torsion are rational. Choose the narrow class
representatives $\mathfrak t$ of Section~\ref{sec:abelian}
away from the other primes. All these choices are independent of the target.

\proofpart{The fibre and a divisor over $K$}
Take a sufficiently large target prime $p$, a specified degree-one
place $\mathfrak p$ of $k$ over $p$, and a point $(\bar b,\bar D)$
of the chosen good open of $Y$ there. We use models spread out
over the integers of $k$ away from finitely many primes, including
the curve, its smooth relative symmetric power, the line bundle,
the Jacobian and the divisor-class map. In particular reduction
commutes with the formation of the class used below. Before choosing $b$, compute
\[
       M=\ord\bigl([\OO(\bar D)\otimes
          \mathcal L_{\bar b}^{-1}]\in\mathcal J_{\bar b}(\F_p)\bigr).
\]
Apply Proposition~\ref{prop:localuniform} with this $M$. Impose
the local conditions that $b$ reduce to $\bar b$ at
$\mathfrak p$ and agree with $b_0$ in reduction at the selected
places over $r_i$. Thus at the latter places we have the same
good reductions and rational $m$-torsion. The proposition gives
$b\in B(k)$ and the required action $\sigma$ at the level
$n=\prod_{\ell\mid mM}\ell^{v_\ell(m)+1}$. Put
\[
                C=\mathcal C_b,\qquad L=\mathcal L_b,\qquad
                J=\mathcal J_b.
\]
Now $k(J[n])$ is a definite finite extension of $k$.

Apply Lemma~\ref{lem:hilbertpoint} to $Y_b$ with this extension.
Use the following neighbourhoods.
\begin{itemize}[leftmargin=1.6em]
\item At $\mathfrak p$ use any lift of $\bar D$. It exists by
smoothness and Hensel's lemma.
\item At each chosen place over $r_i$, use two divisors for which
the reductions of the degree-zero classes after subtracting
$L$ have Kummer images $B_i$ and zero, as in
Section~\ref{sec:abelian}. Make the identifications with a basis
of the actual $J[m]$ by choosing primes of $k(J[m])$ at those
places. The full $m$-torsion is rational over the residue field,
so the Kummer maps are onto. Each resulting class after adding
$L$ has an effective divisor over the finite field by the
line-bundle and degree assertions above. Lift these divisors
by smoothness.
\item At the $\mathfrak t$ and at every remaining finite place
where $k(J[n])/k$ ramifies, require a local point. Such a point
always exists since the positive-dimensional linear system $|L|$
is defined over $k$ and has a $k$-point. At a place already
treated the preceding conditions supply the required factor.
\end{itemize}
Use sufficiently small neighbourhoods to keep every prescribed
reduction. The two places obtained at each $r_i$ have local degree one
because the two distinct points are defined over the completion
of $k$ itself. The last set can depend on $b,M$ and can be large.
It affects neither the degree of $K$ nor the polynomial maps.

We obtain $D\in\operatorname{Sym}^h C(K)$ with these properties.
Use the maximal order $\OO_K$, and write $I$ for the prime above
$\mathfrak p$ chosen by the approximation. For
$P=[\OO(D)\otimes L^{-1}]\in J(K)$, Lemma~\ref{lem:abelprime}
applies. It gives $\alpha$ of norm in
absolute value $a p q$, where $a$ is on a fixed list, and
$\mathfrak q$ above $q$ with $\ord(P\bmod\mathfrak q)$ prime to
$M$. The denominator bound for $\alpha$ is the fixed product
of the powers of the $r_i$ used in Section~\ref{sec:abelian}.
We choose $q$ outside any further finite list, including the bad
places of $C,L,b$, and with $b$ in the required base chart there.

\proofpart{Moving an actual line bundle}
Choose $u>0$ congruent to one modulo $M$ and zero modulo
$\ord(P\bmod\mathfrak q)$. On $C_K$ use the actual line bundle
\begin{equation}\label{eq:movedline}
                       L'=L\otimes(\OO(D)\otimes L^{-1})^u .
\end{equation}
At $I$ it reduces to the class of $\bar D$, and at $\mathfrak q$
to the class of $L$. At these two good places the divisor and
bundle extend over the respective discrete valuation rings, using
the proper relative symmetric power and its universal divisor.
The reductions of the classes are realized by isomorphisms of
line bundles over the finite fields. Choose a section of $L'$ over
$K$ whose zero divisor $D'$ reduces to $\bar D$ at $I$ and to a
chosen member of $|L|$ at $\mathfrak q$. To see this, choose
sections with the two specified zero divisors in the special
fibres. Their lifts exist since $H^1$ vanishes and sections commute
with base change. Approximate simultaneously in the vector space
$H^0(C_K,L')$. The sections remain nonzero on both special fibres
and have the prescribed zero divisors there. This is the reason for
working above the bound $2g-2$. There is no descent assumption on
an arbitrary rational point of a Picard scheme over $K$.

\proofpart{The two evaluations}
Apply Theorem~\ref{thm:maximal} to $(b,D')\in X(K)$ and use
$\beta=(\alpha,1)$ in the larger fibre. The evaluation at $I$
has the target reduction. The evaluation at $\mathfrak q$ projects
to a point of the bundle of complete linear systems $|L|$ over
the base $B$. This bundle is rational over $k$ on a dense open,
since the vector bundle of sections trivializes there. We may
shrink $B$ in advance and choose the member of $|L|$ modulo $q$
in a fixed affine chart.

For clarity, the additional coordinates needed at $q$ in
Theorem~\ref{thm:maximal} are also freely generated on this chart.
The basis coordinates are arbitrary scalars modulo $q$.
For the auxiliary idempotent line choose the chart of
Lemma~\ref{lem:line} at $\mathfrak q$. The two extra bundle
coordinates were taken zero. For the projective embedding of $X$,
normalize the line vector by any nonzero entry and take an
arbitrary linear functional with value one on this vector, solving
for the corresponding coefficient. Its idempotent matrix gives
the whole set of splittings. Again take the zero normal vector.
All coordinate formulas here are regular on finitely many rational
charts. More explicitly, choose a basis of the sections on
the shrunken base. A member of the selected chart of the linear
system has one section coefficient one and $h-g$ free entries.
Use Proposition~\ref{prop:constants} for the prime and the
residue of $k$, and give all the base coordinates, section
coefficients and extra affine coordinates independent parameters.
Apply Corollary~\ref{cor:maps} to the map from this parameter
space to $W$, using the finitely many charts just described.
Only the indicated denominators have to be nonzero. In particular
we need no assertion about a generic open of $X$ meeting the
linear system. The numerical point at $q$ is attained, and
all charts and projections are independent of $b,K,u$.

Use Lemma~\ref{lem:rankh} with one auxiliary prime and
one evaluation there. The rank-one algebra in that lemma is the
scalar ring modulo the prime parameter. We obtain the required
residue on the affine open of $Y$ and the exact target modulus.
This proves $\RA(Y)$.
\end{proof}

\section{Correcting a class with one split prime}\label{sec:subsets}

Let $K/k$ have degree $d\ge5$, with Galois closure $D$ whose group
over $k$ acts on the $d$ embeddings as the full symmetric group
$S_d$. Fix $1\le h<d$. At a prime of $k$ split completely in $D$
we may take the product of any $h$ distinct primes of $K$ above
it. We show that after a correction from a fixed ray class
group of $k$, one such product suffices for any ideal class of
$K$, regardless of the size of its class group.

\begin{lemma}[An extension of characters]\label{lem:character}
Let $G$ surject onto $S_d$ with kernel $A$, and let $U_i$ be the
inverse image of the stabilizer of $i$. Suppose homomorphisms
$\psi_i:U_i\to C$ to an abelian group are carried to each other
by conjugation in $G$. If the restrictions to $A$ are all equal,
then there is a homomorphism $\psi:G\to C$ extending every
$\psi_i$.
\end{lemma}
\begin{proof}
Write $C$ additively and call the common restriction $\lambda$.
It is invariant under $G$. First the maps agree on $U_i\cap U_j$.
Their difference factors through $S_{d-2}$, so it suffices to test
a lift $b$ of a transposition on two other letters. Let $a$ lift
$(ij)$. The commutator $aba^{-1}b^{-1}$ belongs to $A$. A fifth
letter is fixed by both permutations, so the homomorphism for
that letter kills the commutator. Its $\lambda$ value is zero.
On applying $\psi_i$ we get $\psi_j(b)-\psi_i(b)=0$, as required.

Form the central extension
\[
          \widetilde G=(C\times G)/
                 \{(-\lambda(a),a):a\in A\}
                      \longrightarrow S_d .
\]
The kernel is the embedded copy of $C$. Each stabilizer has a
splitting sending the image of $u\in U_i$ to the class of
$(-\psi_i(u),u)$. The splittings agree on pairwise intersections.
Lift each adjacent transposition by any stabilizer fixing a
letter outside its support. The lift is independent of the choice.
Each defining Coxeter relation of $S_d$ uses at most four distinct
letters, so can be checked in one stabilizer. This gives a splitting
of $S_d$ itself. It agrees on every stabilizer with the specified
one. Indeed the lifts of all transpositions defined using a fixed
letter outside the support are equivariant for conjugation by $G$
by the hypothesis on $\psi_i$. Every transposition is a conjugate
of an adjacent one, and two lifts of the conjugating permutation
differ by a central element. Thus the global splitting agrees on
all such transpositions, which generate each stabilizer. Projection
to the central factor of $\widetilde G\simeq C\times S_d$ on the
image of $G$ gives the asserted homomorphism.
\end{proof}

\begin{theorem}[A correction with one split prime]\label{thm:orbits}
Fix $k,d,h$ as above and a finite set $S$ of finite places of $k$.
Suppose that at each finite place outside $S$ at least one place
of $K$ is unramified over it, with arbitrary residue degree.
There is a fixed narrow ray modulus $\mathfrak m$ on $k$ depending
only on $k,d,S$ with the following property. Choose one degree-one
prime $\mathfrak t$ in each ray class of $\mathfrak m$. Suppose each
has a specified degree-one prime $\mathfrak T$ of $K$ above it.
For every prime $I$ of $K$ of absolute degree one, outside the
fixed primes, a principal ideal can be obtained in the form
\begin{equation}\label{eq:subsetnorm}
                  I\mathfrak T\prod_{i\in E}\mathfrak q_i
                             =\alpha\OO_K,\qquad |E|=h .
\end{equation}
Here the $\mathfrak q_i$ are distinct primes above a single
degree-one prime of $k$ split completely in $D$. Its rational
prime $q$ can be chosen outside any further finite set.
\end{theorem}
\begin{proof}
Let $H$ be the Hilbert class field of $K$ and $N$ the compositum
of $D$ and all conjugates of $H$ over $k$. Put
\[
     G=\Gal(N/k),\qquad A=\Gal(N/D),\qquad
     U_1=\Gal(N/K),\qquad C=\operatorname{Cl}(\OO_K).
\]
Index the embeddings so the identity is first. For $U_1$ use
restriction to $H$ and the Artin identification to obtain
$\phi_1:U_1\to C$. Define $\phi_i$ on the other stabilizers
by conjugating back to $U_1$. The maps are well defined since
$\phi_1$ has abelian image. In detail, take $g_i\in G$ carrying
$1$ to $i$ and set $\phi_i(u)=\phi_1(g_i^{-1}u g_i)$ on $U_i$.
Then for every $g\in G$,
$\phi_{gi}(g u g^{-1})=\phi_i(u)$, since $g_{gi}^{-1}g g_i\in U_1$.

For an $h$-subset $E$ put
\[
             \Phi_E(a)=\sum_{i\in E}\phi_i(a)\quad(a\in A).
\]
This is a homomorphism. All these homomorphisms have the
\emph{same image} $C_0\subset C$. Indeed
$\Phi_{gE}(gag^{-1})=\Phi_E(a)$, conjugation preserves $A$,
and $S_d$ is transitive on $h$-subsets. Thus for any one fixed
$E$, every member of $C_0$ is a single value $\Phi_E(a)$.

Every such value is realized by one split prime of $k$. Choose
by Chebotarev a degree-one prime of $k$ and a prime $\mathfrak Q$
of $N$ above it with Frobenius $a$, avoiding all exclusions.
The prime of $k$ splits completely in $D$ because $a\in A$.
The contractions $\mathfrak q_i=(g_i^{-1}\mathfrak Q)\cap\OO_K$
give the $d$ distinct primes of $K$ above it. Indeed its
decomposition group in $N$ acts trivially on the $d$ sheets.
The Frobenius at $g_i^{-1}\mathfrak Q$ over $\mathfrak q_i$
is $g_i^{-1}a g_i$, since the relative residue degree of
$\mathfrak q_i$ over $k$ is one. Hence $[\mathfrak q_i]=\phi_i(a)$.

In $C'=C/C_0$ the maps induced by the $\phi_i$ agree on $A$.
Given two indices, subtract the sums for two subsets with $h-1$
common other indices. Lemma~\ref{lem:character} therefore gives
a surjection $G\to C'$ extending the quotient map on $U_1$.
It cuts out an abelian extension $L/k$ with $K L\subset H$.
In particular $K L/K$ is unramified at finite places.
At a place outside $S$, use the unramified local factor of $K$.
The corresponding local compositum is an unramified extension of
an unramified extension, so $L/k$ is unramified there as well.

At a place $v\in S$ the ramification index of $L/k$ divides the
ramification index of a completion of $K/k$ there. Indeed in the
tower through $K$ the top extension is unramified, and in the
tower through $L$ the ramification index is a multiple of the
one for $L$. Thus the inertia exponent divides $d!$.
By local reciprocity the group of $d!$-th powers of local units
acts trivially. This group contains a fixed neighbourhood
$1+\mathfrak p_v^{a_v}$ by the local logarithm on sufficiently
deep units. Take $\mathfrak m$ with these finite exponents and
all real places. It is independent of $K$. The abelian extension
$L$ lies in its ray class field.

The image in $C'$ of a degree-one $\mathfrak T$ agrees with the
Artin image of $\mathfrak t$ on $L$ by residue degree one. Choose
one of the fixed $\mathfrak T$ whose image cancels that of $I$.
Now $-[I\mathfrak T]\in C_0$. Write this single class as
$\Phi_E(a)$ and choose one prime as above. The resulting product
has class zero, proving \eqref{eq:subsetnorm}.
\end{proof}

The use of a single subset size is helpful. In the geometric
application both $h$ and $d$ can be multiples of the degree of a
fixed line bundle. No relative primality of these two integers
or rational point on the curve is required.

\section{A section through the target point}\label{sec:geometry}

Let $X/k$ be smooth, projective and geometrically integral of
dimension $s\ge1$. Fix an embedding into $\PP^N$. We will cut out
a curve and a zero-dimensional section on it. All choices of degrees
and coefficient spaces precede the target prime.

\proofpart{The family of curves}
Use $s-1$ hypersurfaces of fixed degrees at least five to obtain a
smooth geometrically integral curve $C_b$ on a nonempty open $B$
of the affine coefficient space by Bertini. When $s=1$ take $C=X$
and $B=\Spec k$. Shrink $B$ so that the curves form a smooth
projective family with constant degree $\delta$ and genus $g$.
Fix $t$ with $h=t\delta\ge2g+1$. Then $\OO_{C_b}(t)$ gives the
line bundle in Theorem~\ref{thm:symmetric}. Fix a final hypersurface
degree $u$ with $u>2h+4$ and $d=u\delta\ge5$.
Write $\mathcal T$ for the affine coefficient space of \emph{all}
$s$ equations. On a nonempty open of $\mathcal T$, their common
zero set on $X$ consists of $d$ distinct geometric points.
All the following choices refer to the original coefficient space,
including coefficients of equations whose specializations might
not cut out a smooth curve in positive characteristic.

\begin{lemma}[Monodromy and subsets]\label{lem:mono}
The generic permutation group of the $d$ points over $k(\mathcal T)$
is $S_d$, even geometrically. Given any dense open of
$\operatorname{Sym}^h_B\mathcal C$, there is a nonempty open of
$\mathcal T$ over which every $h$-subset of the section belongs
to that open, with its specified curve parameter. One may also
require each individual point to lie in any chosen nonempty open
of $X$.
\end{lemma}
\begin{proof}
Over an algebraic closure the incidence of two distinct ordered
points with all the equations vanishing there is a vector bundle
over $X^2$ off the diagonal. The two value conditions are
independent for each equation. The incidence is irreducible, hence
the permutation action on ordered pairs is transitive.

There is a transposition. Fix a smooth curve in the family and
a point of it. Choose the last hypersurface to vanish at that
point to order exactly two on the curve, and transversely
elsewhere. The conditions on the order-two jet are independent,
and off that point a repeated zero imposes two conditions with
only one parameter for the extra point. Thus such hypersurfaces
exist. The pencil varying the value at the double point has
ramification index two there and all other points unramified.
For instance over $\mathbb C$ the local equation in a curve
parameter $z$ and pencil parameter $a$ has a nonzero $z^2$
coefficient and nonzero $a$ derivative. Its projection is locally
$a=w^2$ after an analytic change of coordinate. A small loop
interchanges just the two branches. This is an element of the
geometric monodromy of the open of reduced sections, by the
finite \'etale comparison theorem \cite{monodromy}. A doubly
transitive group containing a transposition is $S_d$.

The incidence of $h$-subsets over the reduced open is therefore
a connected finite \'etale cover and is integral. It maps
dominantly to the relative symmetric power. Indeed over a smooth
curve, for any $h$ distinct geometric points the last hypersurface
can be chosen to contain them with simple zeros and no repeated
zeros elsewhere. One can interpolate first jets at $h+1$ distinct points in
a common affine chart. For each point multiply the squares of
$h$ linear forms, each vanishing at one of the other points but
nonzero at the chosen one. This product times an affine-linear
form prescribes the desired jet there, vanishing to order at
least two at all the other points. Homogenize to degree $u$.
Excluding
the repeated zeros at a varying further point still leaves a
nonempty open. Thus the preimage of the given dense open is
dense, and the image of its complement under the finite cover
is proper closed. The same reasoning with individual points works
because the full incidence of a point and the $s$ equations is
a vector bundle over $X$. This proves the claim.
\end{proof}

\begin{lemma}[A closed exceptional set of codimension two]
\label{lem:bad}
There is a closed subset $\mathcal Z\subset\mathcal T$ of
codimension at least two such that outside a fixed finite set of
places, a tuple of coefficients whose reduction is off
$\mathcal Z$ has at least one transverse geometric zero on the
reduction of $X$.
\end{lemma}
\begin{proof}
Work first over an algebraic closure of $k$. Call a common zero
singular if the $s$ differentials on $X$ have rank less than $s$.
The incidence of two distinct singular zeros has dimension at
most $\dim\mathcal T-2$. At two fixed points the values and first
derivatives can be assigned independently. Each zero gives $s$
value conditions and one determinant condition, and allowing the
points to vary adds $2s$ dimensions.

At a single point rank at most $s-2$ imposes at least four
conditions in addition to the $s$ values, when such a rank is
possible. In rank $s-1$, let $l$ span the common tangent kernel
and let $\eta$ be a nonzero linear relation on the differentials.
The quadratic coefficient on $l$ of the combination given by
$\eta$ is well defined up to nonzero scale, since the differential
of that combination vanishes. Its vanishing is one more independent
condition by interpolation of second jets. Thus the incidence of
these last two types of zero has dimension at most
$\dim\mathcal T-2$ after variation of the point. Only ordinary
Taylor coefficients in a smooth local coordinate system are used
here. The polynomial degrees allow arbitrary second jets by
restricting ambient ones.

Take $\mathcal Z$ to be the union of the closures of these
incidence images. The common zero scheme cannot be empty, by the
projective dimension theorem or by applying the height theorem
on the affine cone. If it is positive-dimensional with no
transverse point, it contains two singular points. If it is
zero-dimensional its length is the intersection number $d$,
by proper intersection on the smooth projective variety. A sole
singular point of rank $s-1$ with the indicated nonzero quadratic
coefficient has local length two. Indeed eliminate $s-1$ regular
parameters in the completed local ring and use the remaining
equation of order two. Since $d>2$, a section without transverse
zero must lie in $\mathcal Z$.

The property spreads to all but finitely many places. More
explicitly, spread the good model of $X$, the coefficient space
and $\mathcal Z$ over a localization of $\OO_k$. The image of the
incidence of transverse zeros is constructible, and the complement
of that image outside $\mathcal Z$ has empty generic fibre. Its
image in the base is constructible and omits the generic point,
hence is finite. Enlarge the exclusions accordingly. We may also
exclude the places killing a fixed nonzero equation for
$\mathcal Z$ and residue field sizes at most its degree.
\end{proof}

\begin{proposition}[Simultaneous numerical choices]\label{prop:section}
There is a fixed finite set $S$ of finite places of $k$, independent
of all target primes, with the following property. Choose a fixed
degree-one prime $\mathfrak t$ of $k$ in each ray class required
by Theorem~\ref{thm:orbits}, sufficiently large and outside the
exclusions below. Given a sufficiently large degree-one prime
$\mathfrak p$ outside the fixed list and a prescribed point
$\bar P\in X(\OO_k/\mathfrak p)$, there is an integral tuple of
equations in any fixed nonempty open supplied by
Lemma~\ref{lem:mono} such that
\begin{enumerate}[label=(\roman*)]
\item its common zero set is one closed point $P$ of degree $d$
over $k$ with splitting group $S_d$,
\item there is a degree-one place $I$ of $K=k(P)$ at which $P$
reduces to $\bar P$ and a degree-one place $\mathfrak T$ above
every $\mathfrak t$,
\item for every finite place outside $S$ at least one place of
$K$ is unramified over it.
\end{enumerate}
\end{proposition}
\begin{proof}
Take $S$ as in Lemma~\ref{lem:bad}, including any primes needed
for the smooth model of $X$. By Hilbert irreducibility and
Lemma~\ref{lem:mono} choose one reduced characteristic-zero
section with group $S_d$. This use of Hilbert irreducibility
follows by specializing the connected Galois closure cover.
Choose three fixed good primes at which its reductions are
transverse and have Frobenius types
\[
                (d),\qquad(d-1,1),\qquad (2,1,\ldots,1)
\]
by Chebotarev, avoiding all denominators. Congruences preserving
these sections force $S_d$ for any reduced specialization.
Indeed the $d$-cycle gives transitivity, the $(d-1)$-cycle gives
transitivity on the remaining letters in one stabilizer, and
the transposition then gives every transposition. The stated
Frobenius permutations follow from finite \'etale reduction near
the transverse sections. At these three primes an unramified
place is automatic.

Choose the ray representatives away from those primes and from
$S$, with distinct sufficiently large rational primes. This is
possible by the ray class theorem and Chebotarev. The reductions
of $X$ there have rational points by Lang--Weil for the fixed
geometrically integral variety \cite{LangWeil}. At each
$\mathfrak t$ and at $\mathfrak p$ impose equations with independent
differentials at the selected point, using $\bar P$ at the latter.
Interpolation of first jets suffices. These are fixed residue
conditions once the numerical target has been chosen.
Thus all constrained reductions already have transverse geometric
zeros, whether or not they belong to $\mathcal Z$.

It remains to meet infinitely many conditions at the other primes.
Here an elementary line argument suffices. Take an integral tuple
$a$ satisfying all prescribed finite congruences, lying off
$\mathcal Z$ and in the required characteristic-zero open.
An arithmetic progression of full rank is Zariski dense. Only
finitely many further primes can reduce $a$ into $\mathcal Z$.
At each such prime prescribe a direction $e$ with $a+e$ off
$\mathcal Z$ there. This is possible by the fixed nonzero equation
and the residue field size exclusion. Choose an integral lift of
the directions such that the entire geometric line $a+Te$
misses $\mathcal Z$ in characteristic zero. Indeed the directions
meeting that set lie in a subset of dimension at most
$\dim\mathcal T-2$ in the projective space of directions, which
has dimension $\dim\mathcal T-1$.

On this line the equations of $\mathcal Z$ generate the unit
ideal over $k[T]$. Clearing denominators leaves only finitely
many primes where a reduction of the line can meet $\mathcal Z$.
Choose $T\in\OO_k$ congruent to one at the previously offending
unconstrained primes and zero at the other possible primes of
intersection outside $S$ and at all constrained primes. Avoid
the finitely many values leaving the required characteristic-zero
open. The resulting tuple has a transverse geometric zero at
every place outside $S$. Such a zero lifts by Hensel's lemma over
the unramified extension with that residue field. Since the
generic zero scheme is $\Spec K$, this supplies an unramified
place. At the specified rational zeros it gives exactly a place
of local degree one with the desired reduction. This proves all
three assertions.
\end{proof}

\section{Removing the auxiliary divisors}\label{sec:transfer}

We now prove the prime assertion for any smooth projective variety.
The two main issues are that the auxiliary point is a whole
divisor, and that the equations of the finite projection vary.
We give the polynomial construction separately from the numerical
choice of its preimage.

\subsection{An algebra of rank \texorpdfstring{$h$}{h} at a variable modulus}

Let $\mathcal D$ be the universal divisor over
$Y=\operatorname{Sym}^h_B\mathcal C$ of
Theorem~\ref{thm:symmetric}. On a dense open it consists of
distinct points, is finite \'etale of rank $h$, and has a free
algebra in a chosen basis. We may restrict to where the points
lie in one fixed nonempty affine open of $X$ with chosen coordinates.
In the family of Section~\ref{sec:geometry} this is a dense open,
by the same incidence argument as in Lemma~\ref{lem:mono}.
We need the following consequence of prime generation.

\begin{lemma}[Residues of a whole divisor]\label{lem:divres}
Let $W=\A^e\times Y_1\times V$ be the space in
Theorem~\ref{thm:maximal} for $X$ and degree bound $e$, with $Y_1$
the auxiliary variety of Lemma~\ref{lem:line}. Use on $Y_1$ the
rational chart of that lemma, and on $V$ the zero normal vector
and arbitrary splittings. There are finitely many polynomial
formulas for a modulus $q$, a free rank-$h$ algebra $R_q$ modulo
$q$, and a point $w$ of $W$ over $R_q$, with this coverage.
For every sufficiently large prime $q_*$ and every divisor from
the chosen dense open of $Y$ over $\F_{q_*}$ consisting of $h$
distinct rational points, one can attain $q=q_*$ and all the
specified lifts of its $h$ points to $W$ in those charts. We may
require the $e$ coordinate entries of the affine factor to span
$R_q$ as a module, with a right inverse, when their numerical
values span the split residue algebra.
\end{lemma}
\begin{proof}
Apply Theorem~\ref{thm:symmetric} and Lemma~\ref{lem:shrink} on
a common dense open. Use the multiplication table of $\mathcal D$
and its map to $X$ over this open. Substitution in the algebra
of polynomials modulo $q$ gives the required rank-$h$ algebra,
with polynomial witnesses for all of its identities. Fixed
constants can be inverted modulo $q$ by fixed filters.
At the desired inputs the algebra is the product of $h$ copies
of $\F_{q_*}$ with the indicated map to $X$. Every element of
this algebra is attained by $h$ free scalar entries in the
chosen basis. Thus every extra affine coordinate on $\A^e$ and the
chart of $Y_1$ can be specified independently on the $h$ points.
For $V$ we use an open of $X$ on which one fixed homogeneous
coordinate is nonzero. Normalize it to one and generate the
splitting by free linear functional entries, solving for the
remaining entry, now over $R_q$. Take the zero normal vector.
This describes all the lifts in the statement.

For the spanning assertion choose a nonzero $h$-rowed minor of
the coordinate array at the numerical input. Make its determinant
a unit modulo $q$ by the common-factor removal and avoidance of
Lemma~\ref{lem:shrink}. All choices of columns form a finite list.
The adjugate gives the desired right inverse. This procedure
does not impose any condition on a freely varying integer
parameter after the substitutions are made.
\end{proof}

\subsection{Proof of prime generation}

\begin{proof}[Proof of Theorem~\ref{thm:allprime}]
By birational invariance, resolution of singularities and passage
to the field of constants $k$, we may use a smooth projective
geometrically integral $X/k$. In characteristic zero $k$ is a
number field and relative algebraic closedness in the function
field gives geometric integrality over $k$. Dimension zero was
handled in Proposition~\ref{prop:constants}.

\proofpart{Fixed choices}
Take $B,h,d$ as in Section~\ref{sec:geometry}. Use
Theorem~\ref{thm:maximal} with $e=d[k:\Q]$ for $X$ over $\Q$.
The resulting $W$ and finite projection are fixed. Use
Lemma~\ref{lem:divres} to choose the necessary prime open of the
relative symmetric power and use Lemma~\ref{lem:mono} to require
that every $h$-subset belong to it. Choose the fixed exceptional
set, modulus and degree-one ray representatives in
Proposition~\ref{prop:section}. We take the target on a dense
affine open of $X$ and away from the finitely many fixed prime
exclusions.

\proofpart{Numerical preimage}
Let $\bar P$ be the target at prime $p$ with its residue of $k$.
Proposition~\ref{prop:section} gives a degree-$d$ point $P$ over
$k$, defined over $K$, and a place $I$ with the required
reduction. Use Theorem~\ref{thm:maximal} to obtain the numerical
fibre
\[
                          U_{\xi_*}=K\times U'
\]
whose first factor lifts $P$. Make the choices of lifts there
before choosing the split prime. The basis of $\OO_K$ and all
coordinates are now fixed for this numerical input.
Theorem~\ref{thm:orbits} gives an integral $\alpha$ with
\[
                |N_{K/\Q}(\alpha)|=a p q_*^h ,
\]
where $a$ is the absolute norm of a fixed ray representative.
When choosing $q_*$ we exclude the finitely many primes
at which any conjugate point, subset, lift, basis or chosen
chart fails to reduce as required. For example, a
nonvanishing coordinate of the auxiliary idempotent line is
nonzero at every conjugate in characteristic zero, and the same
is true after excluding the divisors of its norm. The open
condition on subsets holds in characteristic zero by construction.
Thus the finitely many subsets are simultaneously good after
excluding finitely many primes. This makes no demand on a bound
for those exclusions.

At $q_*$ the chosen $h$ evaluations are points of one
divisor over the residue field, with the same residue of $k$ and
the same curve. The basis coordinates of $\OO_K$ span
$\F_{q_*}^h$, since the map to the product of the distinct
residue fields is onto by CRT. The numerical lifts to $W$ are
therefore covered by Lemma~\ref{lem:divres}. This verifies the last
hypothesis of Lemma~\ref{lem:rankh}, for a single block of rank
$h$. Explicitly the numerical element
in that lemma is $(\alpha,1)$ in $U_{\xi_*}=K\times U'$. Its
determinant is exactly the signed norm just given. The resulting
polynomial modulus in \eqref{eq:powerdivision} attains $p$, and
its evaluation recovers the original residue at $I$.
This proves Definition~\ref{def:prime}.
\end{proof}

\subsection{The two determinant divisions}\label{sec:twodiv}

For a curve of positive genus, Lemma~\ref{lem:rankh} is used twice.
The following table records numerical values at the required preimage.
Here $p,q,r$ are distinct primes and $a,b$ range over fixed finite lists.
\begin{center}\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lccc@{}}
\hline
Residue sought & Absolute norm & Factor removed & Output modulus\\
\hline
Point of $X$ at $p$ & $a p q^h$ & $a q^h$ & $p$\\
Degree-$h$ divisor at $q$ & $b q r$ & $b r$ & $q$\\
\hline
\end{tabular}
\end{center}

\proofpart{Finding a preimage, from the top row down}
Start with the point of $X$ modulo $p$.
Proposition~\ref{prop:section} gives a number field $K_1$ and a
point above that residue, lying on a curve $C_1$ in the family.
Choose a split prime $q$ and an $h$-element subset by
Theorem~\ref{thm:orbits}. At $q$ we now have an effective divisor
$\bar D$ consisting of $h$ distinct points. We require both that
divisor and the residue of the equation coefficients of $C_1$.

These are exactly the target data for
Theorem~\ref{thm:symmetric}. It can choose a new curve $C_2$
in the same family with the required reduction at $q$.
Indeed the prescribed order of $[\OO(\bar D)\otimes\bar L^{-1}]$
is known at this stage. It determines the torsion level for which
we choose the additional local condition on $C_2$ in
Proposition~\ref{prop:localuniform}. The argument introduces a
second number field $K_2$ and a prime $r$ where the divisor can
be taken in the linear system of $L$. Only the field of constants
and free coordinates are required to generate this last residue.
This ends the search.

\proofpart{Composing the maps, from the bottom row up}
At $r$ we need just one evaluation, since an entire divisor is
one point of the symmetric power. Division by the polynomial
producing $r$, and by $b$, gives the exact modulus $q$ and
the coordinates of the divisor. Its algebra supplies $h$
simultaneous evaluations for the upper row. The determinant
there is divisible by the $h$-th power of the polynomial
producing $q$. Removing that power and $a$ gives $p$.
The two uses of the determinant divide by different powers
because they evaluate on different varieties.

\proofpart{Which data pass between the two rows}
The input from the lower row is a polynomial modulus together
with an algebra and coordinates modulo it. Neither a basis of
$K_2$ nor the curve $C_2$ in characteristic zero is required to
agree with anything in the upper row. For each row separately
Theorem~\ref{thm:maximal} embeds the numerical field as a factor
of a fibre in a fixed family of finite algebras. Multiplication
by one on the complementary factor leaves the norm unchanged.
The fields and the multiplier in \eqref{eq:movedline} can
therefore vary without appearing as indices on the list of maps.

\subsection{An elliptic curve}\label{sec:elliptic}

Take the plane cubic $E$ with affine equation $y^2=x^3-x$ and
origin $O$ at infinity. Here is the concrete conclusion of
Theorem~\ref{thm:allprime}. Finitely many integer polynomial
triples $(m,X,Y)$ satisfy
\[
                       Y^2-X^3+X=mQ
\]
with polynomial quotients $Q$. For every sufficiently large prime
$p$ and every affine point $(\bar x,\bar y)$ of $E(\F_p)$,
some triple attains $m=p$ and $(X,Y)\equiv(\bar x,\bar y)\bmod p$.
Indeed Lemma~\ref{lem:shrink} gives integral quotients on a dense
open. The omitted closed points correspond to finitely many number
fields. Outside finitely many primes their reductions account for
the complement, by clearing denominators in the defining ideal
identities. Apply Proposition~\ref{prop:constants} and
Corollary~\ref{cor:maps} to those fields and the two coordinate
functions. This explains the assertion for the whole affine curve.

\proofpart{Three evaluations in the first division}
Here $k=\Q$, $g=1$ and the curve is fixed. We have
$L=\OO_E(1)=\OO_E(3O)$, so take $h=3$. In
Section~\ref{sec:geometry} we may use a final plane form of
degree $11>2h+4$. Its intersection with $E$ has degree $33$.
For a target in the chosen open we obtain a degree-$33$ field
and a norm of absolute value $a p q^3$. The three selected
reductions over $q$ form a divisor $\bar D=P_1+P_2+P_3$.

Shrink the open for the triples to distinct affine $x$-coordinates.
Write $P_i=(x_i,y_i)$ and let
\[
 f(T)=\prod_{i=1}^3(T-x_i),\qquad
 \deg g_0<3,\quad g_0(x_i)=y_i .
\]
The coefficients are independent of the ordering. On this chart
the divisor is given by a monic cubic $f$ and a polynomial $g_0$
of degree at most two with $g_0(T)^2\equiv T^3-T\bmod f(T)$.
Its algebra is $\F_q[T]/(f)$ with point $(T,g_0(T))$.
In the polynomial construction the same power basis $1,T,T^2$
gives a free algebra of rank three over the parameter ring modulo
the polynomial for $q$. Multiplication is just reduction modulo
the monic cubic. This is the rank-three evaluation in
Lemma~\ref{lem:rankh}, so the determinant has a factor $q^3$.

\proofpart{One evaluation in the second division}
Under $\Pic^0(E)\simeq E$, the class of $\bar D-3O$ is the
group sum $S=P_1+P_2+P_3$. For example, over $\F_7$ the points
$(0,0),(1,0),(4,2)$ give
\[
 f=T(T-1)(T-4),\qquad g_0=T-T^2,\qquad
 S=(5,6),\quad 2S=(1,0).
\]
Thus $S$ has order four. This small computation illustrates the
divisor coordinates and the group law only. The construction
chooses its auxiliary primes outside the required finite exclusions.

In general take $M=\ord(S)$. The second row of the table uses
a lift $D$ over a new field and a prime over $r$ at which the
class $[D-3O]$ has order $n$ prime to $M$. With $u\equiv1\bmod M$
and $u\equiv0\bmod n$, the bundle in \eqref{eq:movedline} is
$\OO_E(3O+u(D-3O))$. Its chosen divisor reduces to $\bar D$ at
the prime over $q$ and to a line section at the prime over $r$.
On the chart $y=\lambda x+\mu$ a line section has
\[
       f(T)=T^3-\lambda^2T^2-(1+2\lambda\mu)T-\mu^2,
                 \qquad g_0(T)=\lambda T+\mu .
\]
Thus the last residue is generated by the two free coefficients
of a line. It gives \emph{one} point of $\operatorname{Sym}^3 E$,
so we remove $br$ from the second norm $bqr$ to recover $q$.
The resulting divisor algebra gives the three evaluations needed
to remove $a q^3$ from the first norm and recover $p$.
We impose the line condition only at $r$. The three prescribed
points at $q$ need not be collinear.

\section{Worked examples}\label{sec:examples}
We present parametrizations and completeness proofs for seven equations
listed as open in \cite{Grechuk} and
\cite{GrechukOriginal}. Theorem~\ref{main:values} applies to all
seven, and Theorem~\ref{main:shared} also applies to the first two.
All seven proofs are independent of
Sections~\ref{mv:sec:avoid}--\ref{sec:transfer}. For the last two
we use Lemma~\ref{lem:quadunit}, which derives the required
coprimality conditions from the parametrization of $\SL_2$ over
the Gaussian and Eisenstein integers \cite{Larsen}.

For each formula we prove that every parameter choice gives an integer
solution and that every integer solution is attained. The last two
proofs include the exceptional primes $2$ and $3$.
In the first five formulas, $n$ is an unrestricted integer parameter.
Every B\'ezout coefficient below is a polynomial output of the cited
construction.

\subsection{Two polynomial parametrizations}\label{sec:example-inputs}
The formulas use the following polynomial parametrizations.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item Let $(a,b,c,d)=\mathcal S(\theta)$ be Vaserstein's
$46$-parameter polynomial map whose image is exactly the quadruples
with $ad-bc=1$ \cite[Theorem~1]{Vas}. Fixed congruences on its entries are handled by
Lemma~\ref{lem:filter}.
\item Write
\[
 (a_1,\ldots,a_p\,;\,b_1,\ldots,b_q\,;\,R,S)
       =\mathcal B_{p,q}(\theta),\qquad
 \Bigl(\prod_i a_i\Bigr)R+\Bigl(\prod_j b_j\Bigr)S=1,
\]
for the polynomial map of Proposition~\ref{thm:multipartite},
together with its polynomial B\'ezout coefficients.
Its projection to the $a_i,b_j$ coordinates covers exactly the tuples
with coprime block products. All entries, including $R,S$,
are polynomial outputs on unrestricted integer parameters $\theta$.
\end{enumerate}
Composing the first five formulas with these parametrizations and applying
Lemma~\ref{lem:filter} gives integer polynomials on unrestricted
parameters. Their displayed denominators are the fixed integers $1$ or $2$,
and their displayed congruences are resolved by finite residue subdivision.
The proofs include zero coordinates.
Using these two parametrizations keeps the displayed formulas short.
Each visit in Proposition~\ref{thm:multipartite} adds the $106$ parameters
of Lemma~\ref{lem:uniform}. Filling the first block freely and then the
second uses at most $p+q+106pq$ parameters for $\mathcal B_{p,q}$.
Thus \eqref{eq:example-five} and \eqref{eq:example-split} use at most
$216$ and $429$ parameters per residue branch, respectively. The
other three of these five formulas use at most $47$. These upper bounds come directly
from the construction.

\subsection{\texorpdfstring{The equation $x^2y+zt+1=0$}{The equation x²y + zt + 1 = 0}}\label{sec:example-linear}
For $ad-bc=1$, all solutions are
\begin{equation}\label{eq:example-linear}
 \boxed{(x,y,z,t)=
 \bigl(a,\,-d^2+bn,\,b,\,c(2+bc)-a^2n\bigr).}
\end{equation}
Indeed,
$a^2d^2-bc(2+bc)=(ad-bc)(ad+bc)-2bc=1$.
Conversely, every solution has $\gcd(x,z)=1$, so choose a
determinant-one completion with $(a,b)=(x,z)$. The displayed particular
solution and the kernel vector $(b,-a^2)$ give every pair $(y,t)$.
This remains valid when $a=0$ or $b=0$.

\subsection{\texorpdfstring{The equation $x_1x_2x_3+x_4x_5+1=0$}{The equation x₁x₂x₃ + x₄x₅ + 1 = 0}}\label{sec:example-five}
Take $(a,b\,;\,c\,;\,R,S)=\mathcal B_{2,1}(\theta)$. Then all solutions are
\begin{equation}\label{eq:example-five}
 \boxed{(x_1,x_2,x_3,x_4,x_5)
       =(a,b,-R+cn,c,-S-abn).}
\end{equation}
The identity follows from $abR+cS=1$. Conversely, the equation forces
$\gcd(x_1x_2,x_4)=1$, so the map $\mathcal B_{2,1}$ attains
$(a,b,c)=(x_1,x_2,x_4)$. For any supplied B\'ezout coefficients $R,S$, the kernel
vector $(c,-ab)$ gives every pair $(x_3,x_5)$, including all zero cases.

\subsection{\texorpdfstring{The equation $x^2y+z^2-1=0$}{The equation x²y + z² − 1 = 0}}\label{sec:example-minus}
For $ad-bc=1$, put
\[
R=d^2(ad-3bc),\qquad S=c^2(3ad-bc).
\]
Let $\eta$ range over $\{1,2\}$. The complete set of solutions
is given by
\begin{equation}\label{eq:example-minus}
 \boxed{\begin{aligned}
x&=\eta ab,\\
y&=\bigl((2/\eta)R+b^2n\bigr)
       \bigl((2/\eta)S-a^2n\bigr),\\
z&=a^2R-b^2S+\eta a^2b^2n.
 \end{aligned}}
\end{equation}
Here $2/\eta$ is the fixed integer $2$ or $1$. The polynomial identity
$a^2R+b^2S=(ad-bc)^3$, followed by $ad-bc=1$, gives
$a^2R+b^2S=1$. Thus the factors of $1-z^2$ are
\[
z+1=a^2(2R+\eta b^2n),\qquad
 1-z=b^2(2S-\eta a^2n),
\]
which prove the equation.

For completeness, if $x$ is odd, allocate its prime powers between
$z+1$ and $z-1$, whose gcd divides $2$. This gives $x=ab$,
$\gcd(a,b)=1$, $a^2\mid z+1$, and $b^2\mid z-1$.
If $z=\pm1$, allocate all prime powers to the vanishing factor.
Choose $c,d$ completing $(a,b)$. The Chinese remainder theorem gives
$z=a^2R-b^2S+a^2b^2n$, the $\eta=1$ formula.
If $x\ne0$ is even, then $z$ is odd and $(z+1)/2,(z-1)/2$ are
coprime. Allocating the prime powers of $x/2$ gives
$x=2ab$, $a^2\mid(z+1)/2$, and $b^2\mid(z-1)/2$.
Put $z_0=a^2R-b^2S$. Since $z_0+1=2a^2R$ and
$1-z_0=2b^2S$, both $2a^2$ and $2b^2$ divide $z-z_0$.
Their least common multiple is $2a^2b^2$, giving the $\eta=2$ formula.
In both cases the equation determines $y$ as displayed. Finally,
for $x=0$, the $\eta=2$ formula with $(a,b)=(0,1)$ or $(1,0)$
gives $z=-1$ or $1$, respectively, and lets $y$ range over all integers.

\subsection{\texorpdfstring{The equation $x^2y+z^2+1=0$}{The equation x²y + z² + 1 = 0}}\label{sec:example-plus}
Take $ad-bc=1$ with the fixed parity conditions $c\equiv d\equiv1\pmod2$,
and set
\[
A=a^2+b^2,\qquad U=ac+bd,\qquad V=c^2+d^2,\qquad
H=UV/2+An.
\]
All solutions are given by the following formula with $\varepsilon=\pm1$.
\begin{equation}\label{eq:example-plus}
 \boxed{(x,y,z)=\bigl(\varepsilon A,\,-V^2-2Un-H^2,\,U+AH\bigr).}
\end{equation}
The denominator $2$ is fixed and $V$ is even. Since
$AV-U^2=(ad-bc)^2=1$, direct expansion gives
\[
 (U+AH)^2+1=A^2(V^2+2Un+H^2).
\]

For completeness, every solution has $x\ne0$ and $A=|x|$ odd.
Unique factorization in $\Z[i]$ supplies a Gaussian divisor
$a+bi$ of $z-i$ with norm $A$ and $\gcd(a,b)=1$.
Indeed each odd prime $p\mid A$ splits, and its two conjugate Gaussian
prime factors cannot both divide $z-i$, whose imaginary part is $-1$.
For the unique factor $\pi$ dividing $z-i$,
$v_\pi(z-i)=v_p(z^2+1)\geq2v_p(A)$. Taking the factor
$\pi^{v_p(A)}$ for each $p\mid A$ gives the required divisor. Write
\[
z-i=(a+bi)(c_0-d_0i).
\]
Then $ad_0-bc_0=1$ and $ac_0+bd_0=z$.
The integers $a,b$ have opposite parity. Replacing
$(c_0,d_0)$ by $(c_0+a\nu,d_0+b\nu)$ for a suitable integer $\nu$
makes both entries odd and preserves the determinant, while making
$U\equiv z\pmod A$. At $n=0$, the displayed formula gives a root
$Z_0$ of $Z_0^2+1\equiv0\pmod{A^2}$ with $Z_0\equiv z\pmod A$.
Since $\gcd(2z,A)=1$, this root lifts uniquely from modulo $A$ to
modulo $A^2$. From $A^2\mid(Z_0-z)(Z_0+z)$ one obtains
$A^2\mid Z_0-z$. Varying $n$ changes $z$ by $A^2n$, so every target
$z$ is attained. The sign $\varepsilon$ gives the prescribed $x$,
and the original equation then fixes $y$.

\subsection{\texorpdfstring{The equation $xyz+t^2-1=0$}{The equation xyz + t² − 1 = 0}}\label{sec:example-split}
Take $(a,c\,;\,b,d\,;\,R,S)=\mathcal B_{2,2}(\theta)$ and put
\[
P=ac,\qquad Q=bd,\qquad U=2R+Qn,\qquad V=2S-Pn.
\]
For each $(h,k)\in\{(1,1),(2,1),(1,2)\}$, retain the fixed congruence
$UV\equiv0\pmod{hk}$ and set
\begin{equation}\label{eq:example-split}
 \boxed{(x,y,z,t)=
       \bigl(hab,\,kcd,\,UV/(hk),\,PR-QS+PQn\bigr).}
\end{equation}
Add the six linear families obtained by setting $t=\pm1$ and one of
$x,y,z$ equal to zero, leaving the other two free. Together these families cover all solutions.
Indeed, $PR+QS=1$ gives $t+1=PU$ and $1-t=QV$, so
$1-t^2=PQ\,UV=xyz$. The denominator $hk$ is the fixed integer $1$ or $2$.

For completeness when $t\ne\pm1$, the three coordinates $x,y,z$ are nonzero.
All odd prime powers of $xy$ can be allocated wholly to $t+1$ or $t-1$.
At $2$, at most one of $t+1,t-1$ has valuation greater than $1$.
If $xy$ is even, remove one factor $2$ from an even coordinate of
$x,y$, choosing $(h,k)=(2,1)$ or $(1,2)$. Otherwise choose $(1,1)$.
When $xy$ is even, assign the entire remaining $2$-part of both $x/h$
and $y/k$ to the same root factor $t+1$ or $t-1$, choosing one of larger $2$-adic
valuation. It has enough powers of $2$, since the smaller valuation is
$1$ and one factor $2$ was removed from $xy$. Thus one can factor $x/h=ab$, $y/k=cd$ with
$\gcd(ac,bd)=1$, $ac\mid t+1$, and $bd\mid t-1$.
The map $\mathcal B_{2,2}$ attains these coordinates. For its supplied B\'ezout coefficients $R,S$,
the Chinese remainder theorem gives $t=PR-QS+PQn$.
The target equation then gives $UV=hkz$, including the required
fixed congruence. The six linear families cover $t=\pm1$.

\subsection*{A common construction for the last two examples}
Write $\OO=\Z[\omega]$ with $\omega=i$ or $\omega=(1+\sqrt{-3})/2$.
Put $\tau=\omega+\bar\omega\in\{0,1\}$. Thus
$\Nm(a+b\omega)=a^2+\tau ab+b^2$. Call $A=a+b\omega$ primitive
if $\gcd(a,b)=1$. We identify elements with their coordinate
columns in the basis $1,\omega$.

\begin{lemma}[A primitive quadratic integer and a coprime integer]
\label{lem:quadunit}
In either ring the pairs $(A,u)\in\OO\times\Z$ with $A$ primitive,
$\Nm(A)$ odd and $\gcd(\Nm(A),u)=1$ form a finite union of polynomial
families. The two gcd conditions have polynomial B\'ezout witnesses.
One may use at most $3017$ integer parameters per family.
\end{lemma}

\begin{proof}
We first produce pairs $(B,s)$ with $\Nm(B)$ odd and
$\gcd(\Nm(B),s)=1$, without a primitivity requirement on $B$.
An auxiliary prime is needed only to recover a prescribed pair.

\proofpart{A fixed quadratic equation}
For each $\epsilon=\pm1$ use polynomial families for
\[
                         \Nm(W)-p_0 h=\epsilon .
\]
We give the reduction to finitely many orbits, so the only
parametrization needed here is that of Larsen and Nguyen
\cite{Larsen}. Associate to a solution the Hermitian matrix
\[
             H=\begin{pmatrix}p_0&W\\ \bar W&h\end{pmatrix},
             \qquad \det H=-\epsilon .
\]
For $g\in\SL_2(\OO)$ the action $H\mapsto gH\bar g^{\,T}$
preserves Hermitian matrices and their determinants, since
$\det g=\overline{\det g}=1$. We use the matrices
\[
  L_x=\begin{pmatrix}1&0\\x&1\end{pmatrix},\qquad
  L_{v\bar W}=\begin{pmatrix}1&0\\v\bar W&1\end{pmatrix},\qquad
  J=\begin{pmatrix}0&-1\\1&0\end{pmatrix}
     \quad (x\in\OO,\ v\in\Z).
\]
The shear $L_x$ fixes $p_0$ and sends $W$ to $W+p_0\bar x$.
The matrix $J$ interchanges the diagonal entries. If a diagonal
entry can vanish in the orbit, use $J$ if needed to put $p_0=0$.
Then $\Nm(W)=1$, so $L_{v\bar W}$ fixes $W$ and sends $h$ to
$h+2v\Nm(W)=h+2v$. We may take $h=0$ or $1$, with only finitely
many choices for the unit $W$.

Otherwise minimize $a=|p_0|>0$ in the orbit. Choose $\bar x$ by
rounding the two coordinates of $-W/p_0$ to integers. After applying
$L_x$ we have $\Nm(W)\le 3a^2/4$. Since $|h|\ge a$ by the
interchange,
\[
                      a^2\le |p_0 h|\le 1+3a^2/4 .
\]
Thus $a\le2$ and all entries are bounded. Acting on the resulting
finite list by the Larsen--Nguyen parametrization and expanding
in the integral basis gives all the required families.

\proofpart{Making the norm coprime to a variable integer}
Keep $n=\Nm(W)$ odd by a fixed filter. The column $(p_0,n)^T$
is primitive by the equation. With the matrix of
Lemma~\ref{lem:uniform} form
\[
        \binom{P}{nk}=\mathcal K(n;\vartheta)\binom{p_0}{n},
        \qquad B=kW+P\lambda,\qquad s=P+\Nm(B)v ,
\]
where $\lambda\in\OO$ and $v\in\Z$ are free. The entry $k$ is
an integer polynomial since $\mathcal K(n;\vartheta)-I_2$ is
polynomially divisible by $n$. We have $\gcd(P,nk)=1$ and
$\Nm(B)\equiv k^2n\bmod P$, giving $\gcd(s,\Nm(B))=1$.
Retain odd $\Nm(B)$.

Conversely, given $(B_*,s_*)$ as required, let $D=\Nm(B_*)$.
Choose by Dirichlet's theorem a prime $p\equiv s_*\bmod D$ with
$p\equiv3\bmod4$. This is possible since $D$ is odd. Exactly one
of $D,-D$ is a square modulo $p$. Thus $D\equiv\epsilon k_*^2\bmod p$
with $p\nmid k_*$. Take $W\equiv B_*/k_*\bmod p\OO$ with
$W\equiv1\bmod2\OO$. This gives the fixed quadratic equation
with $p_0=p$ and $h=(\Nm(W)-\epsilon)/p$. The primitive columns
$(p,n)^T$ and $(p,nk_*)^T$ agree modulo $n$. By
Lemmas~\ref{lem:column} and~\ref{lem:uniform} we can attain
$P=p$ and $k=k_*$. Taking $\lambda=(B_*-k_*W)/p$ and
$v=(s_*-p)/D$ recovers the target.

\proofpart{Recovering primitivity}
For a primitive $C=c+d\omega$ of norm $m$, the natural map
$\Z/m\Z\to\OO/C\OO$ is an isomorphism. Indeed
$\gcd(d,m)=1$ since $m\equiv c^2\bmod d$, so $\omega$ reduces
to $-c/d$ and the quotient has order $m$. Also, modulo $m$,
every element of $C\OO$ is an integer multiple of the column of
$C$. To see this, complete that column to an integral basis of
determinant one. In this basis the columns of $C,C\omega$ are
$(1,0)^T$ and $(j,m)^T$ for some $j$.

Return to the polynomial outputs $B=c+d\omega,s$ above, put
$m=\Nm(B)$, $e=(c,d)^T$, $z_0=(s,m)^T$, and form
\[
      \binom{a}{b}=\mathcal K(m;\vartheta')
              \bigl(z_0+j\det(e,z_0)e\bigr),\qquad A=a+b\omega ,
\]
with $j$ free and fresh parameters $\vartheta'$. The shear
has determinant one. Thus $A$ is primitive and
$A\equiv s\bmod B\OO$, since $m\OO\subseteq B\OO$.
In particular $A,B$ generate the unit ideal, even if $B$ is
not primitive. Retain $\Nm(A)$ odd. Choose a polynomial inverse
$b'$ of $b$ modulo $\Nm(A)$ by Lemma~\ref{lem:witness} and put
\[
                 u=c-da b'+\Nm(A)v',\qquad v'\in\Z .
\]
This gives every integer representative of $B\bmod A\OO$.
Such a representative is a unit modulo $\Nm(A)$.

To recover a prescribed $(A_*,u_*)$, write $D_*=\Nm(A_*)$ and set
\[
       B_*=u_*+tD_*\omega,\qquad
       t=\begin{cases}1&u_*\text{ even},\\2&u_*\text{ odd}.\end{cases}
\]
Then $B_*$ is primitive of odd norm, and $B_*\equiv u_*\bmod A_*\OO$,
so it is comaximal with $A_*$. Choose an integer $s_*$ representing
$A_*\bmod B_*\OO$. It is prime to $m=\Nm(B_*)$. The first construction
attains $(B_*,s_*)$. The difference between the column of $A_*$ and
$z_0$ is a multiple of $e$ modulo $m$ by the basis calculation above.
Since $\det(e,z_0)\equiv-ds_*\bmod m$ is a unit, the shear realizes
this difference modulo $m$. The primitive column lift at level $m$
then attains $A_*$ exactly. Finally $v'$ recovers $u_*$.

Lemma~\ref{lem:witness} gives both asserted identities. This
completes the existence proof.

\proofpart{Parameter count}
Only for the numerical bound do we use Grechuk and Ratcliffe
\cite[Proposition~A.1, pp.~21--23]{GrechukRatcliffe}.
Their construction covers $\SL_2(\OO)$ by finitely many matrix
products of length at most $216\nu+64$, with at most five ring
parameters per factor. Here $\nu$ counts the distinct prime
divisors of the field discriminant. The discriminants are $-4$
and $-3$, so $\nu=1$ in either case. Each ring parameter uses two
integers, giving $2\cdot5(216+64)=2800$ integer parameters per
family. The two column lifts use $106$ each. Adding the two
coordinates of $\lambda$ and the integers $v,j,v'$ gives
$2800+2\cdot106+5=3017$.
\end{proof}

\subsection{\texorpdfstring{The equation $xyz+t^2+1=0$}{The equation xyz + t² + 1 = 0}}\label{sec:example-gaussian}

For $a+bi,c+di\in\Z[i]$ put
\[
                 P=ac-bd,\qquad Q=ad+bc .
\]
We need exactly the pairs whose product $P+iQ$ is primitive
of odd norm. Start with $(A,H)$ from Lemma~\ref{lem:quadunit},
where $A=a+bi$, and write $N=a^2+b^2$. Take $\rho,\sigma$ with
$a\rho+b\sigma=1$ and put $J=a\sigma-b\rho$. Then
\[
     \begin{pmatrix}\rho&\sigma\\-b&a\end{pmatrix}
          \binom{P}{Q}=\binom{c+Jd}{Nd}.
\]
The matrix has determinant one. To generate the right-hand
side, use a free $j$ and take
\[
      \binom{U_0}{d}=\mathcal K(N;\vartheta)\binom{H}{N+jH},
           \qquad c=U_0-Jd .
\]
The input column is primitive and $U_0\equiv H\bmod N$.
Hence $\gcd(U_0,Nd)=1$. Retain odd $c^2+d^2$ by a fixed filter.

Conversely, for a target with primitive product of odd norm,
$A$ is primitive and $N$ is odd. The identity gives
$\gcd(c+Jd,Nd)=1$. The residue of $J$ modulo $N$ is independent
of the chosen witnesses, since changing $(\rho,\sigma)$ by
$(b,-a)$ changes $J$ by $-N$. Thus we can first prescribe $A$
and an integer $H$ congruent to $c+Jd$ modulo $N$, using any
numerical witnesses. With the returned witnesses, choose $j$
with $jH\equiv d\bmod N$. The primitive column lift now reaches
$(c+Jd,d)^T$ exactly. Obtain polynomial witnesses $PU+QV=1$
by Lemma~\ref{lem:witness}.

For a new unrestricted integer parameter $w$, put
\[
 B_0=V+wP,\qquad B_1=U-wQ,\qquad T=PB_0-QB_1.
\]
Choose
\[
 (d_1,d_2)\in\{(1,1),(2,1),(1,2)\},\qquad
 \varepsilon_1,\varepsilon_2\in\{1,-1\},\qquad d_*=d_1d_2.
\]
Retain the fixed congruence $B_0^2+B_1^2\equiv0\pmod{d_*}$ by
Lemma~\ref{lem:filter}. The complete solution set is given by
\begin{equation}\label{eq:example-gaussian}
 \boxed{\begin{aligned}
 x&=\varepsilon_1d_1(a^2+b^2),\\
 y&=\varepsilon_2d_2(c^2+d^2),\\
 z&=-\varepsilon_1\varepsilon_2(B_0^2+B_1^2)/d_*,\\
 t&=T.
 \end{aligned}}
\end{equation}
The only possible denominator is $2$. Indeed,
\[
 (P+iQ)(B_0+iB_1)=T+i,
\]
since $PB_1+QB_0=PU+QV=1$. Taking norms proves
$xyz=-(T^2+1)$.

For completeness, let $(x,y,z,t)$ be any solution. All three product
coordinates are nonzero. In the Gaussian integers, all odd prime factors
of $t+i$ lie over split rational primes, and a prime and its conjugate
cannot both occur since a common divisor of $t+i$ and $t-i$ divides $2i$.
Moreover, $v_2(t^2+1)$ is either $0$ or $1$. Thus at most one of
$|x|,|y|,|z|$ is even. Set $d_1=2$ if $x$ is even and $d_1=1$
otherwise. Define $d_2$ in the same way from $y$.
Unique factorization in $\Z[i]$ lets us allocate the odd prime factors of
$t+i$ to factors $a+bi$ and $c+di$ with norms $|x|/d_1$ and
$|y|/d_2$, leaving a factor $B_0+iB_1$ such that
\[
 (a+bi)(c+di)(B_0+iB_1)=t+i.
\]
The product of the first two factors has odd norm and is
primitive, so the stated polynomial cover attains them.
For the resulting polynomial witnesses $U,V$, every integral solution of
$QB_0+PB_1=1$ has the form
$(B_0,B_1)=(V+wP,U-wQ)$ for an integer $w$, because $\gcd(P,Q)=1$.
Finally, the remaining norm is $d_*|z|$, which satisfies the retained
congruence. Taking $\varepsilon_1=\operatorname{sgn}(x)$ and
$\varepsilon_2=\operatorname{sgn}(y)$ recovers the target, including
its third sign. This proves completeness.

\begin{remark}
For any fixed $h\ge2$ consider $x_1\cdots x_h=t^2+1$.
We need $h-1$ Gaussian factors $a_j$ whose product $P+iQ$ is
primitive of odd norm. For $h=2$ a single primitive column and
the parity filter suffice. For $h=3$ the construction above applies.
For $h\ge4$ the proof of this extension uses the avoidance theorem
of Section~\ref{mv:sec:avoid}. Indeed, with $a_j=a_{j0}+i a_{j1}$
in disjoint pairs of variables, the products $\prod_j a_j$
and $\prod_j\bar a_j$ have no common linear factor over $\Q(i)$.
Thus $P,Q$ have polynomial gcd one. Theorem~\ref{thm:avoid} imposes
$\gcd(P,Q)=1$, and Lemma~\ref{lem:filter} imposes odd norm.

Obtain polynomial witnesses $U,V$ with $PU+QV=1$
by Lemma~\ref{lem:witness}, and use the preceding formulas for
$B_0,B_1,T$ with a new free integer $w$. Choose
$d_j\in\{1,2\}$ with at most one $d_j=2$, set $d_* =\prod_{j<h}d_j$,
and choose signs with $\prod_{j=1}^h\varepsilon_j=1$. The formulas are
\[
 x_j=\varepsilon_jd_j\Nm(a_j)\ (j<h),\qquad
 x_h=\varepsilon_h(B_0^2+B_1^2)/d_*,\qquad t=T,
\]
with the fixed integrality filter. The preceding prime allocation and
kernel argument prove completeness for any number of factors.
\end{remark}

\subsection{\texorpdfstring{The equation $x^3+yz+1=0$}{The equation x³ + yz + 1 = 0}}\label{sec:example-cubic}
Put $\omega=(1+\sqrt{-3})/2$, so that $\omega^2=\omega-1$ and
\[
 \Nm(a+b\omega)=a^2+ab+b^2.
\]

Use Lemma~\ref{lem:quadunit} in $\Z[\omega]$ and retain
$3\nmid N$ by Lemma~\ref{lem:filter}. The norm of a primitive
Eisenstein integer is odd, since $a^2+ab+b^2$ is nonzero on
every nonzero pair modulo two. We thus obtain exactly the triples
\[
 \gcd(a,b)=1,\qquad 3\nmid N,\qquad \gcd(N,u)=1,
 \qquad N=a^2+ab+b^2.
\]
In particular every required triple with nonzero $u$ occurs.
The parameters of each branch are unrestricted. Lemma~\ref{lem:witness} supplies, after a
finite residue subdivision, polynomial outputs
$\alpha,\beta,\eta,\zeta$ such that
\[
 a\alpha+b\beta=1,\qquad N\eta+u\zeta=1.
\]
With a new unrestricted integer parameter $w$, define
\begin{align*}
 \Lambda&=a\beta-(a+b)\alpha,&
 r&=\eta(\Lambda-1)+uw,\\
 B_0&=\alpha-\beta+(a+b)r,&
 B_1&=-\alpha-br,\\
 T&=-\Lambda+Nr,&
 C&=\zeta(1-\Lambda)+Nw,\\
 \mathcal N&=B_0^2+B_0B_1+B_1^2.
\end{align*}
For each fixed $\delta\in\{1,3\}$, retain the congruence
$C\mathcal N\equiv0\pmod\delta$ and set
\begin{equation}\label{eq:example-cubic}
 \boxed{(x,y,z)=\bigl(T,\,\delta uN,\,-C\mathcal N/\delta\bigr).}
\end{equation}
Add the two linear families $(-1,v,0)$ and $(-1,0,v)$, with $v\in\Z$.
Lemma~\ref{lem:filter} removes the fixed denominator $3$.

To verify the equation, put $A=a+b\omega$ and
$E=(\beta-\alpha)+\alpha\omega$. Direct multiplication gives
\[
 AE=\Lambda+\omega,\qquad
 B_0+B_1\omega=-E+r\bar A,\qquad
 A(B_0+B_1\omega)=T-\omega.
\]
Consequently
\[
 T^2-T+1=N\mathcal N,\qquad T+1=uC.
\]
Multiplying these two identities gives $T^3+1=uCN\mathcal N=-yz$.
Thus every retained parameter value yields a solution.

For completeness, take a solution with $x\ne-1$, and write
$q=x^2-x+1$. Then $y,z\ne0$ and
\[
 \gcd(|x+1|,q)=\gcd(|x+1|,3).
\]
If $3\mid q$, then $x\equiv-1\pmod3$ and $v_3(q)=1$.
Allocate every prime power of $|y|$ away from $3$ to its unique factor
among $|x+1|$ and $q$. At $3$, at most one factor $3$ must be taken
from $q$. Take $\delta=3$ precisely when
$v_3(y)>v_3(x+1)$, and otherwise take $\delta=1$.
This gives
\[
 y=\delta uN,\qquad u\mid x+1,\qquad N\mid q,\qquad
 N>0,\quad 3\nmid N,\quad \gcd(u,N)=1.
\]
The ring $\Z[\omega]$ is Euclidean for its norm since rounding both
coordinates gives a remainder of relative norm at most $3/4$.
It therefore has unique factorization. Away from the ramified prime
above $3$, only one of each pair of conjugate primes can divide
$x-\omega$, because a common divisor of $x-\omega$ and $x-\bar\omega$
divides $\omega-\bar\omega$, whose norm is $3$.
We may therefore choose a divisor $A=a+b\omega$ of $x-\omega$ with
norm $N$. It is primitive and has norm prime to $3$.
The simultaneous construction attains this $A$ and the chosen $u$.

Let $B$ be the remaining factor, so that $AB=x-\omega$.
For the polynomial witnesses $\alpha,\beta$ supplied at this
specialization, every such $B$ has the form $-E+r\bar A$ with $r\in\Z$ since the $\omega$-coordinate equation is
$bB_0+(a+b)B_1=-1$, and $\gcd(b,a+b)=1$.
Thus $x=-\Lambda+Nr$. Since $u\mid x+1$ and $N\eta+u\zeta=1$,
we have $r=\eta(\Lambda-1)+uw$ for some integer $w$.
Formula~\eqref{eq:example-cubic} now gives the target $x,y$. The original equation, with $y\ne0$, gives its target $z$ and ensures
the retained divisibility by $\delta$. The two linear families cover
$x=-1$. Hence every integer solution is attained.

The bound in Lemma~\ref{lem:quadunit} gives at most $3018$
parameters per family in \eqref{eq:example-cubic}, including $w$.
For \eqref{eq:example-gaussian} the extra column lift and $j,w$
give at most $3017+106+2=3125$. Fixed residue subdivisions add
no parameters.

\paragraph{Use of AI.}
OpenAI's ChatGPT and Codex were used extensively in developing proof
arguments and parametrizations, checking identities and references,
and drafting and revising the manuscript, including the multivariate
extension in this version. A review generated by Anthropic's Claude
Opus~5.5 informed the exposition.

\phantomsection
\end{document}